%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}\usepackage[utf8]{inputenc}
\usepackage{mathpazo}\usepackage{microtype}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathrsfs,enumitem,booktabs,array,xcolor,tikz,fancyhdr}
\usepackage[most]{tcolorbox}
\usepackage{graphicx,float,longtable,needspace}\usepackage{hyperref}\usetikzlibrary{decorations.pathreplacing,arrows.meta}
\definecolor{ink}{RGB}{28,58,92}\definecolor{rust}{RGB}{158,72,38}\definecolor{paper}{RGB}{245,243,238}
\hypersetup{colorlinks=true,linkcolor=ink,urlcolor=ink,citecolor=ink,pdftitle={Grothendieck before Grothendieck},pdfauthor={John Hessler}}
\theoremstyle{plain}\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}\newtheorem{example}[theorem]{Example}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\N}{\mathbb N}\newcommand{\K}{\mathbb K}
\newcommand{\sE}{\mathscr E}\newcommand{\eps}{\varepsilon}
\newcommand{\pg}[1]{{\small\color{rust}[p.\,#1]}}\newcommand{\pp}[1]{{\small\color{rust}[pp.\,#1]}}
\newtcolorbox{errbox}[1]{breakable,colback=paper,colframe=rust,boxrule=0.5pt,arc=1.5pt,title={#1},fonttitle=\bfseries\small,fontupper=\small}
\newtcolorbox{later}[1]{breakable,colback=paper,colframe=ink,boxrule=0.5pt,arc=1.5pt,title={#1},fonttitle=\bfseries\small,fontupper=\small}
\begin{document}
\begin{titlepage}
\vspace*{0.8cm}
\begin{center}
{\color{ink}\rule{0.88\textwidth}{0.6pt}}\\[16pt]
{\Huge\bfseries\color{ink} Grothendieck before Grothendieck}\\[14pt]
{\Large A commentary on \emph{Topological Vector Spaces}}\\[6pt]
{\large the S\~ao Paulo course of 1954}\\[14pt]
{\color{ink}\rule{0.88\textwidth}{0.6pt}}\\[10pt]
{\small December 2026}
\end{center}
\vspace{0.8cm}
\begin{center}\begin{minipage}{0.86\textwidth}
\begin{center}\textbf{\color{ink}Abstract}\end{center}
Before he rebuilt algebraic geometry, Alexander Grothendieck was an analyst. In 1954 he gave a course in S\~ao Paulo on topological vector spaces: the infinite-dimensional spaces, many of them spaces of functions, in which closeness cannot always be measured by a single number. This commentary is an introduction to that course for mathematically curious readers who are not specialists. It opens with an account that uses no technical vocabulary, sets the course in its time, and then follows the book, giving full arguments where the original gives hints. Page references are to the English translation of 1973, whose errors are noted along the way and traced, where possible, to the French typescript. A recurring theme is what Grothendieck did not know in 1954, and what became of his questions. One section describes his manuscript notes on tensor products and functional analysis, from around 1953, held in his archives at the Universit\'e de Montpellier, Institut Montpelli\'erain Alexander Grothendieck.
\end{minipage}\end{center}
\vfill
\begin{flushright}\normalsize\textbf{John Hessler}\\[2pt] Relic \{Code\} Lab\\[2pt] \href{mailto:jhessle1@jhu.edu}{jhessle1@jhu.edu}\end{flushright}
\end{titlepage}
\tableofcontents
\vspace{1cm}
\noindent\textbf{\color{ink}Conventions.} A reference such as \pg{41} is to the printed page of the 1973 English edition \cite{EVT}. The French typescript of 1954 was consulted throughout for the errors, and its pages are given as ``French, p.\,\dots''. ``Not in the book'' marks material added here. Scalars are real or complex; $\K$ stands for either. Boxes edged in \textcolor{rust}{\textbf{brown}} record errors in the printed text, and boxes edged in \textcolor{ink}{\textbf{blue}} say what happened later.
\newpage
\input{s1}\newpage\input{s2}\newpage\input{s3}
\newpage\input{s4}\newpage\input{s5}\newpage\input{s6}
\newpage\input{s7}\newpage\input{s8}\newpage\input{s9}
\newpage\input{s10}\newpage\input{s11}\newpage\input{s12}
\newpage\input{appx}\newpage\input{end}
\end{document}

%% file: s1.tex
\section{A gentle introduction}\label{sec:gentle}

This section tells the story of the book without its technical vocabulary. Readers who already know what a Banach space is can go straight to Section~\ref{sec:sp}, though they may like to come back.

\subsection{When are two curves close?}

Draw a flat horizontal line. Now draw a second line on top of it that trembles: a ripple so shallow that you need a magnifying glass to see it, but so rapid that it goes up and down a thousand times in a centimetre. Are the two curves close?

If you care about \emph{height}, they are nearly the same. At every point the second curve is within a hair's breadth of the first. If you care about \emph{direction}, they are nothing alike. A very small insect walking along the flat line never climbs, while the same insect on the ripple is always going steeply up or steeply down. And if you care about \emph{bending}, the ripple is worse still.

\begin{figure}[ht]\centering
\begin{tikzpicture}[x=1.15cm,y=1cm]
\begin{scope}
\draw[ink,thick,domain=0:5,samples=400] plot (\x,{0.45*sin(4*\x r)});\draw[gray,dashed](0,0)--(5,0);
\node[below] at (2.5,-0.75){\small height $\tfrac14$, slope $1$};\end{scope}
\begin{scope}[xshift=7cm]
\draw[ink,thick,domain=0:5,samples=900] plot (\x,{0.09*sin(20*\x r)});\draw[gray,dashed](0,0)--(5,0);
\node[below] at (2.5,-0.75){\small height $\tfrac1{20}$, slope still $1$};\end{scope}
\end{tikzpicture}
\caption{The curves $\frac1n\sin nx$ for $n=4$ and $n=20$, with heights exaggerated. As $n$ grows they sink towards the flat line in height, but their steepest slope never falls below~$1$.}\label{fig:ripple}
\end{figure}

So ``close'' is not one question. It is several: how far apart are the heights, the slopes, the rates of bending, and so on without end. For some purposes the first answer is enough. An engineer designing a road wants the first three. Someone studying perfectly smooth curves, which can be asked about slope, slope of slope, and so on for ever, needs the whole infinite list.

This is the first idea of the book. \textbf{Closeness can be a list of measurements rather than a single number.} A sequence of curves approaches a limit when it does so in every measurement on the list, though perhaps quickly in some and very slowly in others.

\subsection{Why one number is not enough}

It is natural to hope that the list could be boiled down. Could we not combine all the measurements into one clever overall score, a single number saying how big a curve is, so that a curve is near the flat line exactly when its score is near zero?

For many collections of curves we can. Spaces with such a score are called \emph{normed}, and the best of them are named after Stefan Banach, who set out their theory in a famous book of 1932. For perfectly smooth curves we cannot, and this is not a failure of ingenuity: Section~\ref{sec:smooth} proves that no single score will ever do. The collection of smooth curves is simply not that kind of thing.

The trouble is that these unruly collections are not exotic. Smooth functions are among them. So are the functions studied in complex analysis, and so are the generalised functions that physicists had been using for decades without permission. By the end of the 1940s it was clear that the subject needed a theory of spaces with no single ruler.

\subsection{Knowing a thing by its measurements}

The second idea is the one that gives the book its backbone.

Suppose you are given a sealed box and are not allowed to open it. You may only apply instruments to it: weigh it, tap it, take its temperature. How much can you know? If you have enough instruments, perhaps everything. Two boxes that agree under every possible instrument might as well be the same box.

Mathematicians do this with the points of a space. The instruments are the simplest measurements imaginable: each assigns a number to every point, doubles when the point doubles, and adds when points are added. Take \emph{all} such instruments that respect closeness. They form a new space, the \emph{dual} of the first. And now the roles can be exchanged: each point of the original space can be regarded as an instrument for measuring the instruments.

This back-and-forth is called \emph{duality}. It turns questions about a space into questions about its dual, which are sometimes much easier. It also raises questions of its own. Do we recover the original space when we go across and back? Do large sets on one side correspond to small sets on the other? If two notions of closeness admit the same instruments, how different can they be? The second chapter of the book answers these questions, for all the spaces that matter in practice, with great economy.

There is one instrument that everyone learns to use early. Physicists speak of a charge concentrated at a single point, with no width and infinite density. There is no such function. But there is such an \emph{instrument}: the one that takes a smooth function and reports its value at that point. The point charge lives in the dual. This was the insight of Laurent Schwartz's theory of distributions, for which he received a Fields Medal in 1950, and Schwartz was one of the two people who introduced Grothendieck to the subject.

\subsection{Crowding}

The third idea is about infinity.

Put infinitely many points inside a box in ordinary three-dimensional space, and they must crowd together somewhere. There is not enough room for them all to keep their distance. An enormous amount of mathematics rests on this fact. It is how one proves that a best solution exists: take better and better approximate solutions, and look where they crowd.

In a space with infinitely many independent directions, the argument collapses. You can take one step in the first direction, one step in the second, one in the third, and so on for ever. All these points are within one step of home, yet no two of them are near each other. Nothing crowds.

There are two ways out, and the book pursues both. One is to look for special spaces where crowding is restored. Smooth functions, remarkably, form such a space: it has no single ruler, but as compensation its bounded collections do crowd (Theorem~\ref{thm:montel}). The other is to weaken what we mean by near. If ``near'' is judged only by finitely many instruments at a time, then sets that seemed to have endless room become crowded again. The final chapter of the book, on compactness, is the deepest working-out of this theme.

\subsection{What kind of thing is it?}

Behind these three ideas there is a habit of mind, and it is the reason for this commentary's title.

Faced with a hard theorem about a particular space, most mathematicians look hard at that space. In this course Grothendieck asks something else: \emph{what kind of space must it be for the theorem to be true?} He isolates the property that makes the argument run, gives it a name if it lacks one, works out which spaces have it, and checks how it behaves when spaces are cut, glued, divided or multiplied. Then he looks for an example that just fails to have it, to be sure that the property was really needed.

Anyone who has met his later work will recognise the habit. It would be easy to go further and claim that the later work is already here in disguise. It is not. This is a book of hard analysis, with inequalities, integrals and counterexamples, and it does not use the language of categories at all. What carries over is not the content but the manner. Where there is a real thread leading forward, this commentary will point to it. Where there is none, it will say so.

\subsection{What he did not know}

Textbooks tend to hide their ignorance. This one, being a set of lecture notes, does not. Every so often Grothendieck remarks that something is true ``in all known cases'', or that no example is available, or simply that he does not know. Seventy years on, these are among the best things in it.

One such remark, half a sentence on page~124, concerns whether a certain kind of infinite process can always be approximated by finite ones. It led to one of the most celebrated problems in the subject, which was settled in the 1970s with a counterexample. Another, on page~154, wonders whether certain unimaginably large infinities exist, and suggests that mathematics could safely assume they do not. Years later, Grothendieck himself would build a large part of his work on the assumption that they do.

\subsection{How to read this commentary}

The rest assumes that you have met vectors, linear maps, limits and continuous functions. Everything else is explained when it is needed. Proofs are given when they teach something, and you can skip any of them without losing the thread. The later sections are harder than the earlier ones, as they are in the original.

You do not need the book beside you, but it is a pleasure to have it. It is short, dry and quick, and it rewards the slow reader.

%% file: s2.tex
\section{S\~ao Paulo, 1954}\label{sec:sp}

\subsection{Fourteen questions}

Grothendieck came to the subject almost by accident. After studying at Montpellier he spent the year 1948--49 in Paris, where he attended Henri Cartan's seminar at the \'Ecole Normale Sup\'erieure. In 1949, on the advice of Cartan and Andr\'e Weil, he moved to Nancy, where Jean Dieudonn\'e and Laurent Schwartz were working on topological vector spaces \cite{MacTutor}.

The state of the subject was this. The theory of Banach spaces was in good order. But Schwartz's distributions needed spaces that were not Banach spaces, and for these the theory of duality was only beginning. Dieudonn\'e and Schwartz had just written a paper on it, treating what are now called Fr\'echet spaces and certain limits of them \cite{DS}. It ended with fourteen questions they had been unable to answer.

They gave the questions to Grothendieck, who was in his early twenties. Dieudonn\'e later recalled that in less than a year he had solved them all, with new constructions of his own \cite{MacTutor}. This is the origin of much of what follows. Several of the notions in the fourth chapter of the course, such as the spaces of type (DF), come from this work.

His thesis, \emph{Produits tensoriels topologiques et espaces nucl\'eaires}, was defended in Paris on 28~February 1953 \cite{MacTutor}. It went far beyond the fourteen questions. It also seems to have persuaded its author that he had finished. Bernard Malgrange, who was present, remembered him saying afterwards of topological vector spaces that ``the subject is dead'' \cite{MacTutor}.

\subsection{A stateless professor}

A permanent post in France was another matter. Grothendieck was stateless, which made regular employment there very difficult. He was offered a visiting position at the University of S\~ao Paulo instead, which he held during 1953 and 1954 \cite{Jackson}. Afterwards he spent a year at the University of Kansas, where his interests turned decisively towards topology and geometry \cite{MacTutor}.

The course belongs to the S\~ao Paulo years. By Grothendieck's own account in the foreword he gave it in French in 1954 \pg{v}, and mimeographed notes appeared there under that date. One recent survey puts the writing earlier, between March and October 1953 \cite{Zalamea}. The two are compatible if the text was prepared before or alongside the lectures, but this commentary follows the foreword and speaks of the course of 1954.

Some of his working papers from about this time survive at Montpellier. Two pages are described in Section~\ref{sec:archive}.

There is something piquant in the timing. The author of the course had already declared the subject finished, and had already proved, in his thesis, results deeper than most of those he was about to teach. The course is not a report from the frontier. It is an orderly account of a territory by someone about to leave it.

\subsection{A foreword from another life}

The notes circulated for almost twenty years before Gordon and Breach published Orlando Chaljub's English translation in 1973. The foreword to that edition deserves a careful reading \pg{v}.

Grothendieck says that he has not revised the text, partly because he has long been away from the subject and partly because he has been busy with other tasks. He adds that no great harm is done, since the theory of locally convex spaces has not significantly progressed in the meantime.

Two things stand out. First, he says that the course was given \emph{fourteen years ago}. Counting from 1954, this dates the foreword to about 1968, some five years before the book appeared. The ``other tasks'' were therefore the most productive years of his work in algebraic geometry. Second, his verdict on the subject was about to be overtaken. In 1972, before the translation was in the shops, Per Enflo answered the question behind the remark on page~124 \cite{Enflo}, and the theory of Banach spaces entered one of its liveliest periods, much of it inspired by another paper Grothendieck had written in S\~ao Paulo.

\subsection{How the book is made}

The book has six chapters, numbered from zero.

\begin{center}\small\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}c>{\raggedright}p{4.6cm}lp{6.6cm}@{}}\toprule
Ch. & Title & Pages & In a phrase\\\midrule
0 & Topological introduction & 1--13 & Background on topologies of functions\\
1 & General properties & 14--45 & What the spaces are; Banach's theorems without norms\\
2 & General duality theorems & 46--98 & A space and its dual\\
3 & Spaces of linear mappings & 99--135 & Maps as points of new spaces\\
4 & Some special classes of spaces & 136--185 & Limits, Fr\'echet spaces, (DF) spaces\\
5 & Compactness & 186--245 & Extreme points, compact operators, weak compactness\\\bottomrule
\end{tabular}
\end{center}

John Horv\'ath, reviewing the translation in 1976, thought it was still probably the best textbook for a course, although at least ten monographs on the subject had appeared since it was written \cite{Horvath}. He gave two reasons that remain good ones. The proofs are concise, or missing, so that a student has something to do. And there are 195 exercises, some of them serious theorems, which take up about a quarter of the book.

He was hard on the translation, and rightly. There is no index and no bibliography. Terms are used before they are defined. Misprints from the original survive and new ones have joined them. In a book this terse a missing word can cost the reader an hour, and so the errors are recorded here where they occur.

The French text settles where most of them come from. It is a typescript of some 446 pages, with the symbols drawn in by hand. (The copy used here lacks the introduction and pages 146 to 149.) About half of the errors are not in it: they were made in translating or printing. The others are, and Grothendieck, his typist and his translator must share them. In the copy consulted an unknown reader has gone through with a pen and put some of them right. On p.\,75 of the French, for example, a union has been turned into an intersection, and on p.\,400 the letters $\eta$ and $\eps$ have been exchanged in the statement of the Dunford--Pettis theorem. The translation repeats just these errors, so it was evidently made from a copy without the corrections. The full account is in Appendix~\ref{app:err}.

\subsection{How he writes}

Three habits are worth noticing early.

\paragraph{Topologies come from maps.} When Grothendieck wants to put a notion of closeness on a space, he seldom writes down neighbourhoods. He takes some maps out of the space, into spaces already understood, and asks for the coarsest topology that makes them all continuous; or he takes maps into the space and asks for the finest. Chapter~0 opens with exactly this construction \pp{1--2}, and it is used on almost every page after that. The gain is that a map \emph{into} such a space is continuous as soon as its composites with the given maps are.

\paragraph{Hypotheses are kept to a minimum.} The first chapter opens with the remark that almost nothing in it depends on the scalars being real or complex \pg{14}. Convexity is not mentioned until it is needed. The Hahn--Banach theorem, which most books put at the front, is held back until the second chapter, and one is told exactly what it is needed for.

\paragraph{Counterexamples have the same rank as theorems.} A result is commonly followed by an example showing that it fails when a condition is dropped. These are often left as exercises. A reader who skips the exercises will miss half of the argument.

\subsection{A route through the book}

A first reading need not be linear. Chapter~0 is a list of facts for reference, and Horv\'ath advises starting with Chapter~1. The core is then Chapter~1, Chapter~2 up to Section~14, and the first two parts of Chapter~5, which can be read independently of the rest \pg{186}. Of Chapter~3, Grothendieck himself says that it contains no truly new theorems \pg{99}; it can be consulted as needed. Chapter~4 is where the author's own discoveries are to be found, and is best kept until the examples in Chapter~1 have become familiar.

This commentary follows the order of the book.

%% file: s3.tex
\section{Spaces without a norm}\label{sec:nonorm}
\begin{center}\small\color{rust} Chapter 1 of the book, pp.\ 14--45\end{center}

The first chapter does three things. It says what the spaces are. It introduces the examples that will matter. And it shows that three great theorems of Banach survive when the norm is taken away. We follow that order.

\subsection{Two operations and a topology}\label{sec:tvs}

A vector space has two operations: we can add vectors, and we can multiply them by scalars. A \emph{topology} on a set is a way of saying which points are near which, without necessarily attaching a number. The only demand Grothendieck makes is that the two should respect each other.

\begin{definition}[\pg{14}]
A \emph{topological vector space} (TVS) is a vector space $E$ over $\K$ with a topology for which addition $E\times E\to E$ and scalar multiplication $\K\times E\to E$ are continuous.
\end{definition}

In plain words: if $x'$ is near $x$ and $y'$ is near $y$, then $x'+y'$ is near $x+y$; and if moreover the scalar $\lambda'$ is near $\lambda$, then $\lambda'x'$ is near $\lambda x$.

This modest demand has a strong consequence. Adding a fixed vector $a$ is continuous, and so is its inverse, subtracting $a$. So the space looks the same from every point. \textbf{Everything about the topology is decided at the origin.} The neighbourhoods of $a$ are the neighbourhoods of $0$, carried along by $a$. In particular:

\begin{proposition}[\pg{17}]\label{prop:origin}
A linear map between topological vector spaces is continuous everywhere as soon as it is continuous at $0$.
\end{proposition}
\begin{proof} Let $V$ be a neighbourhood of $0$ in the target. By continuity at $0$ there is a neighbourhood $U$ of $0$ with $u(U)\subset V$. If $x'-x\in U$ then $u(x')-u(x)=u(x'-x)\in V$. The same $U$ serves for every $x$.\end{proof}

The proof gives more than was asked: $U$ does not depend on $x$, so the map is \emph{uniformly} continuous. This is why Grothendieck can speak of completeness, Cauchy sequences and uniform convergence in any TVS, although there may be no distance.

He then says exactly which families of sets can serve as the neighbourhoods of $0$ \pg{15}. Apart from the obvious stability under scaling, there are three conditions, and each has a meaning.
\begin{itemize}[itemsep=2pt]
\item Small neighbourhoods can be chosen \emph{balanced}: if $x$ belongs to one, so does $\lambda x$ for $|\lambda|\le1$. Nearness to $0$ does not depend on direction or sign.
\item Every neighbourhood $U$ contains some $V+V$. This replaces the triangle inequality: if you want to arrive within $U$ after two steps, take steps in $V$.
\item Every neighbourhood is \emph{absorbing}: any vector enters it after being scaled down enough. No vector is infinitely far away.
\end{itemize}

\begin{errbox}{Errors on pages 15 to 17}
On p.\,15, in the proof of Proposition 1, ``therefore $E$ is closed'' should say that the \emph{diagonal} of $E\times E$ is closed (that is, $E$ is Hausdorff). On p.\,16, ``$K+(E/F)$'' should be $K\times(E/F)$. On p.\,17 the text says that ``every linear mapping from $E$ into $F$ is already uniformly continuous''. The word \emph{continuous} is missing before ``linear'': without it the statement is false, as p.\,41 of the book itself shows. All three are errors of the translation: the French is correct (French, pp.\,25, 27, 30).
\end{errbox}

\subsection{Seminorms: the list of measurements}\label{sec:semi}

The general definition is too generous for analysis. The spaces used in practice arise from the ``list of measurements'' of Section~\ref{sec:gentle}, and we can now say precisely what a measurement is.

\begin{definition}[\pg{18}]
A \emph{seminorm} on $E$ is a function $p:E\to[0,\infty)$ with $p(x+y)\le p(x)+p(y)$ and $p(\lambda x)=|\lambda|\,p(x)$. It is a \emph{norm} if $p(x)=0$ only for $x=0$.
\end{definition}

A seminorm is allowed to be blind. For functions on the line, $p(f)=|f(0)|$ is a seminorm that sees only the value at one point. Another is $p(f)=\sup_{|x|\le1}|f'(x)|$, which sees slopes on an interval and cannot tell a constant function from zero. One blind measurement is of little use, but a family of them can see everything between them.

\begin{definition}[\pg{22}]
A \emph{locally convex space} is a TVS whose topology comes from a family of seminorms $(p_i)_{i\in I}$. A neighbourhood of $0$ is any set containing one of the form
\[\{x:\ p_i(x)<\eps\ \text{ for all } i\in J\},\qquad J\subset I\text{ finite},\ \eps>0.\]
\end{definition}

Notice the word \emph{finite}. To be close to $0$ is to pass finitely many tests with a given tolerance. A sequence $x_n$ converges to $x$ exactly when $p_i(x_n-x)\to0$ for each $i$ separately; nothing is said about how the speeds compare. The space is Hausdorff, so that limits are unique, exactly when the family is not collectively blind: for each $x\neq0$ some $p_i(x)>0$.

The name comes from the shape of the sets above. They are \emph{convex}: with any two points they contain the segment between them. (If $p(x)<\eps$ and $p(y)<\eps$ then $p(tx+(1-t)y)\le tp(x)+(1-t)p(y)<\eps$.) In Chapter~2 Grothendieck proves the converse, that a TVS with enough convex neighbourhoods is given by seminorms \pg{51}.

\paragraph{When is there a distance?} If the family is countable, $p_1,p_2,\dots$, the measurements can be combined into a distance after all:
\[d(x,y)=\sum_{n\ge1}2^{-n}\min\bigl(1,\,p_n(x-y)\bigr).\]
This distance defines the same topology. But it is not a norm, because $d(2x,0)$ need not be twice $d(x,0)$. A distance tells you what is close; a norm also tells you what is \emph{large}, in a way that respects scaling. The difference between the two is the subject of Section~\ref{sec:bounded}. A locally convex space that has such a countable family and is Hausdorff and complete is called a \emph{Fr\'echet space}, or in the book a space of type $(\mathscr F)$.

\paragraph{All made out of Banach spaces.} Here is the first example of a manoeuvre that Grothendieck will use throughout. Fix one seminorm $p$. Regard two vectors as equal when $p$ cannot tell them apart, and then fill in any missing limits. The result is a Banach space $E_p$, with a natural map $E\to E_p$. Doing this for every $p$ gives:

\begin{proposition}[\pg{23}]
A locally convex topology is the coarsest one for which certain linear maps into Banach spaces are continuous. A Hausdorff locally convex space is a subspace of a product of Banach spaces.
\end{proposition}

So a space without a norm is a family of Banach spaces seen all at once. Each gives a partial view, and the space is what all the views have in common.

\begin{example}[Why convexity matters. Not in the book]
Grothendieck says that nearly all the spaces used in analysis are locally convex, since only there do we have enough important results \pg{22}. Here is what goes wrong elsewhere. Let $E$ be the space of functions on $[0,1]$ with $\delta(f)=\int_0^1|f|^{1/2}\,dx<\infty$, functions equal almost everywhere being identified, with distance $\delta(f-g)$. This is a TVS, and it is complete. But \emph{the only continuous linear map $E\to\K$ is zero.}

To see this, take any $f$ and cut $[0,1]$ into two pieces $A_1,A_2$ on each of which $\int|f|^{1/2}$ is $\frac12\delta(f)$. Put $g_i=2f$ on $A_i$ and $0$ elsewhere. Then $f=\frac12(g_1+g_2)$, while $\delta(g_i)=\sqrt2\cdot\frac12\delta(f)=\delta(f)/\sqrt2$. So $f$ is the average of two functions that are both closer to $0$ than it is. Repeating this, $f$ is an average of $2^k$ functions, each as close to $0$ as we like. If $\ell$ is linear and continuous, then $|\ell|<\eps$ on some small ball; hence $|\ell(f)|<\eps$, being an average of numbers smaller than $\eps$ in modulus. As $\eps$ was arbitrary, $\ell(f)=0$.

There are no instruments at all with which to measure this space, and so nothing for duality to work with.
\end{example}

\subsection{Bounded sets}\label{sec:bounded}

In a space with a norm, a set is bounded if the norm is bounded on it. What should this mean when there is no norm? The answer, which goes back to von Neumann and Kolmogorov, is to compare the set with the neighbourhoods.

\begin{definition}[\pg{23}]
A subset $A$ of a TVS is \emph{bounded} if every neighbourhood $V$ of $0$ contains a scaled-down copy $\lambda A$ with $\lambda\neq0$.
\end{definition}

In a locally convex space this means simply that \emph{each} seminorm is bounded on $A$, with a bound that may depend on the seminorm \pg{25}. Points are bounded, finite sets are bounded, and so are precompact sets.

Now comes a small but important theorem. It says exactly when the list of measurements can be boiled down to one.

\begin{theorem}[\pg{24}]\label{thm:normable}
A Hausdorff locally convex space can be given by a single norm if and only if $0$ has a bounded neighbourhood.
\end{theorem}
\begin{proof}
If there is a norm, its unit ball is a bounded neighbourhood. Conversely, let $V$ be a bounded neighbourhood of $0$. As the space is locally convex, there is a continuous seminorm $p$ whose unit ball $U$ lies in $V$, so $U$ is bounded too. Let $q$ be any continuous seminorm. It is bounded on $U$, say by $M$, and by scaling $q\le Mp$ everywhere. So a test by $q$ is never stricter than a test by a multiple of $p$: the single seminorm $p$ gives the whole topology. As the space is Hausdorff, $p$ is a norm.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.95]
\begin{scope}
\draw[ink,thick,fill=ink!8](0,0) circle(1.3);\draw[rust,thick,fill=rust!15](0,0) circle(0.55);\fill(0,0)circle(1.3pt);
\node[below,align=center] at (0,-1.6){\small With a norm: the ball fits inside\\\small any neighbourhood, once shrunk};\end{scope}
\begin{scope}[xshift=7.2cm]
\fill[ink!8](-2.9,-0.7)rectangle(2.9,0.7);\draw[ink,thick](-2.9,0.7)--(2.9,0.7)(-2.9,-0.7)--(2.9,-0.7);
\fill[rust!15,opacity=0.8](-0.5,-1.4)rectangle(0.5,1.4);\draw[rust,thick](-0.5,-1.4)--(-0.5,1.4)(0.5,-1.4)--(0.5,1.4);\fill(0,0)circle(1.3pt);
\node[below,align=center] at (0,-1.6){\small Without: every neighbourhood runs off to\\\small infinity in directions it does not test};\end{scope}
\end{tikzpicture}
\caption{Why a neighbourhood may fail to be bounded. On the right, each strip tests one coordinate. However much one strip is shrunk, it never fits inside the other.}
\end{figure}

This is where neighbourhoods and bounded sets part company. In a normed space the unit ball is both, and one does not notice that two roles are being played. In general they are different, even opposed: neighbourhoods are the sets that are large enough, bounded sets the ones that are small enough. When we come to duality, in the next section, the two will turn out to be mirror images. Much of the vocabulary of Chapters 3 and 4 (barrelled, bornological, (DF)) describes how well the two classes determine each other in a given space.

\subsection{The space of smooth functions}\label{sec:smooth}

We now have the tools to study the example that the whole theory was made for \pp{31--33}. Let $U$ be an open set in $\R^n$. Write $\sE(U)$ for the space of infinitely differentiable functions on $U$. For a multi-index $p=(p_1,\dots,p_n)$ let $D^p$ be the corresponding partial derivative and $|p|$ its order. The measurements are
\[ p_{m,K}(f)=\sup_{|p|\le m,\ x\in K}|D^pf(x)|,\qquad m=0,1,2,\dots,\quad K\subset U\text{ compact}.\]
They ask: how large are the derivatives up to order $m$, on the region $K$? Convergence in $\sE(U)$ means uniform convergence of every derivative on every compact set. Countably many regions $K$ suffice, since $U$ is a union of an increasing sequence of them, so there is a distance. The space is complete: if all derivatives converge uniformly on compact sets, the limit is smooth and its derivatives are the limits. So $\sE(U)$ is a Fr\'echet space.

The ripples of Figure~\ref{fig:ripple}, $f_n(x)=\frac1n\sin nx$, show how much stricter this is than uniform convergence. They tend to $0$ in height; their slopes stay at size $1$; their second derivatives grow like $n$. In $\sE(\R)$ this sequence does not converge, and is not even bounded.

\begin{theorem}[Theorem 5, \pg{33}]\label{thm:montel}
In $\sE(U)$ every bounded set is relatively compact: from any bounded sequence we can extract a subsequence that converges in $\sE(U)$.
\end{theorem}
\begin{proof}
The idea is that a bound on one derivative controls the wobble of the previous one. Suppose $(f_k)$ is bounded in $\sE(U)$. Fix $p$. The functions $D^pf_k$ are uniformly bounded on compact sets, and so are their first derivatives. By the mean value theorem $|D^pf_k(x)-D^pf_k(y)|\le C|x-y|$ for $x,y$ in a small ball, with $C$ independent of $k$. So the functions $D^pf_k$ are equicontinuous, and by Ascoli's theorem a subsequence converges uniformly on compact sets. There are only countably many $p$, so a diagonal choice gives one subsequence for which all the derivatives converge. That is convergence in $\sE(U)$.
\end{proof}

Compare this with a Banach space of infinite dimension, where the unit ball is never compact (Theorem~\ref{thm:riesz} below). Spaces with the property in Theorem~\ref{thm:montel} are called \emph{Montel} spaces, after Paul Montel's similar theorem on families of analytic functions. In this one respect $\sE(U)$ behaves like a finite-dimensional space. And that is exactly why it has no norm:

\begin{corollary}\label{cor:nonorm}
The topology of $\sE(U)$ cannot be defined by a norm.
\end{corollary}
\begin{proof}
If it could, the unit ball would be bounded, hence relatively compact by Theorem~\ref{thm:montel}. By Theorem~\ref{thm:riesz} the space would be finite-dimensional. But it contains all polynomials.
\end{proof}

The book states the result on p.\,32 and suggests a direct argument from Theorem~\ref{thm:normable}. The proof above anticipates a little, but it shows something the direct argument hides: the absence of a norm and the abundance of compact sets are two sides of one coin.

\begin{errbox}{A false exercise (page 33)}
Exercise 1 asks the reader to show that, for finite $m$, functions of class $C^m$ on a product are the same as $C^m$ functions of the first variable whose values are $C^m$ functions of the second:
\[\sE^{(m)}(U\times V)=\sE^{(m)}\bigl(U,\sE^{(m)}(V)\bigr).\]
Horv\'ath's review points out that this is false \cite{Horvath}. The right-hand side asks for more: it lets us differentiate $m$ times in $x$ \emph{after} differentiating $m$ times in $y$, which makes $2m$ derivatives in all. For $m=1$ take
\[f(x,y)=(x+y)\,|x+y|\quad\text{on }\R\times\R.\]
It is of class $C^1$, with $\partial_yf=2|x+y|$. But membership of the right-hand side requires $\partial_y f$ to be differentiable in $x$, and it is not when $x+y=0$. For $m=\infty$ the difficulty disappears, since $2\cdot\infty=\infty$, and the statement for $\sE(U\times V)$ is correct. It is a small illustration of why infinite differentiability, though it costs us the norm, is often the more comfortable condition.
\end{errbox}

\subsection{Finite dimension, and the end of it}\label{sec:finite}

Two theorems mark the border between the finite and the infinite. The first says that in finite dimension there is nothing new to find.

\begin{theorem}[Theorem 7, \pg{37}]\label{thm:findim}
A Hausdorff topological vector space of dimension $n$ is isomorphic to $\K^n$ with its usual topology.
\end{theorem}

So on a finite-dimensional space all reasonable notions of closeness agree. This is why ordinary calculus never has to say which norm it is using. It follows that a finite-dimensional subspace of any Hausdorff TVS is complete, and therefore closed. The proof is an induction on dimension, driven by a fact that is useful in itself: \emph{a linear map $E\to\K$ is continuous if and only if its kernel is closed} \pg{37}.

The second theorem is due to Banach in the book; for normed spaces it is usually credited to Frederic Riesz.

\begin{theorem}[Theorem 8, \pg{38}]\label{thm:riesz}
If $0$ has a precompact neighbourhood in a Hausdorff topological vector space $E$, then $E$ is finite-dimensional.
\end{theorem}
\begin{proof}
(This is a shorter route than the one in the book.) Let $V$ be a precompact neighbourhood of $0$. Precompact means that $V$ can be covered by finitely many small pieces: there are points $a_1,\dots,a_r$ with $V\subset\bigcup_i(a_i+\frac12V)$. Let $F$ be the span of the $a_i$. Then
\[V\subset F+\tfrac12V.\]
Now use this inside itself. Halving gives $\frac12V\subset F+\frac14V$, so $V\subset F+\frac14V$; and continuing, $V\subset F+2^{-k}V$ for every $k$. Since $V$ is bounded, the sets $2^{-k}V$ shrink into every neighbourhood of $0$. So every point of $V$ is a limit of points of $F$. But $F$ is finite-dimensional, hence closed, and so $V\subset F$. As $V$ absorbs every vector, $E=F$.
\end{proof}

The border is sharp. Either the space is $\K^n$, or no neighbourhood of any point is precompact. This is the collapse of crowding described in Section~\ref{sec:gentle}, and all of Chapter~5 of the book is devoted to living with it.

\begin{errbox}{Error on page 38}
In the proof of Corollary 3, the projector ``of $E$ onto $F$'' that is ``zero on $F$'' should be the projector of $E$ onto $H$, as it is in the French (p.\,66).
\end{errbox}

\subsection{Splitting a space in two}\label{sec:split}

In linear algebra every subspace $F$ of $E$ has a complement: a subspace $G$ such that each vector is uniquely the sum of one from $F$ and one from $G$. With a topology we want more, that the two components should depend continuously on the vector. If so, $F$ and $G$ are \emph{topological supplements}. This happens exactly when there is a continuous linear map $\pi:E\to E$ with $\pi\circ\pi=\pi$ and image $F$ \pg{34}.

If $F$ has finite dimension or finite codimension (and is closed in the latter case) there is little trouble, at least in locally convex spaces. But Grothendieck gives a warning: a closed subspace, even of a Banach space, need not have a topological supplement, and this causes numerous difficulties \pg{35}. An example, stated here and proved later through an exercise in Chapter 3 \pg{131}, is the space $c_0$ of sequences tending to $0$, inside the space $\ell^\infty$ of all bounded sequences.

It is worth pausing on what this means. Consider the quotient map from $\ell^\infty$ to $\ell^\infty/c_0$. Every class in the quotient has a representative, and by the theorem in the next section we can even choose representatives of controlled size. But there is no way to choose them that is both linear and continuous. Solutions exist, but no linear formula produces them. He mentions a second case that would have interested Schwartz: elliptic equations with constant coefficients in $\R^n$, $n\ge2$, can be solved for every smooth right-hand side, yet no continuous linear operator gives a solution \pg{35}.

\subsection{Banach's theorems without norms}\label{sec:banach}

The chapter ends with its strongest results \pp{39--45}. All of them come from one source.

\begin{theorem}[Baire]
In a complete metric space, a countable union of closed sets without interior has no interior. In particular the whole space is not such a union.
\end{theorem}

Baire's theorem is used like this. Suppose a complete space is a union of closed sets $A_1,A_2,\dots$. Then at least one of them contains a ball. So if we know that something holds at each point \emph{for some} $n$ depending on the point, we may conclude that it holds on a whole ball \emph{for one} $n$. A pointwise fact becomes a uniform one for nothing. It is the nearest thing in mathematics to a free lunch, and the price is completeness.

Throughout this part $E$ and $F$ are complete and metrisable. They need not be locally convex.

\subsubsection*{The homomorphism theorem}

\begin{theorem}[Theorem 9, \pg{39}]\label{thm:open}
Let $u:E\to F$ be continuous, linear and onto, with $E$ and $F$ complete and metrisable. Then $u$ is open: it sends neighbourhoods of $0$ to neighbourhoods of $0$. In particular, if $u$ is also one-to-one, its inverse is continuous.
\end{theorem}

Many books call this the open mapping theorem. In terms of equations: if $u(x)=y$ can be solved for \emph{every} $y$, then for small $y$ there is a small solution $x$. Existence implies stability.

\begin{proof}[Idea of the proof]
There are two steps, and it is worth seeing that they use different hypotheses.

\emph{Step 1, using completeness of $F$.} Let $U$ be a neighbourhood of $0$ in $E$. As $U$ is absorbing and $u$ is onto, $F$ is the union of the sets $n\,u(U)$. By Baire's theorem the closure of one of them, and so the closure of $u(U)$, has an interior point. Subtracting, the closure of $u(U-U)$ is a neighbourhood of $0$. As $U-U$ can be made as small as we like, we have shown: \emph{the closure of the image of any neighbourhood is a neighbourhood}. So every small $y$ can be solved \emph{approximately} by a small $x$.

\emph{Step 2, using completeness of $E$.} Now correct the error, as in long division. Solve approximately with $x_1$; the remainder $y-u(x_1)$ is much smaller, so solve it approximately with a much smaller $x_2$; and so on. The series $x_1+x_2+\cdots$ converges because $E$ is complete, its sum is still small, and it solves the equation exactly.
\end{proof}

A first application, set as an exercise \pg{42}, says that a single space is the source of all separable Banach spaces.

\begin{proposition}
Every separable Banach space is a quotient of $\ell^1$, the space of absolutely summable sequences.
\end{proposition}
\begin{proof}
Let $(x_i)$ be a dense sequence in the unit ball of $E$, and send $(\lambda_i)\in\ell^1$ to $\sum\lambda_ix_i$. The series converges, and the map is linear with norm at most~$1$. The image of the unit ball of $\ell^1$ contains every $x_i$, so its closure is the unit ball of $E$. Step 2 above now shows that the map is onto and that the norm of $E$ is the quotient norm.
\end{proof}

So however strange a separable Banach space may be, all its strangeness lies in the choice of a closed subspace of $\ell^1$. It also follows that $\ell^1$ has a great many closed subspaces without supplements: if the kernel had a supplement, $E$ would be isomorphic to a subspace of $\ell^1$, and many spaces, such as infinite-dimensional Hilbert space, are not.

\begin{errbox}{Error on page 40}
The proof of Corollary 3 begins ``if $u(E)\neq E$''; it should be $u(E)\neq F$, as in the statement. The French has the same error (p.\,70).
\end{errbox}

\subsubsection*{The closed graph theorem}

\begin{theorem}[Theorem 10, \pg{41}]\label{thm:graph}
Let $u:E\to F$ be linear, with $E$ and $F$ complete and metrisable. Suppose that whenever $x_n\to0$ and $u(x_n)$ converges to some $y$, then $y=0$. Then $u$ is continuous.
\end{theorem}
\begin{proof}
The hypothesis says that the graph $H=\{(x,u(x))\}$ is closed in $E\times F$, so $H$ is itself complete and metrisable. The projection $H\to E$ is continuous, linear, one-to-one and onto. By Theorem~\ref{thm:open} its inverse $x\mapsto(x,u(x))$ is continuous, and hence so is $u$.
\end{proof}

To see what has been gained, compare what must be checked. For continuity we must show that $u(x_n)$ converges, and to the right limit. Here we may \emph{assume} that it converges and have only to identify the limit. That is usually easy.

Here is an application that Grothendieck sets as an exercise \pg{42}. It shows the theorem extracting a number from nowhere.

\begin{proposition}\label{prop:order}
Let $K$ be a closed cube in $\R^n$. Let $F$ be a Banach space whose elements are functions on $K$, such that convergence in $F$ implies convergence at each point. If $F$ contains every smooth function on $K$, then there is a finite $m$ such that $F$ contains every $m$ times continuously differentiable function.
\end{proposition}
\begin{proof}
Consider the inclusion $\sE(K)\to F$. If $f_k\to0$ in $\sE(K)$ and $f_k\to g$ in $F$, then at each point $f_k$ tends both to $0$ and to $g$, so $g=0$. By the closed graph theorem the inclusion is continuous. So the unit ball of $F$ contains a neighbourhood of $0$ in $\sE(K)$; and a neighbourhood involves only \emph{finitely many} seminorms. Hence there are $m$ and $C$ with
\[\|f\|_F\le C\sup_{|p|\le m,\ x\in K}|D^pf(x)|\qquad\text{for all smooth }f.\]
Now let $g$ be only $m$ times continuously differentiable. It is a limit of smooth functions $f_k$, with convergence of all derivatives up to order $m$, uniformly on $K$. By the inequality $(f_k)$ is a Cauchy sequence in $F$, so it converges there; and its limit agrees with $g$ at each point. So $g\in F$.
\end{proof}

Nothing in the hypothesis mentions a number. The number $m$ comes from the finiteness built into the definition of the topology, which the closed graph theorem brings to the surface. The same mechanism explains why every distribution has finite order on a compact set.

\begin{later}{What happened later: discontinuous maps and the axiom of choice}
Grothendieck draws a striking moral from Theorem~\ref{thm:graph}. In practice, he says, a linear map between complete metrisable spaces that is ``defined in a natural way'' is always continuous, and no explicit example is known of one that is not, explicit meaning without the axiom of choice \pg{41}.

This was a remark about experience. It later became a theorem about logic. In 1970 Robert Solovay \cite{Solovay} constructed a model of set theory in which the full axiom of choice fails, a weaker form sufficient for ordinary analysis remains, and every set of real numbers has the regularity known as the property of Baire. In such a model every linear map between Banach spaces is continuous, as H.~Garnir and J.~D.~M.~Wright observed soon afterwards. So no explicit example can ever be given, in the sense that the axioms without full choice can never prove one to exist.

Solovay's construction started from the assumption that there is an \emph{inaccessible cardinal}, one of the very large infinities about which Grothendieck wonders on p.\,154. Saharon Shelah \cite{Shelah} showed in 1984 that, for the property of Baire, this assumption can be removed. We shall meet these cardinals again.
\end{later}

\subsubsection*{The Banach--Steinhaus theorem}

\begin{theorem}[Theorem 11, \pg{42}]\label{thm:bs}
Let $E$ be complete and metrisable, $F$ any TVS, and $M$ a set of continuous linear maps $E\to F$. If for each $x\in E$ the set $\{u(x):u\in M\}$ is bounded, then $M$ is equicontinuous: for each neighbourhood $V$ of $0$ in $F$, one neighbourhood $U$ of $0$ in $E$ satisfies $u(U)\subset V$ for all $u\in M$.
\end{theorem}
\begin{proof}
Given a neighbourhood of $0$ in $F$, choose a closed balanced neighbourhood $V$ with $V-V$ inside it, and let
\[A=\bigcap_{u\in M}u^{-1}(V),\]
the set of points that \emph{every} $u\in M$ sends into $V$. It is closed. The hypothesis says that each $x$, once scaled down enough, lies in $A$. So $E$ is the union of the sets $nA$, and by Baire's theorem $A$ has an interior point. Then $A-A$ is a neighbourhood of $0$, and every $u\in M$ sends it into $V-V$.
\end{proof}

\begin{errbox}{Error on page 43}
In the displayed formula of the proof, the union $\bigcup_{u\in M}u^{-1}(V)$ should be an \emph{intersection}. With a union the set need not be closed, and the argument says nothing about all the maps at once. The same sign is wrong where the notation $M^{-1}(B)$ is introduced on p.\,81. The French typescript had the union in the proof too, but in the copy consulted it has been corrected by hand (French, p.\,75). On French p.\,143 the sign is right. On the same English page, Proposition 25 speaks of ``$A$ a subset of $F'$''; it should be ``$A$ a subset of $E$, $B$ a subset of $F'$''. Here the typescript had dropped some words, and the same hand has restored them.
\end{errbox}

For Banach spaces the conclusion is that $\sup_{u\in M}\|u\|<\infty$: pointwise bounds give a uniform bound. It has a positive use, that a pointwise limit of continuous linear maps is continuous \pg{43}. It also has a famous negative one.

\begin{example}[A divergent Fourier series. Not in the book]
Let $E$ be the Banach space of continuous functions of period $2\pi$, and let $s_n(f)$ be the $n$th partial sum of the Fourier series of $f$ at the point $0$. Then
\[s_n(f)=\frac1{2\pi}\int_{-\pi}^{\pi}f(t)D_n(t)\,dt,\qquad D_n(t)=\frac{\sin(n+\frac12)t}{\sin\frac12t}.\]
Each $s_n$ is a continuous linear map $E\to\C$, of norm $\frac1{2\pi}\int|D_n|$, and a short estimate shows that these norms grow like $\log n$. If $s_n(f)$ converged for every $f$ it would be bounded for every $f$, and by Theorem~\ref{thm:bs} the norms would be bounded. They are not. So there is a continuous function whose Fourier series diverges at $0$. The argument proves that it exists without exhibiting it.
\end{example}

The last theorem of the chapter concerns functions of two variables.

\begin{theorem}[Theorem 12, \pg{43}]\label{thm:bilinear}
Let $E$ and $F$ be complete and metrisable, and $G$ any TVS. A bilinear map $E\times F\to G$ that is continuous in each variable separately is continuous.
\end{theorem}

For general functions this is badly false. The function $xy/(x^2+y^2)$, with value $0$ at the origin, is continuous in $x$ for each fixed $y$ and in $y$ for each fixed $x$, but along the line $x=y$ it is constantly $\frac12$. Bilinearity and completeness rule out such behaviour.

This theorem closes the chapter quietly, but it points forward. When the spaces are not metrisable it fails, and it then matters a great deal \emph{which} kind of continuity one asks of a bilinear map. Several kinds are distinguished in Chapter~3 \pp{114--122}, and the choice between them leads to different ways of multiplying two spaces together. That was the subject of the thesis.

\subsection{Taking stock}

\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}>{\raggedright}p{4.1cm}>{\raggedright}p{4.9cm}>{\raggedright\arraybackslash}p{5cm}@{}}\toprule
Theorem & What it needs & What it gives\\\midrule
Homomorphism theorem (\ref{thm:open}) & Both spaces complete and metrisable & Solvable equations have stable solutions\\
Closed graph (\ref{thm:graph}) & The same & Continuity from identifying a limit\\
Banach--Steinhaus (\ref{thm:bs}) & The source complete and metrisable & Uniform bounds from pointwise ones\\
Bilinear maps (\ref{thm:bilinear}) & Both sources complete and metrisable & Joint continuity from separate\\\bottomrule
\end{tabular}
\end{center}

Look down the middle column. Each time the hypothesis is ``complete and metrisable'', and each time it is there so that Baire's theorem can be used. A reader with Grothendieck's cast of mind will already be uneasy. Many important spaces, including Schwartz's test functions, are not metrisable, and yet some of these conclusions hold for them. So the hypothesis cannot be the right one. What exactly does the Banach--Steinhaus theorem need?

The answer turns the theorem into a definition. Call a locally convex space \emph{barrelled} if the conclusion of the theorem holds for it, and then find out which spaces are barrelled \pg{107}. This is the move described in Section~\ref{sec:gentle}, and Chapter~3 is built on it. But the good way to recognise such spaces is through their duals, and for that we need the central tool of the book. It is the subject of the next section.

\subsection{Four exercises to try}

These are chosen, and slightly reworded, for what they show rather than for difficulty. Solutions will be given in the appendix.
\begin{enumerate}[itemsep=3pt]
\item \pg{25} Show that a line in a TVS is bounded if and only if it lies in the closure of $\{0\}$. So a space is Hausdorff exactly when it has no bounded lines. \emph{(Separation is a statement about size.)}
\item \pg{27} Let $M$ be locally compact but not compact, and give $C(M)$ the topology of uniform convergence on compact sets. Show that it cannot be defined by a seminorm. \emph{(Use Theorem~\ref{thm:normable}: which direction does a neighbourhood fail to test?)}
\item \pg{35} Let $F$ be a closed subspace of a Banach space $E$ with $E/F$ isomorphic to $\ell^1$. Show that $F$ has a topological supplement. \emph{(In $\ell^1$ a linear map is freely determined by where the coordinate vectors go.)}
\item \pg{42} Let $u:E\to F$ be a continuous linear map between complete metrisable spaces whose image has finite codimension. Show that the image is closed. \emph{(Compare Corollary 2 on p.\,40.)}
\end{enumerate}

%% file: s4.tex
\section{Duality I: a space and its instruments}\label{sec:dual1}
\begin{center}\small\color{rust} Chapter 2 of the book, Sections 1 to 13, pp.\ 46--73\end{center}

This is the heart of the book. In the first chapter the scalars played no special role. Now we use the fact that the real numbers are ordered, so that it makes sense to speak of one side of a plane and the other. From that small addition Grothendieck draws, in fifty pages, a complete dictionary between a space and its dual.

From here on all spaces are locally convex and Hausdorff unless we say otherwise.

\subsection{Points and instruments}

\begin{definition}[\pg{46}]
The \emph{dual} $E'$ of a topological vector space $E$ is the vector space of all continuous linear maps $x':E\to\K$. The value of $x'$ at $x$ is written $\langle x,x'\rangle$.
\end{definition}

These are the instruments of Section~\ref{sec:gentle}. The notation is chosen to be even-handed. We do not write $x'(x)$, which would make $x'$ the active partner, but $\langle x,x'\rangle$, in which neither has precedence. We may hold the instrument fixed and vary the point, or hold the point fixed and vary the instrument. Some examples:

\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}>{\raggedright}p{4.7cm}>{\raggedright}p{4.7cm}>{\raggedright\arraybackslash}p{4.5cm}@{}}\toprule
Space $E$ & Dual $E'$ & $\langle x,x'\rangle$\\\midrule
$\K^n$ & $\K^n$ & $\sum x_ix_i'$\\
$c_0$: sequences tending to $0$ & $\ell^1$: summable sequences & $\sum x_ix_i'$ \ \pg{31}\\
$\ell^1$ & $\ell^\infty$: bounded sequences & $\sum x_ix_i'$ \ \pg{31}\\
$C(K)$: continuous functions on a compact set & measures on $K$ & $\int f\,d\mu$\\
$\sE(U)$: smooth functions & distributions of compact support in $U$ & ``$\int f\,T$''\\\bottomrule
\end{tabular}
\end{center}

The last line is where the point charge lives. The instrument $f\mapsto f(0)$ is an element of the dual of $\sE(\R)$, and so is $f\mapsto f'(0)$.

Grothendieck then takes a step that is characteristic of him. He forgets the topology. A \emph{dual system} is just a pair of vector spaces $E,E'$ with a bilinear form $\langle x,x'\rangle$ between them \pg{58}. We assume it is \emph{separated}: no nonzero point is invisible to all instruments, and no nonzero instrument reads zero everywhere. How much can be said from the pairing alone? The answer turns out to be: almost everything, except the precise topology; and the remaining freedom can be described exactly.

\subsection{The Hahn--Banach theorem}\label{sec:hb}

First we must know that there are enough instruments. In Section~\ref{sec:semi} we met a space with none. In a locally convex space this cannot happen, and the reason is geometric.

\begin{theorem}[Hahn--Banach, first form, \pg{54}]\label{thm:hb1}
Let $U$ be a non-empty open convex set in a topological vector space, and $V$ an affine subspace that does not meet $U$. Then there is a closed hyperplane that contains $V$ and does not meet $U$.
\end{theorem}

A hyperplane is a subspace of codimension one, or a translate of one; it is the set where some linear map takes a fixed value. So the theorem says: if a line, or a plane, or a single point misses an open convex set, it can be fattened until it is as large as possible and still misses it (Figure~\ref{fig:hb}).

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.95]
\begin{scope}
\draw[ink,thick,fill=ink!10,dashed] plot[smooth cycle,tension=0.8] coordinates{(-1.5,0.2)(-0.8,1.3)(0.5,1.2)(1.1,0.3)(0.2,-0.6)(-1.1,-0.5)};
\node[ink] at (-0.2,0.4){$U$};
\draw[rust,very thick](0.55,-1.5)--(2.75,1.5);\fill[rust](1.65,0)circle(2.2pt);\node[rust,right] at (1.75,-0.1){$V$};\node[rust,right] at (2.7,1.35){$H$};
\node[below,align=center] at (0.4,-1.7){\small A point $V$ outside an open convex set\\\small lies on a line that misses the set};
\end{scope}
\begin{scope}[xshift=7.6cm]
\fill[ink!14](0,0)--(35:2.6)--(110:2.6)--cycle;\draw[ink,thick,dashed](0,0)--(35:2.7);\draw[ink,thick,dashed](0,0)--(110:2.7);
\node[ink] at (72:1.7){$C$};
\draw[rust,very thick](35:2.8)--(35:-1.6);\fill(0,0)circle(2pt)node[below right]{$0$};\fill[rust](35:1.8)circle(2.2pt)node[below right]{$x$};\fill[rust](35:-1.1)circle(2.2pt)node[above left]{$-\lambda x$};
\node[below,align=center] at (0.3,-1.7){\small The step in the plane: the line through a\\\small boundary point $x$ of the cone misses $C$};
\end{scope}
\end{tikzpicture}
\caption{The Hahn--Banach theorem, and the one place where something has to be drawn.}\label{fig:hb}
\end{figure}

\begin{proof}
We may translate so that $V$ passes through $0$, and we may take real scalars. Among all subspaces that contain $V$ and miss $U$ choose a maximal one, $W$. (This uses Zorn's lemma, a form of the axiom of choice.) It is closed, since its closure also misses the open set $U$. We claim that it is a hyperplane.

If not, the quotient $E/W$ has dimension at least two. The image of $U$ there is an open convex set not containing $0$. Restrict attention to a plane $P$ through $0$ in the quotient, and let $C$ be the set of positive multiples of points of $P$ in the image of $U$. It is an open convex cone in the plane, without $0$. It cannot contain both $x$ and $-x$, by convexity, so it is not all of $P\setminus\{0\}$; and as $P\setminus\{0\}$ is connected, $C$ has a boundary point $x\ne0$, unless it is empty, in which case any line will do.

The line through $0$ and $x$ misses $C$. No positive multiple of $x$ is in $C$, since $C$ is a cone and $x\notin C$. And no $-\lambda x$ with $\lambda>0$ is in $C$: otherwise the segment from the interior point $-\lambda x$ to the boundary point $x$ would lie in $C$ except for its end, and this segment passes through $0$.

The subspace of $E$ lying over this line contains $W$ strictly and misses $U$, against the choice of $W$.
\end{proof}

All the infinite-dimensional difficulty has been swept into one use of Zorn's lemma. What remains is a picture in the plane.

\begin{errbox}{Errors on pages 48 and 54}
On p.\,48 a \emph{disk} is defined as a set containing $\lambda x+\mu y$, for all its points $x,y$, whenever $|\lambda|+|\mu|\ge1$. The inequality is the wrong way round: it should be $|\lambda|+|\mu|\le1$. (Taken literally, the only disks would be subspaces.) A disk is then the same as a convex balanced set. The French is correct (p.\,83).

On p.\,54, in the last step of the proof above, an inequality has been turned round: the text says that $\lambda x$ is not in the set if $\lambda>0$, where the French has, correctly, $\lambda\le0$ (p.\,94). Two smaller errors are in the French as well: the set called $U$ there is the cone $C$, and the lemma cited is in Section 5, not Section 4.
\end{errbox}

Translated into the language of linear maps, the theorem takes its familiar form.

\begin{theorem}[Hahn--Banach, second form, \pg{55}]\label{thm:hb2}
Let $p$ be a continuous seminorm on $E$, and $x'$ a linear map $F\to\K$ on a subspace $F$, with $|\langle x,x'\rangle|\le p(x)$ on $F$. Then $x'$ extends to a linear map on all of $E$ satisfying the same inequality.
\end{theorem}

In particular every continuous linear map $F\to\K$ extends to $E$: an instrument built for part of a space can be extended to the whole without losing precision. And for each $x\neq0$ there is an $x'$ with $\langle x,x'\rangle=1$: no point is invisible.

\subsection{Convex sets are cut out by half-spaces}\label{sec:halfspace}

An inequality $\operatorname{Re}\langle x,x'\rangle\le a$ describes a closed \emph{half-space}: everything on one side of a hyperplane.

\begin{theorem}[Theorem 3, \pg{57}]\label{thm:half}
In a locally convex space, a closed convex set is the intersection of the closed half-spaces that contain it.
\end{theorem}
\begin{proof}
Let $A$ be closed and convex and $x\notin A$. As the space is locally convex there is an open convex neighbourhood $U$ of $0$ such that $x+U$ misses $A$. The set $O=\{a-x-u:\ a\in A,\ u\in U\}$ is open and convex and does not contain $0$. By Theorem~\ref{thm:hb1} some hyperplane through $0$ misses it. So there is a continuous real linear map $\ell$ with $\ell>0$ on $O$; that is, $\ell(a)>\ell(x)+\ell(u)$ for all $a$ and $u$. As $u$ varies, $\ell(u)$ takes some positive value $\delta$. So $\ell(a)\ge\ell(x)+\delta$ on $A$: the half-space $\{\ell\ge\ell(x)+\delta\}$ contains $A$ but not $x$.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1]
\begin{scope}
\clip(-2.6,-1.75)rectangle(2.6,1.75);
\fill[ink!14](0,0)ellipse(1.5 and 0.95);\draw[ink,thick](0,0)ellipse(1.5 and 0.95);
\foreach \t in {0,20,...,340}{\pgfmathsetmacro{\px}{1.5*cos(\t)}\pgfmathsetmacro{\py}{0.95*sin(\t)}\pgfmathsetmacro{\dx}{-1.5*sin(\t)}\pgfmathsetmacro{\dy}{0.95*cos(\t)}\draw[rust!75,thin](\px-3*\dx,\py-3*\dy)--(\px+3*\dx,\py+3*\dy);}
\end{scope}
\end{tikzpicture}
\caption{A convex set can be described from inside, by its points, or from outside, by the lines that do not cut it. Duality is the systematic use of the second description.}\label{fig:half}
\end{figure}

This gives a practical test that is used throughout analysis.

\begin{corollary}[\pg{58}]\label{cor:total}
The linear combinations of a set $A$ are dense in $E$ if and only if the only continuous linear map that vanishes on $A$ is zero.
\end{corollary}

A question about \emph{approximation} has become a question about \emph{uniqueness}, and uniqueness is often easier.

\begin{example}[Not in the book] Can every continuous function on $[0,1]$ be approximated uniformly by combinations of the exponentials $e^{sx}$ with $0\le s\le1$? By the corollary, suppose $\mu$ is a measure with $\int_0^1e^{sx}d\mu(x)=0$ for all $s\in[0,1]$. The left-hand side is an analytic function of $s$, defined for all complex $s$. It vanishes on an interval, so it vanishes identically, and so do its derivatives at $0$, which are the numbers $\int x^nd\mu$. Hence $\mu$ vanishes on all polynomials, which are dense by Weierstrass's theorem, and $\mu=0$. The answer is yes, and we have not had to approximate anything.
\end{example}

\subsection{The weak topology}\label{sec:weak}

Given a dual system, the most economical notion of closeness uses the instruments and nothing else.

\begin{definition}[\pg{59}]
The \emph{weak topology} $\sigma(E,E')$ is given by the seminorms $x\mapsto|\langle x,x'\rangle|$, for $x'\in E'$. Exchanging roles, we get the weak topology $\sigma(E',E)$ on $E'$.
\end{definition}

A sequence $x_n$ tends weakly to $x$ when $\langle x_n,x'\rangle\to\langle x,x'\rangle$ for each instrument separately. A weak neighbourhood tests only finitely many instruments, so in infinite dimension it contains a whole subspace of finite codimension: it is enormous.

\begin{example}\label{ex:en}
In $c_0$ let $e_n$ be the sequence with $1$ in place $n$ and $0$ elsewhere. For $x'\in\ell^1$ we have $\langle e_n,x'\rangle=x_n'\to0$. So $e_n\to0$ weakly, although $\|e_n\|=1$ for every $n$ \pg{89}. Each instrument eventually loses sight of the moving bump, though the bump never gets smaller.
\end{example}

Does the weak topology create new instruments, by making more linear maps continuous? No, and the proof is pure algebra.

\begin{proposition}[\pg{59}]\label{prop:weakdual}
The linear maps $E\to\K$ that are continuous for $\sigma(E,E')$ are exactly those given by the elements of $E'$.
\end{proposition}
\begin{proof}
If $\ell$ is weakly continuous, it is bounded on some set $\{x:|\langle x,x_i'\rangle|<1,\ i=1,\dots,n\}$. That set contains the subspace where all $\langle x,x'_i\rangle=0$, and a linear map bounded on a subspace is zero there. So $\ell$ vanishes wherever $x_1',\dots,x_n'$ all vanish. By linear algebra it is a combination of them.
\end{proof}

Since the original topology and the weak one have the same instruments, and closed convex sets are determined by instruments, we get at once:

\begin{theorem}[Theorem 4, \pg{60}]\label{thm:mazur}
A convex set is closed if and only if it is weakly closed.
\end{theorem}

Test this on Example~\ref{ex:en}. The points $e_n$ tend weakly to $0$ while staying at distance $1$. Yet $0$ must belong to the closed convex hull of $\{e_1,e_2,\dots\}$ for the original topology. And so it does:
\[\Bigl\|\frac{e_1+\cdots+e_n}n\Bigr\|=\frac1n\longrightarrow0.\]
Weak convergence can always be improved in this way: \emph{averages} of a weakly convergent sequence can be chosen to converge in the original sense. This is the bread and butter of the calculus of variations, where weak limits are easy to find and strong ones are wanted.

There is a companion theorem that is much less obvious.

\begin{theorem}[Theorem 4$'$, \pg{60}]\label{thm:wbdd}
A set is bounded if and only if it is weakly bounded.
\end{theorem}
\begin{proof}
Suppose first that $E$ is normed, and that for each $x'$ the numbers $\langle x,x'\rangle$, $x\in A$, are bounded. Look at the points of $A$ as linear maps on the Banach space $E'$. They are bounded at each point of $E'$, so by the Banach--Steinhaus theorem they are uniformly bounded in norm. By Theorem~\ref{thm:hb2} the norm of $x$ as a map on $E'$ is its norm in $E$. In general, apply this to the normed spaces attached to each continuous seminorm.
\end{proof}

Here the trick of exchanging points and instruments does real work. The hypothesis of the Banach--Steinhaus theorem, completeness, is needed for the space on which the maps act. That space is $E'$, which is always complete when $E$ is normed, even if $E$ is not.

\subsection{Polarity}\label{sec:polar}

We now build the machine that turns statements about $E$ into statements about $E'$.

\begin{definition}[\pg{62}]
The \emph{polar} of a set $A\subset E$ is $A^\circ=\{x'\in E':|\langle x,x'\rangle|\le1\text{ for all }x\in A\}$.
\end{definition}

The book distinguishes this ``absolute'' polar from a slightly more general one, which is also useful for cones. For disks they agree, and disks are all we need.

The polar of $A$ collects the instruments that never exceed $1$ on $A$. If $A$ is large, few instruments qualify, and $A^\circ$ is small. If $A$ is small, $A^\circ$ is large. In particular $(\lambda A)^\circ=\frac1\lambda A^\circ$ for $\lambda>0$.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.8]
\newcommand{\ax}{\draw[gray,thin](-2,0)--(2,0)(0,-1.8)--(0,1.8);}
\begin{scope}\ax\draw[ink,thick,fill=ink!12](-1,-1)rectangle(1,1);\node[below] at (0,-1.9){\small $A$: a square};\end{scope}
\begin{scope}[xshift=4.6cm]\ax\draw[rust,thick,fill=rust!12](1,0)--(0,1)--(-1,0)--(0,-1)--cycle;\node[below] at (0,-1.9){\small $A^\circ$: a diamond};\end{scope}
\begin{scope}[xshift=9.8cm]\ax\draw[ink,thick,fill=ink!12](0,0)ellipse(1.7 and 0.6);\node[below] at (0,-1.9){\small $B$: wide and low};\end{scope}
\begin{scope}[xshift=14.4cm]\ax\draw[rust,thick,fill=rust!12](0,0)ellipse(0.588 and 1.667);\node[below] at (0,-1.9){\small $B^\circ$: narrow and tall};\end{scope}
\end{tikzpicture}
\caption{Polar pairs in the plane. The corners of the square become the sides of the diamond, and conversely. Taking the polar twice returns the original set.}\label{fig:polar}
\end{figure}

\begin{theorem}[Bipolar theorem, \pg{62}]\label{thm:bipolar}
For any $A\subset E$, the set $A^{\circ\circ}$ is the smallest weakly closed disk containing $A$. In particular $A^{\circ\circ}=A$ if $A$ is a weakly closed disk.
\end{theorem}
\begin{proof}
$A^{\circ\circ}$ is a weakly closed disk containing $A$, being defined by the inequalities $|\langle x,x'\rangle|\le1$, $x'\in A^\circ$. Let $B$ be another, and $x_0\notin B$. By Theorem~\ref{thm:half}, used in the weak topology, some $x'$ satisfies $\operatorname{Re}\langle x,x'\rangle\le1$ on $B$ and $\operatorname{Re}\langle x_0,x'\rangle>1$ (the constant can be scaled to $1$ because $0\in B$ and $x_0$ is strictly separated from $B$). As $B$ is balanced, $|\langle x,x'\rangle|\le1$ on $B$, so $x'\in B^\circ\subset A^\circ$. Hence $x_0\notin A^{\circ\circ}$.
\end{proof}

So $A\mapsto A^\circ$ is a perfect correspondence between the weakly closed disks of $E$ and those of $E'$, and it reverses inclusions. This has a consequence that Grothendieck emphasises \pg{63}. In any such reversal, the largest thing contained in both $A$ and $B$ must go to the smallest thing containing both $A^\circ$ and $B^\circ$. So with no further work:
\[(A\cup B)^\circ=A^\circ\cap B^\circ,\qquad (A\cap B)^\circ=\overline{\Gamma}(A^\circ\cup B^\circ),\]
where $\overline\Gamma$ denotes the closed disk generated. The first formula is obvious. The second is not, and if one tries to prove it directly one finds oneself reproving the Hahn--Banach theorem.

\subsection{Neighbourhoods and bounded sets change places}\label{sec:swap}

We promised in Section~\ref{sec:bounded} that neighbourhoods of $0$ and bounded sets would turn out to be mirror images. Polarity is the mirror.

\paragraph{From $E$ to $E'$.} If $V$ is a neighbourhood of $0$ in $E$, its polar $V^\circ$ is a set of linear maps all bounded by $1$ on the same neighbourhood. Such a set is called \emph{equicontinuous}. It is a small set: it is bounded, and in fact more.

\begin{theorem}[Theorem 6, \pg{67}]\label{thm:alaoglu}
If $V$ is a neighbourhood of $0$ in $E$, then $V^\circ$ is compact for the weak topology $\sigma(E',E)$.
\end{theorem}
\begin{proof}
An element of $V^\circ$ is known once we know its value at each $x\in E$. As $V$ absorbs $x$, there is a number $r_x$, independent of $x'\in V^\circ$, with $|\langle x,x'\rangle|\le r_x$. So $V^\circ$ sits inside the product, over all $x\in E$, of the closed discs of radius $r_x$, and the weak topology is the product topology. By Tychonoff's theorem that product is compact. And $V^\circ$ is a closed part of it, because it is described by equations and inequalities (linearity, and the bound by $1$ on $V$) each of which involves only finitely many values.
\end{proof}

This is usually named after Alaoglu and Bourbaki. It is the restoration of crowding promised in Section~\ref{sec:gentle}. The unit ball of the dual of a Banach space is never compact for the norm in infinite dimension, but it is always compact for the weak topology.

\paragraph{From $E'$ back to $E$.} In the other direction, start with a family $\mathfrak S$ of bounded sets in $E$. Uniform convergence on the sets of $\mathfrak S$ defines a topology on $E'$, in which the polars $A^\circ$, $A\in\mathfrak S$, are basic neighbourhoods of $0$ \pg{65}. Large families give strong topologies, small ones weak topologies:
\begin{itemize}[itemsep=2pt]
\item $\mathfrak S=$ finite sets: the weak topology $\sigma(E',E)$;
\item $\mathfrak S=$ all bounded sets: the \emph{strong} topology. For a normed space it is given by the norm of the dual.
\end{itemize}

And every locally convex topology arises in this way from the other side:

\begin{proposition}[\pg{67}]\label{prop:Stop}
The topology of a locally convex space $E$ is the topology of uniform convergence on the equicontinuous subsets of $E'$.
\end{proposition}
\begin{proof}
Closed disks $V$ that are neighbourhoods of $0$ form a basis. By Theorem~\ref{thm:mazur} they are weakly closed, so $V=V^{\circ\circ}$ by the bipolar theorem. Thus $V$ is the set where the elements of the equicontinuous set $V^\circ$ are uniformly bounded by~$1$.
\end{proof}

So a locally convex space can be described without mentioning its topology at all. It is enough to give the dual system, and to say \emph{which subsets of $E'$ are declared equicontinuous}. This is a complete change of point of view, and it is the one Grothendieck works with from now on.

\begin{figure}[ht]\centering
\begin{tikzpicture}[every node/.style={font=\small,align=center},box/.style={draw=#1,thick,rounded corners=2pt,fill=#1!8,minimum width=4.6cm,minimum height=0.85cm}]
\node at (0,3.1){\textbf{\color{ink}in $E$}};\node at (8,3.1){\textbf{\color{rust}in $E'$}};
\node[box=ink](a)at(0,2.3){neighbourhoods of $0$};\node[box=rust](a2)at(8,2.3){equicontinuous sets};
\node[box=ink](b)at(0,1.15){bounded sets};\node[box=rust](b2)at(8,1.15){strong neighbourhoods of $0$};
\node[box=ink](c)at(0,0){closed subspaces};\node[box=rust](c2)at(8,0){weakly closed subspaces};
\node[box=ink](d)at(0,-1.15){intersection};\node[box=rust](d2)at(8,-1.15){closed disk generated by the union};
\foreach\i in{a,b,c,d}\draw[<->,thick,gray](\i)--node[above,text=black]{polar}(\i2);
\end{tikzpicture}
\caption{The dictionary. Reading a line from left to right or from right to left, large becomes small and small becomes large.}\label{fig:dict}
\end{figure}

\subsection{Mackey's theorem}\label{sec:mackey}

We can now answer the question raised in Section~\ref{sec:gentle}: if two notions of closeness on $E$ have the same instruments, how different can they be? Call a locally convex topology on $E$ \emph{compatible} with the pairing if its continuous linear maps are exactly the elements of $E'$.

\begin{theorem}[Mackey, \pg{70}]\label{thm:mackey}
A locally convex topology on $E$ is compatible with the pairing if and only if it is the topology of uniform convergence on some family of weakly compact disks of $E'$ which together cover $E'$.
\end{theorem}
\begin{proof}
If the topology is compatible, it is the topology of uniform convergence on the polars $V^\circ$ of neighbourhoods (Proposition~\ref{prop:Stop}). These are weakly compact disks by Theorem~\ref{thm:alaoglu}, and they cover $E'$ since each continuous linear map is bounded by $1$ on some neighbourhood.

Conversely, let the topology be uniform convergence on weakly compact disks covering $E'$. We may add to the family all scalings, and the disks generated by finitely many of its members, which are again weakly compact. Each $x'\in E'$ is then continuous, since it lies in one of the disks. The point is that there are no others. Let $\ell:E\to\K$ be linear and continuous. Then $|\ell|\le1$ on the polar $A^\circ$ of some weakly compact disk $A\subset E'$ in the family. Consider $A$ inside the space $E^*$ of \emph{all} linear maps $E\to\K$, paired with $E$. Since $A$ is compact it is closed there. So by the bipolar theorem, applied to the pair $(E^*,E)$, we have $A=A^{\circ\circ}$. But $\ell$ is bounded by $1$ on $A^\circ$, which says that $\ell\in A^{\circ\circ}=A$. So $\ell\in E'$.
\end{proof}

The role of compactness is beautifully clear here. It guarantees that $A$ remains closed when the space around it is enlarged, so that no new linear map can slip in.

It follows that among the compatible topologies there is a coarsest, the weak topology $\sigma(E,E')$, and a finest, uniform convergence on \emph{all} weakly compact disks of $E'$. The finest is called the \emph{Mackey topology} $\tau(E,E')$, and the compatible topologies are exactly the locally convex ones in between.

\begin{figure}[ht]\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\draw[ink,very thick,-stealth](0,0)--(10.6,0);
\foreach\x/\t in{0.6/{$\sigma(E,E')$\\weak},5/{the given\\topology},9.6/{$\tau(E,E')$\\Mackey}}{\fill[ink](\x,0)circle(2.6pt);\node[above,align=center]at(\x,0.12){\t};}
\node[below]at(0.6,-0.1){fewest neighbourhoods};\node[below]at(9.6,-0.1){most neighbourhoods};
\draw[decorate,decoration={brace,mirror,amplitude=6pt},thick,rust](0.6,-0.75)--(9.6,-0.75);
\node[below,align=center]at(5.1,-0.95){\textbf{the same throughout:} the dual, the closed convex sets, the bounded sets\\\textbf{not the same:} convergent sequences, compact sets, completeness};
\end{tikzpicture}
\caption{All the topologies with a given dual. For a metrisable space the given topology is always the one on the far right \pg{71}.}\label{fig:mackey}
\end{figure}

Mackey's theorem tells us how much freedom the instruments leave. It is a strong statement about what duality can see (convexity, boundedness) and what it cannot (convergence and compactness as such). From this point on, it is natural to regard the pair $(E,E')$ as the primary object and the topology as a choice made afterwards.

\begin{errbox}{Errors on pages 60, 70 and 71}
On p.\,60, in the proof of Theorem 4, ``a complete LCTVS'' should be ``a \emph{complex} LCTVS'': the sentence compares a complex space with the real space underlying it. The French has \emph{complexe} (p.\,104).

On p.\,70, Definition 12 describes the Mackey topology on $E$ as uniform convergence on the weakly compact disks of $E$; it should be \emph{of $E'$}, as in the French (p.\,123).

On p.\,71, Exercise 3(a) asks us to show that if $E$ is complete, $F$ a subspace and $x$ in the closure of $F$, then $x=\sum\lambda_ix_i$ with $(x_i)$ a bounded sequence in $F$ and $(\lambda_i)$ summable. As it stands this is false. The French has \emph{m\'etrisable complet} (p.\,125), and the first word has been lost. Take $E=\R^I$ with $I$ uncountable, and $F$ the families with finitely many nonzero entries. The family with every entry equal to $1$ is in the closure of $F$, but a countable sum of elements of $F$ has only countably many nonzero entries.
\end{errbox}

\subsection{Three exercises to try}
\begin{enumerate}[itemsep=3pt]
\item \pg{61} Show that a sequence $(x_n)$ tends weakly to $a$ if and only if $a$ belongs to the closed convex hull of every subsequence. \emph{(Weak convergence stated without mentioning a single instrument.)}
\item \pg{61} Show that an infinite-dimensional normed space is never complete for its weak topology. \emph{(Its weak completion is the space of all linear maps $E'\to\K$, continuous or not.)}
\item \pg{67} Deduce the second form of the Hahn--Banach theorem from the bipolar theorem. \emph{(So the two are the same theorem in different clothes.)}
\end{enumerate}

%% file: s5.tex
\section{Duality II: crossing over}\label{sec:dual2}
\begin{center}\small\color{rust} Chapter 2 of the book, Sections 12 and 14 to 18, pp.\ 68--98\end{center}

With the dictionary in hand, Grothendieck puts it to use. What happens if we cross to the dual and then cross again? How do subspaces, quotients and maps look from the other side? When does a compact set go over to a compact set? The answers fill the second half of the chapter.

\subsection{There and back: the bidual}\label{sec:bidual}

Give $E'$ its strong topology, uniform convergence on bounded sets, and take its dual. The result is the \emph{bidual} $E''$. Each point $x\in E$ defines an instrument on $E'$, namely $x'\mapsto\langle x,x'\rangle$, so $E$ sits inside $E''$. Is there anything else there?

\begin{definition}[\pg{69}]
$E$ is \emph{reflexive} if $E''=E$: every instrument on the space of instruments is a point.
\end{definition}

\begin{theorem}[Theorem 8, \pg{69}]\label{thm:reflexive}
$E$ is reflexive if and only if its bounded sets are relatively compact for the weak topology. For a normed space, this means that the unit ball is weakly compact.
\end{theorem}
\begin{proof}
The strong topology on $E'$ is compatible with the pairing exactly when it is given by a family of weakly compact disks in $E$, by Theorem~\ref{thm:mackey} with the roles exchanged. It is given by the bounded closed disks of $E$. So these must be weakly compact, and this is also enough.
\end{proof}

An algebraic question, whether there are points missing, has the same answer as a question about crowding.

\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{5.6cm}@{}}\toprule
$E$ & $E'$ & $E''$ & \\\midrule
$\ell^p$, $1<p<\infty$ & $\ell^q$ & $\ell^p$ & reflexive ($\frac1p+\frac1q=1$)\\
$c_0$ & $\ell^1$ & $\ell^\infty$ & not reflexive: the constant sequence $1$ is in $E''$, not in $E$\\
$\ell^1$ & $\ell^\infty$ & larger than $\ell^1$ & not reflexive\\
$\sE(U)$ & distributions & $\sE(U)$ & reflexive, since bounded sets are even relatively compact\\\bottomrule
\end{tabular}
\end{center}

The case of $c_0$ shows how points can go missing. The sequences $u_n=(1,\dots,1,0,0,\dots)$, with $n$ ones, are bounded, and every instrument $x'\in\ell^1$ gives readings $\langle u_n,x'\rangle$ that settle down to a limit. All the evidence points to a limiting object. But it would have to be the constant sequence $1$, which is not in $c_0$ \pg{89}. The bidual supplies the missing point.

\begin{remark}
Terminology has shifted. Grothendieck gives $E''$ the topology of uniform convergence on equicontinuous sets, so that $E$ is always a topological subspace, and only the question of missing points remains. Later authors, following Bourbaki, call this property \emph{semi-reflexive}, and reserve \emph{reflexive} for the case where the \emph{strong} topology of $E''$ also returns the original one. For normed spaces there is no difference.
\end{remark}

\begin{later}{What was already known: James's space}
Reflexivity asks that the \emph{natural} map $E\to E''$ be onto. It is not enough that $E$ and $E''$ happen to be isomorphic. In 1951 R.~C.~James constructed a Banach space that is isometric to its bidual, although the natural image of $E$ in $E''$ falls short of it by exactly one dimension \cite{James}. It is a useful warning, and one that would later become second nature in Grothendieck's circle: what matters is not whether two things are isomorphic, but whether a given map between them is an isomorphism.
\end{later}

\subsection{Grothendieck's completeness theorem}\label{sec:complete}

The next result is his own. He announced it in 1950, at the very start of his work in Nancy \cite{Gro50}.

If a space is not complete, we can add the missing limits. In general the new points are rather ghostly objects, defined as Cauchy filters. The theorem says who they really are.

\begin{theorem}[Theorem 10, Corollary 2, \pg{73}]\label{thm:completion}
Let $E$ be a Hausdorff locally convex space. Its completion $\widehat E$ is the space of those linear maps $z:E'\to\K$ whose restriction to every equicontinuous set is weakly continuous, with the topology of uniform convergence on equicontinuous sets.
\end{theorem}

\begin{corollary}[\pg{73}]\label{cor:complete}
$E$ is complete if and only if every linear map $E'\to\K$ that is weakly continuous on each equicontinuous set is weakly continuous on all of $E'$.
\end{corollary}

Recall that equicontinuous sets are small, and weakly compact when closed. So the condition on $z$ is a piecemeal one: $z$ behaves well on each compact piece of $E'$. The theorem says that \emph{completeness of $E$ is the ability to glue}: whatever is continuous on every piece is continuous, period.

\begin{proof}[Proof of the theorem]
Call the space described $\widetilde E$. It contains $E$, with the right topology by Proposition~\ref{prop:Stop}. We must show that it is complete and that $E$ is dense in it.

\emph{Complete.} A uniform limit of continuous functions is continuous, and a limit of linear maps is linear. So a Cauchy family in $\widetilde E$ converges, uniformly on each equicontinuous set, to an element of $\widetilde E$.

\emph{Dense.} By Corollary~\ref{cor:total} we must show that a continuous linear map $\ell:\widetilde E\to\K$ that vanishes on $E$ is zero. So let us find all the instruments on $\widetilde E$. Its topology is uniform convergence on the weakly closed equicontinuous disks $A\subset E'$. Such an $A$ is compact for $\sigma(E',E)$. By the definition of $\widetilde E$, every $z\in\widetilde E$ is continuous on $A$. So $A$ is still compact when tested by all of $\widetilde E$, that is, for $\sigma(E',\widetilde E)$. Mackey's theorem now applies to the pair $(\widetilde E,E')$ and says that the instruments on $\widetilde E$ are the elements of $E'$, and no others. So $\ell$ is some $x'\in E'$. As it vanishes on $E$, it is zero.
\end{proof}

It is worth reading this proof twice. There is no computation in it. The new space is described by a property, and the description is precise enough that Mackey's theorem can be quoted for it. The hard point, density, becomes the statement that $\widetilde E$ has no more instruments than $E$ had.

\subsection{Subspaces and quotients}\label{sec:subquot}

Let $F$ be a closed subspace of $E$. There are two ways to make a smaller space out of the pair: keep only $F$, or ignore $F$ by passing to $E/F$. Duality exchanges them. Write $F^\circ$ for the instruments that vanish on $F$.

\begin{proposition}[\pg{76}]\label{prop:subquot}
The dual of the quotient $E/F$ is the subspace $F^\circ$ of $E'$. The dual of the subspace $F$ is the quotient $E'/F^\circ$.
\end{proposition}
\begin{proof}
An instrument on $E/F$ is the same as an instrument on $E$ that cannot tell apart points differing by an element of $F$, that is, one that vanishes on $F$. For the second statement, restrict instruments from $E$ to $F$. By the Hahn--Banach theorem we obtain all the instruments on $F$, and two of them have the same restriction exactly when they differ by an element of $F^\circ$.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[>=stealth,every node/.style={font=\normalsize}]
\node(F)at(0,1.5){$F$};\node(E)at(3,1.5){$E$};\node(Q)at(6,1.5){$E/F$};
\node(F2)at(0,0){$E'/F^\circ$};\node(E2)at(3,0){$E'$};\node(Q2)at(6,0){$F^\circ$};
\draw[ink,thick,{Hooks[right]}->](F)--node[above]{\small inclusion}(E);\draw[ink,thick,->>](E)--node[above]{\small projection}(Q);
\draw[rust,thick,{Hooks[right]}->](Q2)--node[below]{\small inclusion}(E2);\draw[rust,thick,->>](E2)--node[below]{\small restriction}(F2);
\foreach\a/\b in{F/F2,E/E2,Q/Q2}\draw[gray,densely dotted,thick](\a)--(\b);
\node[right,align=left]at(7,1.5){\small a space, a part of it,\\\small and what is left};\node[right,align=left]at(7,0){\small their duals: the arrows\\\small turn round};
\end{tikzpicture}
\caption{Duality reverses arrows, and exchanges inclusions with projections.}\label{fig:exact}
\end{figure}

This is one of the places where there is a real thread to the later work, and it should be neither missed nor exaggerated. A diagram like the top row of Figure~\ref{fig:exact} is what is now called a short exact sequence, and an operation that reverses arrows is a contravariant functor. The question whether an operation carries exact sequences to exact sequences is at the centre of homological algebra, on which Grothendieck published a famous paper in 1957. The course uses none of these words. But the question it asks about topologies is of just this kind, and the answer is instructive.

As vector spaces, the correspondence in the proposition is perfect. As \emph{topological} vector spaces it is not. If every dual is given its weak topology, all goes well. If every dual is given its strong topology, both halves can fail: the strong topology of $F'$ can be strictly coarser than the quotient topology of $E'/F^\circ$, even when $E$ is a Fr\'echet space; and the strong topology of $(E/F)'$ agrees with that of $F^\circ$ only if every bounded set in $E/F$ comes from a bounded set in $E$, which is not always so \pg{77}. For normed spaces the difficulties disappear \pg{87}. Much of Chapter~4 of the book is about finding the class of spaces in which they can be controlled.

\begin{errbox}{Error on page 77}
In the proof of part 2 of Proposition 21, the reference ``by Proposition 21'' for the dual of a quotient should be to Proposition 20. The French has the same error (p.\,134).
\end{errbox}

\paragraph{Products.} There is a similar exchange for infinite products. The dual of a product $\prod E_i$ is the direct \emph{sum} of the duals $E_i'$: families in which only finitely many entries are nonzero \pg{78}. The reason is the finiteness built into the product topology. A neighbourhood of $0$ restricts only finitely many coordinates, and an instrument bounded on it must ignore all the others.

\subsection{Transposes}\label{sec:transpose}

A continuous linear map $u:E\to F$ carries points of $E$ to points of $F$. It carries instruments the other way: given an instrument $y'$ on $F$, first apply $u$ and then read $y'$. The result is an instrument on $E$, written $u'(y')$. So the \emph{transpose} $u':F'\to E'$ is defined by
\[\langle x,u'(y')\rangle=\langle u(x),y'\rangle .\]
For matrices this is the ordinary transpose. We have $(u\circ v)'=v'\circ u'$. Everything one might want to know about $u$ can be read from $u'$:

\begin{center}\small\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}>{\raggedright}p{6.6cm}>{\raggedright\arraybackslash}p{7.3cm}@{}}\toprule
$u:E\to F$ & $u':F'\to E'$\\\midrule
$u$ has dense image & $u'$ is one-to-one \ \pg{82}\\
$u$ is one-to-one & $u'$ has weakly dense image \ \pg{82}\\
the weak topology of $u(E)$ is the quotient of that of $E$ & $u'$ has weakly closed image \ \pg{82}\\
$u$ is continuous & $u'$ exists, and carries equicontinuous sets to equicontinuous sets \ \pg{83}\\
$u$ is an isomorphism onto its image & every equicontinuous set in $E'$ is the image of one in $F'$ \ \pg{84}\\\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of the first line]
By Corollary~\ref{cor:total}, $u(E)$ is dense if and only if the only $y'$ vanishing on $u(E)$ is $0$. But $y'$ vanishes on $u(E)$ exactly when $\langle x,u'(y')\rangle=0$ for all $x$, that is, when $u'(y')=0$.
\end{proof}

Again a question of existence, whether $u(x)=y$ can be solved approximately for every $y$, has become a question of uniqueness, whether $u'(y')=0$ forces $y'=0$.

\begin{example}[The simplest differential equation. Not in the book]
Let $D:\sE(\R)\to\sE(\R)$ be differentiation. Its transpose acts on distributions of compact support, and up to sign it is again differentiation: $\langle f,D'T\rangle=\langle f',T\rangle$. If $D'T=0$ then $T$ is a constant, and a constant with compact support is zero. So $D'$ is one-to-one, and the image of $D$ is dense. In this case we know more, since every smooth function has a primitive. The image of $D'$ consists of the $T$ with $\langle1,T\rangle=0$: precisely the instruments that vanish on the kernel of $D$, which consists of the constants. For a general differential operator none of this is obvious, and the strategy of proving uniqueness on the dual side in order to get existence on the original side is one of the main tools of the modern theory of partial differential equations.
\end{example}

To pass from \emph{dense} image to \emph{all} of $F$ one needs to know that the image is closed. For Fr\'echet spaces there is a beautiful theorem that settles this, but it needs tools from Chapter~4 of the book, and we shall meet it in Section~8.

\subsection{Normed spaces: two universal spaces}\label{sec:universal}

For normed spaces the theory takes a simple form \pp{86--89}. The strong topology on the dual comes from the norm $\|x'\|=\sup_{\|x\|\le1}|\langle x,x'\rangle|$; the unit balls of $E$ and $E'$ are polar to each other; $E$ sits in $E''$ with its own norm; and $\|u'\|=\|u\|$. A pretty consequence shows what the weakly compact ball is good for.

\begin{proposition}[\pg{86}]
Every normed space is, with its norm, a subspace of $C(K)$ for some compact space~$K$. If it is separable, we may take $K=[0,1]$ \pg{88}.
\end{proposition}
\begin{proof}
Let $K$ be the unit ball of $E'$ with the weak topology, which is compact by Theorem~\ref{thm:alaoglu}. Regard $x\in E$ as the function $x'\mapsto\langle x,x'\rangle$ on $K$. It is continuous, and its maximum modulus is $\|x\|$ by the Hahn--Banach theorem. If $E$ is separable, $K$ is metrisable. Every compact metrisable space is a continuous image of the Cantor set, so $C(K)$ sits inside $C(\text{Cantor set})$; and a continuous function on the Cantor set extends to $[0,1]$ by joining the values linearly across the gaps, which preserves the norm.
\end{proof}

Put this next to the result of Section~\ref{sec:banach} that every separable Banach space is a quotient of $\ell^1$. Every separable Banach space lies \emph{between} the same two concrete spaces.

\begin{figure}[ht]\centering
\begin{tikzpicture}[>=stealth]
\node[draw=ink,thick,rounded corners=2pt,fill=ink!8,minimum width=2cm,minimum height=0.9cm](l)at(0,0){$\ell^1$};
\node[draw=gray,thick,dashed,rounded corners=2pt,minimum width=3.6cm,minimum height=0.9cm](e)at(5,0){any separable $E$};
\node[draw=rust,thick,rounded corners=2pt,fill=rust!8,minimum width=2.2cm,minimum height=0.9cm](c)at(10.2,0){$C[0,1]$};
\draw[->>,thick,ink](l)--node[above]{\small quotient}(e);\draw[{Hooks[right]}->,thick,rust](e)--node[above]{\small subspace}(c);
\end{tikzpicture}
\caption{Two universal spaces. One projects onto every separable Banach space; the other contains every one.}
\end{figure}

It is tempting to think that such theorems classify something. They do not: all the difficulty has moved into the closed subspaces of $\ell^1$ and of $C[0,1]$, about which we know very little in general. But they show Grothendieck's instinct that individual spaces are best understood through maps from and to well-chosen others.

\subsection{Compactness is shared}\label{sec:compactsym}

The last section of the chapter \pp{89--98} is about compactness. Its main idea can be explained with a table of numbers. Grothendieck gives this elementary version as an exercise \pg{96}, but it is really the key to the whole section.

Take two sets $A$ and $B$ and a bounded function $u(x,y)$ on $A\times B$: a table with rows labelled by $x\in A$ and columns labelled by $y\in B$. Each row is a function on $B$, and each column is a function on $A$. Measure the distance between two rows by their greatest difference, and likewise for columns.

\begin{proposition}\label{prop:table}
The set of rows is precompact if and only if the set of columns is.
\end{proposition}
\begin{proof}
Suppose the rows are precompact, and let $\eps>0$. There are finitely many rows $x_1,\dots,x_n$ such that every row is within $\eps$ of one of them. Now sort the columns by looking only at these $n$ rows. Each column gives $n$ bounded numbers $u(x_1,y),\dots,u(x_n,y)$, so the columns fall into finitely many groups, within each of which these $n$ numbers vary by less than $\eps$. Take two columns $y,z$ in the same group, and any row $x$. Choose $x_i$ within $\eps$ of $x$. Then
\[|u(x,y)-u(x,z)|\le|u(x,y)-u(x_i,y)|+|u(x_i,y)-u(x_i,z)|+|u(x_i,z)-u(x,z)|<3\eps.\]
So the columns are covered by finitely many sets of diameter at most $3\eps$. The other direction is the same with the roles exchanged.
\end{proof}

\begin{figure}[ht]\centering
\begin{tikzpicture}[x=0.62cm,y=0.42cm]
\foreach\c in{0,1,2,3}\fill[ink!10](\c,0)rectangle(\c+1,8);\foreach\c in{4,5,6}\fill[gray!12](\c,0)rectangle(\c+1,8);\foreach\c in{7,8,9,10,11}\fill[ink!10](\c,0)rectangle(\c+1,8);
\foreach\r in{1,4,6}{\fill[rust!45](0,\r)rectangle(12,\r+1);}
\draw[gray!70](0,0)grid[xstep=1,ystep=1](12,8);\draw[thick](0,0)rectangle(12,8);
\draw[very thick,ink](4,-0.2)--(4,8.2)(7,-0.2)--(7,8.2);
\node[left,rust]at(-0.1,6.5){\small$x_1$};\node[left,rust]at(-0.1,4.5){\small$x_2$};\node[left,rust]at(-0.1,1.5){\small$x_3$};
\node[below,ink]at(2,-0.2){\small group 1};\node[below,ink]at(5.5,-0.2){\small group 2};\node[below,ink]at(9.5,-0.2){\small group 3};
\node[right,align=left]at(12.6,4){\small Finitely many typical rows\\\small (brown) are enough to sort\\\small the columns into finitely\\\small many groups.};
\end{tikzpicture}
\caption{The proof of Proposition~\ref{prop:table}. If the rows are almost finite in number, so are the columns.}\label{fig:table}
\end{figure}

Now let $u:E\to F$ be a continuous linear map between Banach spaces. Let $A$ be the unit ball of $E$, $B$ the unit ball of $F'$, and fill the table with the numbers $\langle u(x),y'\rangle=\langle x,u'(y')\rangle$. The distance between two rows is the norm distance between $u(x_1)$ and $u(x_2)$ in $F$, by the Hahn--Banach theorem. The distance between two columns is the norm distance between $u'(y_1')$ and $u'(y_2')$ in $E'$. Call $u$ \emph{compact} if it sends the unit ball to a relatively compact set. Then the proposition says:

\begin{theorem}[\pg{93}]\label{thm:schauder}
A continuous linear map between Banach spaces is compact if and only if its transpose is compact.
\end{theorem}

This is due to Schauder. Grothendieck's Theorem 12 \pg{91} is the same argument in full generality: any family of bounded sets on one side, any family on the other, and compactness of $u$ on the first for the topology given by the second. In each case what is really being said is that a function of two variables is uniformly continuous on a product, and such a statement has no preferred side.

\begin{corollary}[\pg{93}]
In a locally convex space $E$, the bounded sets are precompact if and only if the equicontinuous sets of $E'$ are relatively compact for the strong topology.
\end{corollary}

This applies to the Montel spaces of Section~\ref{sec:smooth}, such as $\sE(U)$. It explains, for example, why for distributions of compact support a weakly convergent sequence is automatically strongly convergent.

\paragraph{Weak compactness.} There is a parallel theorem in which ``compact'' is replaced by ``weakly compact''. It involves the bitranspose $u'':E''\to F''$, which extends $u$ to the missing points.

\begin{theorem}[Theorem 13 and its corollaries, \pp{94--95}]\label{thm:gantmacher}
For a continuous linear map $u:E\to F$ between Banach spaces the following are equivalent:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item $u$ is weakly compact: the image of the unit ball is relatively weakly compact;
\item $u''$ maps $E''$ into $F$;
\item $u'$ is weakly compact.
\end{enumerate}
\end{theorem}

Condition (b) has a vivid meaning. The ideal points of $E''$, which $E$ lacks, become genuine points after $u$ is applied. A weakly compact map repairs the defects of its source. When $u$ is the identity map of $E$, all three conditions say that $E$ is reflexive, and we recover the fact that a Banach space is reflexive if and only if its dual is \pg{96}.

\paragraph{A surprise in $\ell^1$.} In general, weak compactness is much weaker than compactness. But there is a remarkable exception, given as an exercise \pg{89}: \emph{in $\ell^1$ a weakly convergent sequence converges in norm.} The moving bump of Example~\ref{ex:en}, invisible to the instruments on $c_0$, is fully visible in $\ell^1$, because the instruments there are arbitrary bounded sequences, and one of them can be designed to keep up with any sequence of bumps. It follows that in $\ell^1$ the weakly compact sets are the compact ones \pg{96}, and that a great many quotient maps $\ell^1\to E$ do not split: if the sequence $(e_n)$ tends weakly to $0$ in $E$ without converging in norm, no continuous linear choice of representatives in $\ell^1$ is possible, for it would send $(e_n)$ to a weakly convergent sequence, hence a norm convergent one \pg{89}.

This property of $\ell^1$ will return at the end of the book, on a much larger scale, as the theory of weak compactness in spaces of integrable functions.

\subsection{Taking stock}

It is worth asking what kind of theory this is. There are few estimates in the chapter, and only two theorems with a real existence proof behind them: Hahn--Banach, which rests on Zorn's lemma, and the compactness theorem~\ref{thm:alaoglu}, which rests on Tychonoff's. Everything else is translation. But the translations are not empty. Each time, something that was hard to see on one side becomes easy on the other:

\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}>{\raggedright}p{6.6cm}>{\raggedright\arraybackslash}p{7.2cm}@{}}\toprule
A question about $E$ & becomes a question about $E'$\\\midrule
Can everything be approximated from $A$? & Does vanishing on $A$ force vanishing?\\
Is $E$ complete? & Does continuity on each compact piece give continuity?\\
Are there points missing from $E$? & (and in $E$ itself) Are bounded sets weakly compact?\\
Can $u(x)=y$ be solved approximately? & Is $u'$ one-to-one?\\
Is $u$ compact? & Is $u'$ compact?\\\bottomrule
\end{tabular}
\end{center}

What the chapter does \emph{not} do is say which spaces have good properties. It speaks of ``the most general locally convex spaces'', in Grothendieck's words \pg{46}, and leaves special classes for later. The first of these classes come from the question left open at the end of Section~\ref{sec:nonorm}: for which spaces does the Banach--Steinhaus theorem hold? With the dictionary we can now say what that means on the other side. It asks that every weakly bounded set of instruments be equicontinuous. The bounded sets of $E'$ should be no larger than they have to be. That is where Chapter~3 begins.

\subsection{Four exercises to try}
\begin{enumerate}[itemsep=3pt]
\item \pg{88} Let $F$ be a closed subspace of a normed space $E$. Show that if $F$ and $E/F$ are reflexive, so is $E$. \emph{(Chase an element of $E''$ round Figure~\ref{fig:exact}.)}
\item \pg{89} Show that in $\ell^1$ a sequence that converges weakly converges in norm. \emph{(Hard. Argue by contradiction, and build one bounded sequence of signs that detects infinitely many bumps.)}
\item \pg{96} Let $f$ be a bounded function on a group $G$. Show that the left translates of $f$ form a relatively compact set, for uniform convergence, if and only if the right translates do. \emph{(What is the table? Such functions are called almost periodic.)}
\item \pg{98} Show that an infinite-dimensional Banach space with separable dual contains a sequence $x_n\to0$ weakly, and $x_n'\in E'$ with $x_n'\to0$ for $\sigma(E',E)$, such that $\langle x_n,x_n'\rangle=1$ for all $n$. \emph{(So a pairing that is continuous in each variable need not be continuous along a sequence in both.)}
\end{enumerate}

%% file: s6.tex
\section{Spaces of maps, and the remark on page 124}\label{sec:maps}
\begin{center}\small\color{rust} Chapter 3 of the book, pp.\ 99--135\end{center}

Chapter 3 opens with a disclaimer. The development is easy, Grothendieck says, and we meet no truly new theorems \pg{99}. This is true, and it is misleading. The chapter does three things that matter a good deal. It finds the right hypothesis for the Banach--Steinhaus theorem. It explains why a product of two variables is a more delicate thing than one expects. And in three quiet pages it introduces an operation that multiplies spaces together, and with it a remark that kept analysts busy for twenty years.

\subsection{Maps as points}

Let $L(E,F)$ be the set of continuous linear maps from $E$ to $F$. It is a vector space, and we want to say when two maps are close. As with the dual in Section~\ref{sec:swap}, we choose a family of bounded sets in $E$ and ask for uniform convergence on each of them \pg{99}. With finite sets we get \emph{pointwise} convergence, written $L_s(E,F)$; with all bounded sets we get \emph{bounded} convergence, $L_b(E,F)$. For Banach spaces the latter is given by the norm of a map. The dual is the special case $F=\K$.

There is one general question to settle before anything else: when is such a space complete? The answer is as simple as one could hope. $L(E,F)$ is complete if and only if $F$ and the dual $E'$ are \pg{101}. (For this $E$ should carry its Mackey topology.) So nothing new can go wrong in a space of maps that had not already gone wrong in one of its two ingredients.

\subsection{Barrelled spaces}\label{sec:barrel}

We left Section~\ref{sec:nonorm} with a question. The Banach--Steinhaus theorem was proved for complete metrisable spaces, but it holds for others. What does it really need?

\begin{definition}[\pg{106}]
A \emph{barrel} in $E$ is a closed disk that absorbs every point. $E$ is \emph{barrelled} if every barrel is a neighbourhood of $0$.
\end{definition}

The word is Bourbaki's (\emph{tonneau}). A barrel is a shape that contains a piece of every line through the origin. One would think that such a set must contain a ball. In finite dimension it must. In infinite dimension the pieces might become shorter and shorter as the direction varies, and then the barrel contains no neighbourhood of $0$ at all.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=0.92]
\begin{scope}
\draw[ink,thick,fill=ink!10] plot[smooth cycle,tension=0.7] coordinates{(1.7,0.3)(1.0,1.1)(-0.3,1.25)(-1.4,0.6)(-1.7,-0.3)(-1.0,-1.1)(0.3,-1.25)(1.4,-0.6)};
\draw[rust,thick,fill=rust!18](0,0)circle(0.75);
\foreach\a in{10,50,90,130,170}\draw[gray,thin](\a:2)--(\a+180:2);
\fill(0,0)circle(1.6pt);
\node[below,align=center]at(0,-2.05){\small A barrel meets every line in a\\\small segment. Here it contains a ball.};\end{scope}
\begin{scope}[xshift=7.4cm]
\draw[->,gray](-0.3,-1.2)--(5,-1.2);
\foreach\n/\h in{1/2.4,2/1.2,3/0.8,4/0.6,5/0.48,6/0.4,7/0.343,8/0.3}{\draw[ink,line width=5pt](\n*0.55,-1.2)--(\n*0.55,-1.2+\h);}
\node at(4.85,-1.0){\small$\cdots$};\draw[rust,densely dashed,thick](0,-1.0)--(4.7,-1.0);
\node[below,align=center]at(2.4,-1.4){\small In infinitely many directions the\\\small segments may shrink to nothing: no\\\small ball, however small, fits inside.};\end{scope}
\end{tikzpicture}
\caption{What can go wrong with a barrel. On the right, each bar is the length of the barrel in one of infinitely many directions.}\label{fig:barrel}
\end{figure}

\begin{example}[Not in the book]\label{ex:notbarrel}
Let $E$ be the space of sequences with only finitely many nonzero terms, with the norm $\sup|x_n|$. The set $\{x:|x_n|\le\frac1n\text{ for all }n\}$ is a barrel, but it contains no ball, since it does not contain any multiple $r e_n$ with $n>1/r$. On this space the instruments $x\mapsto nx_n$ are bounded at each point, but not uniformly: the Banach--Steinhaus theorem fails.
\end{example}

\begin{theorem}[\pp{106--107}]\label{thm:barrel}
The conclusion of the Banach--Steinhaus theorem holds for all continuous linear maps from $E$ into all locally convex spaces if and only if $E$ is barrelled. Every Fr\'echet space is barrelled.
\end{theorem}
\begin{proof}
Cross to the dual. If $B$ is a barrel, each $x$ lies in some multiple of $B$, so $B^\circ$ is bounded at each $x$: it is a \emph{weakly bounded} set of instruments. If $A'$ is a weakly bounded set, its polar in $E$ is a barrel. So by the bipolar theorem barrels correspond to weakly bounded sets, as neighbourhoods correspond to equicontinuous sets. To say that every barrel is a neighbourhood is therefore to say that every pointwise bounded set of instruments is equicontinuous. That is the theorem for maps into $\K$. For maps into $F$, repeat the proof of Theorem~\ref{thm:bs}: the set $\bigcap_{u\in M}u^{-1}(V)$, with $V$ a closed disk, is a barrel.

If $E$ is Fr\'echet and $B$ a barrel, then $E=\bigcup nB$. By Baire's theorem $B$ has an interior point, and then $B-B=2B$ is a neighbourhood of $0$.
\end{proof}

Notice what has happened to the proof of the old theorem. It has been cut in two at the right place. One half is pure duality, and applies to every space. The other half, using Baire's theorem, merely shows that a certain class of spaces has the required property. Other classes can now be admitted by other arguments, and they are. Quotients and products of barrelled spaces are barrelled \pg{107}, and so are the inductive limits of Chapter 4, which include Schwartz's space of test functions, where Baire's theorem is of no use at all.

What survives when $E$ is not barrelled? There is a consolation prize. In \emph{any} space, a set of maps that is bounded at each point is bounded, uniformly, on each complete bounded disk.

\begin{theorem}[Banach--Steinhaus--Mackey, \pg{103}]\label{thm:bm}
Let $M\subset L(E,F)$ be bounded at each point of $E$, and let $A$ be a complete bounded disk in $E$. Then $\bigcup_{u\in M}u(A)$ is bounded.
\end{theorem}
\begin{proof}
Forget everything outside $A$. Let $E_A$ be the space spanned by $A$, with the norm for which $A$ is the unit ball. Because $A$ is complete, $E_A$ is a Banach space \pg{105}. The ordinary Banach--Steinhaus theorem, applied to the restrictions of the maps to $E_A$, finishes the proof.
\end{proof}

The little Banach space $E_A$, manufactured on the spot from a single bounded set, is one of Grothendieck's favourite devices. We saw in Section~\ref{sec:semi} that every locally convex space can be built from Banach spaces $E_p$ to which it \emph{maps}. Here are Banach spaces that map \emph{to} it. A space is thus held between two families of Banach spaces, one on each side.

\begin{errbox}{Errors on pages 105 to 108}
On p.\,105, the completeness of $E_A$ is said to follow from Proposition 35 of Chapter 2, Section 18; the proposition needed is number 36. In the same sentence ``the unit ball $A$ of $E$'' should be ``of $E_A$''. On p.\,107, ``(Section 1, Theorem 1)'' should be Section 2, Theorem 1. On p.\,108 we are referred to ``Section 5, Exercise 11'' for a barrelled normed space that is not a Baire space. There is no such exercise. Examples are given in Section 3, Exercise 8 \pp{109--110} and in Section 6, Exercise 1 \pg{125}. All of these come from the French (pp.\,190, 194, 196); in the copy consulted the first has been corrected by hand.
\end{errbox}

\subsection{Bornological spaces}

There is a second natural question of the same kind. A continuous linear map sends bounded sets to bounded sets. When is the converse true?

\begin{definition}[\pg{110}]
$E$ is \emph{bornological} if every disk that absorbs all bounded sets is a neighbourhood of $0$. Equivalently, every linear map from $E$ to a locally convex space that sends bounded sets to bounded sets is continuous \pg{111}.
\end{definition}

In such a space the bounded sets know everything: they determine the topology.

\begin{theorem}[Theorem 3, \pg{113}]
A metrisable locally convex space, complete or not, is bornological.
\end{theorem}
\begin{proof}
Let $V_1\supset V_2\supset\cdots$ be a basis of neighbourhoods of $0$, and $D$ a disk that is not a neighbourhood. For each $n$ choose $x_n\in\frac1nV_n$ outside $D$. Then $nx_n\in V_n$, so $nx_n\to0$, and the set $\{nx_n\}$ is bounded. If $D$ absorbed it we would have $nx_n\in rD$ for some $r$ and all $n$, and so $x_n\in\frac rnD\subset D$ for $n\ge r$, a contradiction.
\end{proof}

The sequence in this proof tends to $0$ with something to spare: even after multiplication by $n$ it is still bounded. This is called convergence \emph{in the sense of Mackey}, and for a bornological space it is enough to test continuity on such sequences \pg{112}.

How are the two notions related? Neither barrelled nor bornological implies the other. The example above, being normed, is bornological and not barrelled. In the opposite direction Grothendieck gives no example. Such spaces were first found in 1954, the very year of the course, by Leopoldo Nachbin and Taira Shirota independently \cite{Horvath}. Both notions imply a weaker one, \emph{quasi-barrelled}, and that in turn implies that the space carries its Mackey topology.

\begin{figure}[ht]\centering
\begin{tikzpicture}[every node/.style={font=\small},b/.style={draw=ink,thick,rounded corners=2pt,fill=ink!8,minimum height=0.75cm,inner xsep=7pt},>=Stealth]
\node[b,fill=rust!12,draw=rust](f)at(0,0){Fr\'echet};
\node[b](ba)at(3.4,1.05){Baire};\node[b](t)at(6.6,1.05){barrelled};
\node[b](m)at(3.4,-1.05){metrisable};\node[b](bo)at(6.6,-1.05){bornological};
\node[b](q)at(10.1,0){quasi-barrelled};\node[b](k)at(13.7,0){Mackey};
\draw[->,thick](f)--(ba);\draw[->,thick](f)--(m);\draw[->,thick](ba)--(t);\draw[->,thick](m)--(bo);\draw[->,thick](t)--(q);\draw[->,thick](bo)--(q);\draw[->,thick](q)--(k);
\end{tikzpicture}
\caption{A small map of the territory. No arrow can be reversed. Among complete spaces, barrelled and quasi-barrelled coincide \pg{107}.}\label{fig:map}
\end{figure}

\begin{errbox}{Errors on pages 110 and 114}
On p.\,110, just after the definition, ``a closed \emph{absorbing} disk is a neighborhood of 0'' should read ``a closed \emph{bornivorous} disk'' (one that absorbs bounded sets). As printed the sentence would make every bornological space barrelled, which is false by Example~\ref{ex:notbarrel}. Here the French is correct (p.\,200). On p.\,114, Exercise 6 lists conditions (a), (b), (c) and (e), all equivalent to $E$ being barrelled when $E$ is metrisable. Condition (d) has been lost in translation. The French supplies it (p.\,207): \emph{every sequence in $E'$ that converges weakly to $0$ converges uniformly on every compact set}.
\end{errbox}

\subsection{Two variables at once}\label{sec:bilinear}

Many of the basic operations of analysis are bilinear: the product of two functions, the convolution of a function with a distribution, the pairing $\langle x,x'\rangle$ itself. How continuous are they?

A bilinear map $E\times F\to G$ is \emph{separately continuous} if it is continuous in each variable when the other is fixed. For Fr\'echet spaces this implies continuity (Theorem~\ref{thm:bilinear}). In general it does not, and the most important bilinear map of all is a counterexample.

\begin{proposition}[\pg{116}]\label{prop:pairing}
Give $E'$ its strong topology. The pairing $E\times E'\to\K$ is continuous if and only if $E$ is normable.
\end{proposition}
\begin{proof}
If it is continuous, there are a neighbourhood $U$ of $0$ in $E$ and a bounded disk $B\subset E$ with $|\langle x,x'\rangle|\le1$ for $x\in U$, $x'\in B^\circ$. So $U\subset B^{\circ\circ}$, which is the closure of $B$. Then $U$ is a bounded neighbourhood of $0$, and $E$ is normable by Theorem~\ref{thm:normable}. The converse is the inequality $|\langle x,x'\rangle|\le\|x\|\|x'\|$.
\end{proof}

So for the space of smooth functions, the simple act of applying a distribution to a function is \emph{not} jointly continuous. Yet nobody doing analysis is ever embarrassed by this. Grothendieck explains why. Between separate continuity and continuity there is a useful middle condition: a bilinear map is \emph{hypocontinuous} if it is continuous in each variable uniformly while the other stays in a bounded set \pg{117}.

\begin{center}
\begin{tikzpicture}[every node/.style={font=\small,align=center},>=Stealth]
\node[draw=ink,thick,rounded corners=2pt,fill=ink!8,inner sep=6pt](a)at(0,0){continuous};
\node[draw=ink,thick,rounded corners=2pt,fill=ink!8,inner sep=6pt](b)at(4.6,0){hypocontinuous};
\node[draw=ink,thick,rounded corners=2pt,fill=ink!8,inner sep=6pt](c)at(9.8,0){separately continuous};
\draw[->,thick](a)--(b);\draw[->,thick](b)--(c);
\draw[->,thick,rust](c.south)to[bend left=22]node[below]{if the spaces are barrelled}(b.south);
\end{tikzpicture}
\end{center}

By the Banach--Steinhaus theorem, separately continuous maps on barrelled spaces are automatically hypocontinuous \pg{118}. And hypocontinuity is enough for practical purposes: if $x_n\to x$ and $y_n\to y$, then $u(x_n,y_n)\to u(x,y)$, since a convergent sequence stays in a bounded set. The failure of joint continuity can be seen only by general filters, not by sequences.

\subsection{Multiplying spaces}\label{sec:tensor}

We come to the three pages for which the chapter should be remembered \pp{124--126}.

Linear maps are easier to handle than bilinear ones. Is there a way to turn one into the other? In algebra there is. The \emph{tensor product} $E\otimes F$ is the vector space of finite sums
\[u=\sum_{i=1}^nx_i\otimes y_i,\qquad x_i\in E,\ y_i\in F,\]
where the symbols $x\otimes y$ obey the rules of a product and no others: $(x+x')\otimes y=x\otimes y+x'\otimes y$, and so on. It is made so that bilinear maps $E\times F\to G$ are the same thing as linear maps $E\otimes F\to G$. Two pictures help. If $E$ and $F$ are spaces of functions of $s$ and of $t$, think of $x\otimes y$ as the function $x(s)y(t)$, and of $E\otimes F$ as finite sums of such products. If $E=\K^m$ and $F=\K^n$, then $E\otimes F$ is the space of $m\times n$ matrices, and $x\otimes y$ is the matrix with entries $x_iy_j$.

An element $\sum x_i\otimes y_i$ also acts as a map $E'\to F$, sending $x'$ to $\sum\langle x_i,x'\rangle y_i$. Its image is finite-dimensional. So $E\otimes F$ can be seen as a space of maps of \emph{finite rank}.

Now we want infinite sums, so we need a topology on $E\otimes F$, and then a completion. But which topology? Here is the discovery that made Grothendieck's thesis. For ordinary analysis there is not one natural choice but two, and they sit at opposite extremes.

For Banach spaces they are given by two norms:
\begin{align*}
\|u\|_\eps&=\sup\Bigl\{\Bigl|\sum_i\langle x_i,x'\rangle\langle y_i,y'\rangle\Bigr|:\ \|x'\|\le1,\ \|y'\|\le1\Bigr\},\\
\|u\|_\pi&=\inf\Bigl\{\sum_i\|x_i\|\|y_i\|:\ u=\sum_ix_i\otimes y_i\Bigr\}.
\end{align*}
The first measures $u$ from outside, by applying instruments. It is the smallest reasonable norm. The second builds $u$ from inside, out of simple products, and asks for the cheapest way of doing so. It is the largest. In the language of Section~\ref{sec:halfspace}, one describes a convex set by its supporting lines and the other by its corner points.

The course gives only the first in the text, defined for all locally convex spaces as uniform convergence on products of equicontinuous sets \pg{124}. The second is tucked away in an exercise, where it is defined by a property: it is the norm on $E\otimes F$ for which continuous linear maps out of $E\otimes F$ correspond exactly to continuous bilinear maps out of $E\times F$ \pg{125}. Defining an object by what maps out of it do became one of the marks of his later mathematics.

The completed products are written $E\mathbin{\hat{\hat\otimes}}F$ for the first and $E\mathbin{\hat\otimes}F$ for the second in his papers; today one writes $E\mathbin{\hat\otimes_\eps}F$ and $E\mathbin{\hat\otimes_\pi}F$.

\begin{theorem}[\pg{128}]\label{thm:CKE}
If $K$ is compact and $E$ a Banach space, then $C(K)\mathbin{\hat\otimes_\eps}E$ is the space $C(K,E)$ of continuous functions from $K$ to $E$, with the uniform norm.
\end{theorem}
\begin{proof}
An element $\sum f_i\otimes x_i$ is the function $t\mapsto\sum f_i(t)x_i$. Its $\eps$-norm is computed by testing with instruments on $C(K)$ and on $E$. Testing with the evaluations at points of $K$ already gives $\sup_t\|\sum f_i(t)x_i\|$, and other measures of norm at most $1$ give nothing larger. So $C(K)\otimes E$ sits inside $C(K,E)$ with the uniform norm. It is dense there: given a continuous $f:K\to E$ and $\eps>0$, cover $K$ by finitely many open sets on each of which $f$ varies by less than $\eps$, choose a point $t_i$ in each, and glue the constants $f(t_i)$ together with a partition of unity $(\varphi_i)$. The function $\sum\varphi_i\otimes f(t_i)$ is within $\eps$ of $f$ \pg{28}.
\end{proof}

In particular $C(K)\mathbin{\hat\otimes_\eps}C(L)=C(K\times L)$: every continuous function of two variables is a uniform limit of finite sums $\sum f_i(s)g_i(t)$. For the other product there is a matching formula, proved in the thesis: $L^1(\mu)\mathbin{\hat\otimes_\pi}E$ is the space of integrable functions with values in $E$. The smaller norm suits spaces of continuous functions, and the larger suits spaces of integrable ones.

\paragraph{The gap between the two.} To see how far apart they are, take $E=F=\ell^2$, the Hilbert space of square-summable sequences, and think of an element of $E\otimes F$ as a matrix. For a diagonal matrix with entries $a_1,a_2,\dots,a_n$ the two norms are
\[\|u\|_\eps=\max|a_i|,\qquad \|u\|_\pi=\sum|a_i|.\]
For the $n\times n$ identity matrix they are $1$ and $n$. But for a Hilbert space there is a third candidate, which nature seems to prefer:
\[\|u\|_2=\Bigl(\sum|a_i|^2\Bigr)^{1/2}.\]

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.35]
\draw[gray,thin,->](-1.5,0)--(1.6,0)node[right]{\small$a_1$};\draw[gray,thin,->](0,-1.4)--(0,1.5)node[above]{\small$a_2$};
\draw[ink,very thick](-1,-1)rectangle(1,1);\draw[gray!60!black,very thick](0,0)circle(1);\draw[rust,very thick](1,0)--(0,1)--(-1,0)--(0,-1)--cycle;
\node[right,align=left,font=\small]at(2.3,0.75){\textcolor{ink}{\textbf{square}}: $\|u\|_\eps\le1$, measured from outside\\ \quad completion: the compact operators};
\node[right,align=left,font=\small]at(2.3,-0.05){\textcolor{gray!60!black}{\textbf{circle}}: $\|u\|_2\le1$, the Hilbert space norm\\ \quad completion: the Hilbert--Schmidt operators};
\node[right,align=left,font=\small]at(2.3,-0.85){\textcolor{rust}{\textbf{diamond}}: $\|u\|_\pi\le1$, built from inside\\ \quad completion: the operators with a trace};
\end{tikzpicture}
\caption{Three ways to measure a matrix, shown for $2\times2$ diagonal matrices. The square and the diamond are the polar pair of Figure~\ref{fig:polar}. The circle, which is its own polar, lies between them.}\label{fig:three}
\end{figure}

The course does not mention this third norm. But it is the subject of the pages we turn to next.

\subsection{Two pages from the archive}\label{sec:archive}

Grothendieck's mathematical papers, about eighteen thousand pages of them, are now at the University of Montpellier, which has put scans of a large part online \cite{Montpellier}. The first item in the catalogue, \emph{cote} number 1, is a folder of 149 pages of manuscript on functional analysis. It is the earliest entry in the list.

Some care is needed with the date. The catalogue describes the notes themselves as undated (\emph{s.d.}), and gives 1953 as the date of a letter kept with them. Two subjects can be recognised, and both can be matched with work that Grothendieck published soon afterwards. The opening part, whose own list of contents begins with the rearrangement of functions, the functions of Weyl, and inequalities, corresponds closely to a lecture he gave to the Bourbaki seminar in March 1955 \cite{Gro55}. Another part, from which our two pages come, is headed with the Fredholm operators and the products of Hilbert spaces, and is close in subject to his lecture and article on Fredholm theory, printed in 1954 and 1956 \cite{Gro54,Gro56}. So it seems safest to say that these are working papers from the years around the S\~ao Paulo course, not all necessarily from 1953.

Grothendieck's hand has a reputation for being impossible to read. It is certainly difficult: he writes fast, and lets the middle of a word sink into a flat line. But mathematics is redundant, and once one knows the subject the formulas give the words away.

The two pages chosen here are consecutive, and deal with the tensor product of two Hilbert spaces. They are pages 47 and 48 of the scan of \emph{cote} 1, numbered 49 and 50 in pencil at the foot, and can be consulted on the site of the archive \cite{Montpellier}. They are not reproduced here. What follows is an account of their content, in our words and with modern notation.

The question is how to put a scalar product on $E\otimes F$ when $E$ and $F$ have one each. There is only one reasonable choice for simple products: multiply the two scalar products,
\[(x_1\otimes y_1,\ x_2\otimes y_2)=(x_1,x_2)\,(y_1,y_2),\]
and extend to sums. That the result is well defined follows from the main property of the tensor product, since the right-hand side is linear or conjugate-linear in each variable. What has to be proved is that no element except $0$ has length zero. An element of $E\otimes F$ involves only finitely many vectors, so one may work with finite-dimensional subspaces, and choose an orthonormal basis in each. The products of basis vectors are then orthonormal (Figure~\ref{fig:grid}), and the length of an element is given by Pythagoras' theorem in its coordinates. It is zero only if all of them are.

\begin{figure}[H]\centering
\begin{tikzpicture}[scale=0.78]
\foreach\i in{1,...,5}\foreach\j in{1,...,4}\draw[ink!35,fill=ink!6](\i-0.42,\j-0.42)rectangle(\i+0.42,\j+0.42);
\draw[rust,very thick,fill=rust!18](3-0.42,2-0.42)rectangle(3+0.42,2+0.42);
\foreach\i in{1,...,5}{\fill[ink](\i,0)circle(2pt);\node[below]at(\i,-0.08){\small $e_{\i}$};}
\foreach\j in{1,...,4}{\fill[ink](0,\j)circle(2pt);\node[left]at(-0.08,\j){\small $f_{\j}$};}
\draw[gray,dashed](3,0.1)--(3,1.55)(0.1,2)--(2.55,2);
\node[rust,right]at(6.1,2){\small $e_3\otimes f_2$};\draw[rust,-{Stealth}](6.1,2)--(3.5,2);
\node[right,align=left]at(6.1,3.6){\small each square is one unit vector\\\small of the product; any two\\\small are perpendicular};
\end{tikzpicture}
\caption{An orthonormal basis of $E$ along one side and one of $F$ along the other give an orthonormal basis of the product: one vector for each square. (Our drawing, not in the manuscript.)}\label{fig:grid}
\end{figure}

The completed space is the \emph{Hilbertian} tensor product. The notes go on to show that the picture remains true in infinite dimensions: orthonormal bases of $E$ and $F$, of any size, give one of the product. They record that $\|x\otimes y\|=\|x\|\,\|y\|$, and they end with a remark on conjugate spaces to which we return in a moment.

This is the third norm, the circle of Figure~\ref{fig:three}. The mathematics is not deep, and the reader who has come this far can follow all of it. That is part of the charm. But the pages are worth looking up for other reasons.

First, one sees him \emph{rewriting}. The proof that the form is positive was begun with an orthonormal basis of the whole space, then struck out, and begun again with subspaces of finite dimension, where bases cost nothing. The second version is shorter and assumes less. The published papers show only final versions; here we see that the economy we have been admiring was the result of work.

Secondly, there are the bars. $\overline E$ is the space $E$ with the action of the scalars conjugated. Most authors would mention in passing that a scalar product is linear in one variable and conjugate-linear in the other. Grothendieck, a few pages earlier, introduces a new space, so that the scalar product becomes an honest bilinear map on $E\times\overline E$, and then checks, at the end of our two pages, that this new operation is compatible with the product. An exception to a rule has been turned into an object that obeys the rule. This is a very characteristic move, and it would be repeated on a much larger scale.

\begin{later}{A note on the reading}
The account above rests on a reading of the scans made for this commentary, which has not been checked by a specialist in Grothendieck's hand. The formulas are clear. The connecting words are often inferred from the sense. Corrections would be welcome.
\end{later}

\subsection{The remark on page 124}\label{sec:p124}

Return to the smaller product $E\mathbin{\hat\otimes_\eps}F$. Its elements are limits of maps of finite rank, for uniform convergence on suitable sets. A map of finite rank between Banach spaces is compact, and a limit of compact maps, in norm, is compact. So all these limits are compact maps. Is every compact map obtained in this way? Here is what the course says \pg{124}, in our words: the converse is true in all known cases; in all known cases, a map with the right compactness property is a uniform limit of maps of finite rank.

In all known cases! For anyone who has done a little analysis the statement looks innocent. Compact operators were originally studied precisely because they are the ones that behave like matrices. In a Hilbert space the proof takes two lines.

\begin{proposition}\label{prop:apH}
In a Hilbert space $H$ every compact operator is a norm limit of operators of finite rank.
\end{proposition}
\begin{proof}
Suppose $H$ separable, with orthonormal basis $(e_n)$, and let $P_n$ be the orthogonal projection on the first $n$ basis vectors. For each $y$ we have $P_ny\to y$. As $\|P_n\|\le1$ for all $n$, the convergence is uniform on compact sets. If $u$ is compact, the image $u(B)$ of the unit ball is relatively compact, so $P_nu(x)\to u(x)$ uniformly on $B$, that is, $\|P_nu-u\|\to0$; and $P_nu$ has finite rank. (In general, replace $H$ by the closure of $u(H)$, which is separable.)
\end{proof}

All that is needed is a sequence of maps $P_n$ of finite rank, bounded in norm, with $P_ny\to y$ for each $y$. For $C(K)$ the partitions of unity used in Theorem~\ref{thm:CKE} do the job. For $L^p$ one averages over finer and finer partitions. Most of the familiar spaces had such approximations, usually obvious ones, and no space was known to lack them.

In an exercise on the following page Grothendieck isolates the property itself \pg{125}. It is now called the \emph{approximation property}: a space $E$ has it if the identity map of $E$ can be approximated by maps of finite rank, uniformly on each compact set.

\begin{figure}[H]\centering
\begin{tikzpicture}[scale=1]
\draw[ink,thick,fill=ink!12] plot[smooth cycle,tension=0.75] coordinates{(-1.9,0.15)(-1.0,0.95)(0.2,0.6)(1.3,1.0)(2.0,0.2)(1.1,-0.55)(-0.2,-0.3)(-1.3,-0.65)};
\node[ink] at(0.0,1.15){$A$ compact};
\draw[rust,very thick](-2.7,-0.45)--(2.7,0.65);\node[rust,right,align=left]at(2.75,0.75){\small a finite-dimensional\\\small subspace};
\foreach\x/\y in{-1.4/0.5,-0.7/0.68,0.9/0.75,1.5/-0.12,-1.0/-0.42,0.6/-0.25}{\pgfmathsetmacro{\t}{(\x*5.4+\y*1.1+0.1*1.1*0-0.1*1.1)/(5.4*5.4+1.1*1.1)}\draw[gray,thin,-{Stealth[length=4pt]}](\x,\y)--({5.4*\t},{0.1+1.1*\t});\fill(\x,\y)circle(1.2pt);}
\end{tikzpicture}
\caption{The approximation property. A compact set always lies \emph{close} to some finite-dimensional subspace. The question is whether it can always be moved there, a small distance at every point, by a map that is \emph{linear and continuous}.}\label{fig:ap}
\end{figure}

The figure shows where the difficulty lies. That a compact set is close to a finite-dimensional subspace is trivial: cover it with finitely many small balls and take the span of the centres. To move each point to a nearby point of that subspace, \emph{continuously}, is also easy. To do it \emph{linearly} is another matter.

Grothendieck analysed the problem at length in his thesis. He gave many equivalent forms, and showed that the whole question could be reduced to a single very concrete one, about a continuous function on a square. In that form it turned out to be equivalent to a question that Stanis\l aw Mazur had written down on 6~November 1936 in the Scottish Book, the notebook in which the mathematicians of Lw\'ow kept their open problems. It was number 153, and the prize offered was a live goose \cite{MacTutorMazur,Pragacz}.

\begin{later}{What happened later: the goose}
In 1972 a Swedish mathematician, Per Enflo, constructed a separable reflexive Banach space without the approximation property \cite{Enflo}. So there are compact operators that cannot be approximated by operators of finite rank, and the phrase ``in all known cases'' marks the exact spot where experience was a bad guide. The same example settled two older problems. It answered Mazur's question in the negative. And since a space with a basis has the approximation property (take for $P_n$ the partial sums), it showed that a separable Banach space need not have a basis, which had been open since Banach's book of 1932. Mazur gave Enflo his goose in a ceremony in Warsaw, thirty-six years after the promise.

Counterexamples were later found closer to home. Subspaces of $\ell^p$ for every finite $p\ne2$ can fail the property, and in 1981 Andrzej Szankowski showed that the space of all bounded operators on a Hilbert space fails it \cite{Szankowski}. That is not an exotic construction made for the purpose. It is one of the most familiar spaces in mathematics.
\end{later}

It is worth reflecting on the form of the remark. He does not conjecture that the converse is true, and he does not claim that it is false. He says what is known, and stops. In a course given to beginners it would have been easy to smooth this over. The half-sentence is a model of intellectual honesty, and it happened to stand over an abyss.

\begin{errbox}{Errors on page 125}
In Exercise 1(b) the words ``bilinear'' and ``linear'' have been exchanged: it is the map on $E\otimes F$ that is linear, and the map on $E\times F$ that is bilinear. In 1(d) the conclusion is stated for ``$E$ and $F$ finite dimensional''. It should be \emph{infinite} dimensional. If one of them has finite dimension, every element has rank at most that dimension, and the argument proves nothing. When both are infinite-dimensional, $E\otimes F$ is the union of the closed sets $P_n$ (elements of rank at most $n$), none of which has an interior point; so $E\otimes F$ is not a Baire space, although it is barrelled. The misprint ``Baine'' for ``Baire'' is in the same line. The exchange of words in 1(b) is in the French too; in 1(d) the French has, correctly, \emph{dimension infinie} (p.\,226).
\end{errbox}

\subsection{Functions with values in a space}\label{sec:vector}

The chapter ends with an application \pp{126--135}. Let $f$ be a function on an open set $U\subset\R^n$, whose values are not numbers but points of a locally convex space $E$. When should we call it smooth? There are two natural answers. We can form difference quotients in $E$ and ask that they converge. Or we can apply instruments, and ask that the numerical function $t\mapsto\langle f(t),x'\rangle$ be smooth for each $x'\in E'$. The second is much weaker on the face of it, since it is a separate condition for each instrument.

\begin{theorem}[\pg{134}]\label{thm:weaksmooth}
If $E$ is complete, a function $f:U\to E$ is infinitely differentiable if and only if $t\mapsto\langle f(t),x'\rangle$ is infinitely differentiable for every $x'\in E'$.
\end{theorem}
\begin{proof}[Idea of the proof]
Take one real variable, and see how one derivative's worth of information can be converted. Fix a compact interval. For each $x'$ the numbers
\[\Bigl\langle\frac{f(s)-f(t)}{s-t},\,x'\Bigr\rangle,\qquad s\ne t,\]
are bounded, by the mean value theorem. So the set of all difference quotients is weakly bounded. By Theorem~\ref{thm:wbdd} it is \emph{bounded}. Hence $f(s)-f(t)$ is $(s-t)$ times an element of a fixed bounded set, and so $f$ is continuous for the original topology of $E$.

We have paid one derivative, tested by instruments, to obtain genuine continuity. In the same way, second derivatives tested by instruments give a genuine first derivative: the difference quotients form a Cauchy family, which converges as $E$ is complete. In general $m$ derivatives in the weak sense give $m-1$ in the strong sense. For $m=\infty$ there is no loss.
\end{proof}

This is the third time we have seen infinite differentiability absorb a loss that would matter for finite $m$. And it is a good example of what the theorem that weakly bounded sets are bounded is really for.

The space $\sE(U,E)$ of such functions is then identified with a space of linear maps, and the result can be expressed with the tensor product:
\[\sE(U,E)=\sE(U)\mathbin{\hat\otimes_\eps}E,\qquad \sE(U\times V)=\sE(U)\mathbin{\hat\otimes_\eps}\sE(V).\]
The course gives the first as a statement about linear maps \pg{135}, without the tensor sign; the second follows from it by taking $E=\sE(V)$. Smooth functions of two variables are limits of sums of products of smooth functions of one variable.

There is something more here, which the course does not say. For the space $\sE(U)$, and for all the usual spaces of smooth functions and distributions, the two extreme tensor products \emph{coincide}: the square and the diamond of Figure~\ref{fig:three} give the same completion. This was the great discovery of the thesis. Such spaces were christened \emph{nuclear}. They are the subject of Section~12.

\subsection{Taking stock}

The chapter that contains no truly new theorems has given us the following.

\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}>{\raggedright}p{5.2cm}>{\raggedright\arraybackslash}p{8.8cm}@{}}\toprule
A theorem or habit of analysis & What becomes of it\\\midrule
The Banach--Steinhaus theorem & a definition: barrelled spaces\\
``Bounded operators are continuous'' & a definition: bornological spaces\\
Joint continuity of a product & usually false, and usually replaceable by hypocontinuity\\
Compact operators are limits of finite matrices & a definition: the approximation property; false in general\\
Functions of two variables & elements of a product of two spaces\\\bottomrule
\end{tabular}
\end{center}

Three times in this list a theorem has turned into a definition. This is the move described in Section~\ref{sec:gentle}. It can look like evasion: instead of proving that something is true, one gives a name to the cases in which it is. What justifies it is the work that follows. One finds that the class so defined is stable under natural operations, that it contains the spaces one cares about, and that membership can be checked. Or, as in the case of the approximation property, one finds that a question has been posed so exactly that someone, some day, can answer it.

\subsection{Four exercises to try}
\begin{enumerate}[itemsep=3pt]
\item \pg{107} Show that a quotient of a barrelled space is barrelled. \emph{(Pull a barrel back. Two lines.)}
\item \pg{108} Show that a locally convex space in which Baire's theorem holds is barrelled, whether or not it is complete or metrisable. \emph{(Look again at which half of the proof of Theorem~\ref{thm:barrel} uses what.)}
\item \pg{119} Let $u:E\times F\to G$ be hypocontinuous, and let $f$ and $g$ be continuous maps from $[0,1]$ to $E$ and to $F$. Show that $t\mapsto u(f(t),g(t))$ is continuous. \emph{(So the failure of joint continuity is invisible along curves.)}
\item \pg{125} Show that the bilinear forms of rank at most $n$ on $E\times F$ form a closed set for pointwise convergence. \emph{(Rank is a condition on determinants.)}
\end{enumerate}

%% file: s7.tex
\section{Building spaces by limits}\label{sec:limits}
\begin{center}\small\color{rust} Chapter 4 of the book, Part 1, pp.\ 136--154\end{center}

With Chapter 4 the tone changes. The first three chapters set out a theory that Grothendieck had largely found ready-made and put in order. The fourth is about particular classes of spaces, and here a good part of the material is his own. It is also where the general theory meets the first examples it cannot handle comfortably.

\subsection{Two directions}

There are two ways to build a space out of others, and we have used only one. Given maps \emph{out} of $E$ into known spaces, we took the coarsest topology for which they are continuous. The space of smooth functions arises like this: its topology is what is needed to make each $f\mapsto D^pf$ continuous into $C(U)$, and no more.

Now suppose instead that we are given maps \emph{into} $E$ from known spaces, $u_i:E_i\to E$. We take the \emph{finest} locally convex topology for which they are all continuous. This is the \emph{inductive limit} \pg{136}. In the most important case $E$ is the union of an increasing sequence of subspaces,
\[E_1\subset E_2\subset E_3\subset\cdots,\qquad E=\bigcup E_n,\]
each with its own topology, and the $u_i$ are the inclusions. The rules are the mirror image of those we know:
\begin{itemize}[itemsep=2pt]
\item a disk $V$ in $E$ is a neighbourhood of $0$ if and only if $V\cap E_n$ is a neighbourhood of $0$ in $E_n$ for \emph{every} $n$;
\item a linear map \emph{out of} $E$ is continuous if and only if its restriction to each $E_n$ is \pg{137}.
\end{itemize}

\begin{figure}[H]\centering
\begin{tikzpicture}[scale=0.9]
\begin{scope}
\foreach\r/\s in{2.3/6,1.75/12,1.2/20,0.65/32}\draw[ink,thick,fill=ink!\s](0,0)ellipse(\r*1.15 and \r*0.8);
\node at(0,0){\small$E$};\node[ink]at(0,1.61){\small$E_1$};\node[ink]at(0,1.17){\small$E_2$};\node[ink]at(0,0.73){\small$E_3$};
\node[below,align=center]at(0,-2.05){\small \textbf{From outside}: more and more demands.\\\small Smooth functions: once differentiable,\\\small twice, three times, \dots};
\end{scope}
\begin{scope}[xshift=7.6cm]
\foreach\r/\s in{2.3/6,1.75/12,1.2/20,0.65/32}\draw[rust,thick,fill=rust!\s](0,0)ellipse(\r*1.15 and \r*0.8);
\node at(0,0){\small$E_1$};\node[rust]at(0,0.73){\small$E_2$};\node[rust]at(0,1.17){\small$E_3$};\node[rust]at(0,1.61){\small$E$};
\node[below,align=center]at(0,-2.05){\small \textbf{From inside}: more and more room.\\\small Test functions: supported in $[-1,1]$,\\\small in $[-2,2]$, in $[-3,3]$, \dots};
\end{scope}
\end{tikzpicture}
\caption{Two ways to arrive at a space. On the left $E$ is what all the $E_n$ have in common; on the right $E$ is all of them together.}\label{fig:limits}
\end{figure}

Grothendieck remarks that the difficulties of the two constructions are opposite \pg{138}. When a space is built from outside it is easy to see that it is complete and what its bounded sets are, and hard to say when a map out of it is continuous. When it is built from inside, continuity is easy, and completeness and bounded sets are the problem. He lists the questions one must ask of every inductive limit: is it Hausdorff? Is it complete if the $E_n$ are? Does each bounded set of $E$ live already in some $E_n$? They often have negative answers, he warns, and often present serious difficulties.

\subsection{Test functions}\label{sec:test}

The example that made the theory necessary is Schwartz's space $\mathscr D(U)$ of smooth functions on $U$ that vanish outside some compact subset of $U$ \pg{140}. For a fixed compact $K$ let $\mathscr D_K$ be the functions that vanish outside $K$, with the topology of $\sE(U)$; it is a Fr\'echet space. Then $\mathscr D(U)$ is the union of the $\mathscr D_{K_n}$ for an increasing sequence of compact sets. The continuous linear maps $\mathscr D(U)\to\C$ are the \emph{distributions}. By the second rule above, a linear map is a distribution as soon as it is continuous on each $\mathscr D_K$ separately, and this is how one checks it in practice.

There are other examples of equal importance: the space of continuous functions of compact support, whose dual consists of all measures; and the space $H(K)$ of functions holomorphic in \emph{some} neighbourhood of a compact set $K\subset\C$, where the neighbourhood is allowed to shrink with the function. This last is the union of the spaces $H(U_n)$ for a decreasing sequence of neighbourhoods.

\begin{theorem}[Dieudonn\'e--Schwartz, \pg{140}]\label{thm:strict}
Let $E$ be the union of an increasing sequence of spaces $E_n$, each a \emph{closed} subspace of the next with the induced topology. Then
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item $E$ induces on each $E_n$ its given topology, and is Hausdorff;
\item every bounded set of $E$ is contained in some $E_n$;
\item $E$ is complete if the $E_n$ are.
\end{enumerate}
\end{theorem}

Everything rests on one geometrical lemma: a neighbourhood in a closed subspace can be extended to the whole space without growing inside the subspace, and so as to avoid a given point.

\begin{lemma}[\pg{141}]\label{lem:extend}
Let $G$ be a closed subspace of $F$, $V$ a disk that is a neighbourhood of $0$ in $G$, and $x\in F$ outside $G$. There is a disk $W$, a neighbourhood of $0$ in $F$, with $W\cap G=V$ and $x\notin W$.
\end{lemma}
\begin{proof}
Choose a disk $W_0$, a neighbourhood of $0$ in $F$, so small that $W_0\cap G\subset V$ and that $x+W_0$ misses $G$. Let $W$ be the set of all $aw+bv$ with $w\in W_0$, $v\in V$, $|a|+|b|\le1$. If $aw+bv$ lies in $G$, so does $aw$; hence $w\in G$ unless $a=0$, and then $w\in V$. So $W\cap G=V$. If $x=aw+bv$, then $x-aw\in G$, although $-aw\in W_0$: impossible.
\end{proof}

\begin{proof}[Proof of (a) and (b)]
Given a disk $V_1$, a neighbourhood in $E_1$, extend it to $V_2$ in $E_2$, then to $V_3$ in $E_3$, and so on. The union $V$ of the $V_n$ is a neighbourhood of $0$ in $E$ with $V\cap E_1=V_1$. The same can be done starting at any $n$, which proves (a).

For (b), suppose that a set $A$ is not contained in any $E_n$. Passing to a subsequence of the spaces, we find $x_n\in A$ with $x_n\in E_n$, $x_n\notin E_{n-1}$. Extend neighbourhoods step by step as before, but using the freedom in the lemma to arrange that $\frac1nx_n\notin V_n$. Their union $V$ satisfies $x_n\notin nV$ for every $n$. So no multiple of $V$ contains $A$, and $A$ is not bounded.
\end{proof}

The consequence for test functions is concrete: \emph{a sequence converges in $\mathscr D(U)$ only if all its members vanish outside one fixed compact set, and all derivatives converge uniformly there.} This is often given as a definition. It is really a theorem about a topology.

\begin{figure}[H]\centering
\begin{tikzpicture}[x=0.95cm,y=0.9cm,declare function={bump(\t)=(abs(\t)<0.98)*exp(1-1/(1-min(0.9604,\t*\t)));}]
\begin{scope}
\draw[gray](-0.2,0)--(6.2,0);
\foreach\k/\c in{0/ink,1/ink!80,2/ink!60,3/ink!45}\draw[\c,thick,domain=-0.97:0.97,samples=60]plot({\x+1+1.35*\k},{bump(\x)});
\node at(5.95,0.4){$\cdots$};
\node[below,align=center]at(3,-0.15){\small A bump that walks away. It tends to $0$ in $\sE(\R)$,\\\small but is not even bounded in $\mathscr D(\R)$.};
\end{scope}
\begin{scope}[xshift=7.4cm]
\draw[gray](-0.2,0)--(5.2,0);
\foreach\k/\h in{0/1,1/0.6,2/0.35,3/0.18}\draw[rust,thick,domain=-0.97:0.97,samples=60]plot({1.7*\x+2.5},{\h*bump(\x)});
\node[below,align=center]at(2.5,-0.15){\small A bump that sinks where it stands.\\\small It tends to $0$ in both.};
\end{scope}
\end{tikzpicture}
\caption{Convergence of test functions. The topology of $\mathscr D$ does not forgive an escape to infinity.}
\end{figure}

It follows also that $\mathscr D(U)$ is \emph{not metrisable}. It is complete, and it is the union of the countably many closed subspaces $\mathscr D_{K_n}$, none of which has an interior point. If it were metrisable this would contradict Baire's theorem. So none of Banach's theorems, as we proved them in Section~\ref{sec:banach}, applies to the most important space in the theory of distributions. Yet it is \emph{barrelled}: if $B$ is a barrel, then $B\cap E_n$ is a barrel in the Fr\'echet space $E_n$, hence a neighbourhood there, for each $n$; and so $B$ is a neighbourhood in $E$. In the same way any inductive limit of barrelled spaces is barrelled, and any inductive limit of bornological spaces is bornological \pg{136}. The reformulation of the Banach--Steinhaus theorem in Section~\ref{sec:barrel} has paid for itself.

\subsection{What can go wrong}

If the subspaces are not closed, or do not carry the induced topology, trouble begins.

\begin{example}[A limit that collapses, \pg{144}]
Let $H$ be a separable Banach space with an increasing sequence of finite-dimensional subspaces $H_n$ whose union $N$ is dense but not everything. Let $E_n=H/H_n$. There are natural maps $E_1\to E_2\to\cdots$, each forgetting a little more, and the limit is $E=H/N$. It is a large vector space. But a continuous linear map on it would give one on $H$ vanishing on the dense subspace $N$, hence zero. So there are no instruments at all, and the topology is the trivial one, in which every nonempty open set is the whole space. A sequence of perfectly good Banach spaces has produced nothing.
\end{example}

For the other failures, the course gives a subtler example due to Gottfried K\"othe, made from double sequences with cleverly chosen weights: an inductive limit of a sequence of Banach spaces that is Hausdorff and not complete \pg{145}. Even when the spaces are as simple as possible, the limit is not to be trusted without proof.

\begin{errbox}{An error on page 148, and a very recent answer}
An inductive limit in which every bounded set lives in some step is called \emph{regular}. Grothendieck proves that a quasi-complete (LF) space is regular (Theorem~\ref{thm:factor} below). He then adds, in a parenthesis, that the converse is false, and refers for this to K\"othe's space $E$. The reference is mistaken: \emph{K\"othe's space is not regular}, so it cannot be a counterexample. The error is Grothendieck's own, not the translator's: the French says the same (p.\,270).

This can be checked by hand. In the notation of p.\,145, $E$ is the union of the spaces $a^nc_0$ of double sequences $a^nx$ with $x\in c_0(\N\times\N)$, where $a^n_{ij}=j^n$ for $i\le n$ and $a^n_{ij}=i^n$ for $i>n$. Fix $n$. For $k>n$ let $x^{(k)}$ be the double sequence that equals $a^n$ on row $k$ and $0$ elsewhere, so that $x^{(k)}_{kj}=k^n$ for all $j$. Dividing by $a^m$ gives on that row the constant $k^{n-m}$ if $m<k$, and $k^nj^{-m}$ if $m\ge k$. So $x^{(k)}$ lies in $a^mc_0$ exactly when $m\ge k$. No single step contains all the $x^{(k)}$. Yet they form a bounded set in $E$. Each $x^{(k)}$ is the limit in $E$ of its finite sections, all of which lie in the unit ball of $a^nc_0$; and the closure of a bounded set is bounded.

In fact he had touched on a hard question. A year later, in his thesis, he asked it in a weaker form: must a quasi-complete (LF) space be complete? \cite[Chapter II, p.\,137]{Thesis} The stronger form, whether a \emph{regular} limit must be complete, became one of the well-known problems of the subject. A survey of 2003 called it still wide open \cite{BB}. Both seem to have been settled, in the negative, while this commentary was being written. In December 2026 six authors, and independently Lenny Neyt, constructed regular limits of sequences of Banach spaces that are not complete \cite{LB1,LB2}; in the example of the six authors even some Cauchy sequences have no limit, so that the space is not quasi-complete either. A second paper by the six answers the question of the thesis \cite{LB3}. They state openly that a system of artificial intelligence took part in finding the examples.

So the parenthesis on p.\,148 states a truth, for a reason that does not hold, some seventy-two years before a valid example was known. (These are preprints, a few days old and not yet refereed.)
\end{errbox}

Grothendieck then asks what happens when the index set is not a sequence but an arbitrary directed family. For a strict limit, he does not know \pg{140}. According to Horv\'ath the answer was given by Adrien Douady in 1963, and it is negative \cite{Horvath}.

\subsection{The factorisation theorem}\label{sec:LF}

An \emph{(LF) space} is a Hausdorff inductive limit of a sequence of Fr\'echet spaces. The main theorem about them is Grothendieck's, and it is a beautiful one.

\begin{theorem}[Theorem 1, \pg{147}]\label{thm:factor}
Let $E$ be a Hausdorff space, and $u_n:E_n\to E$ continuous linear maps from Fr\'echet spaces ($n=1,2,\dots$). Let $u:F\to E$ be a continuous linear map from another Fr\'echet space, whose image is contained in the union of the images $u_n(E_n)$. Then the image of $u$ is contained in a \emph{single} $u_n(E_n)$. If $u_n$ is one-to-one, $u$ factors as $u_n\circ v$ with $v:F\to E_n$ continuous.
\end{theorem}
\begin{proof}
For each $n$ let $H_n\subset F\times E_n$ be the set of pairs $(x,y)$ with $u(x)=u_n(y)$. It is a closed subspace, since $E$ is Hausdorff, so it is a Fr\'echet space. Let $F_n\subset F$ be its image under the projection to $F$: this is the set of $x$ with $u(x)\in u_n(E_n)$. By hypothesis $F=\bigcup F_n$. By Baire's theorem some $F_n$ is \emph{not} meagre. But a corollary of the homomorphism theorem \pg{40} says that the image of a continuous linear map from one Fr\'echet space to another is either meagre or everything. So $F_n=F$.

If $u_n$ is one-to-one, $v=u_n^{-1}\circ u$ is defined, and its graph is $H_n$, which is closed. So $v$ is continuous by the closed graph theorem.
\end{proof}

A continuous map from a Fr\'echet space cannot spread itself over infinitely many levels. It has to make up its mind. For instance, if $f$ is a function that depends on a parameter ranging over a Fr\'echet space, linearly and continuously, with values in $H(K)$, then there is \emph{one} neighbourhood of $K$ on which all its values are holomorphic.

\begin{errbox}{Error on page 147}
The proof says that ``one of the spaces $F_i$ is meagre''. A word has been lost: it must be \emph{not} meagre. As printed the argument collapses. The French has \emph{non maigre} (p.\,269); the word was lost in translation.
\end{errbox}

Two consequences deserve to be singled out. First, ``there cannot be more than one reasonable (LF) topology on a vector space'' \pg{148}. If two such topologies are both finer than some Hausdorff topology, the theorem shows that each step of one sequence is contained, continuously, in some step of the other, and so the two limits agree. The space determines its topology.

Secondly, Banach's theorems extend \pg{148}: \emph{a linear map from a Banach space (or an inductive limit of Banach spaces) to an (LF) space is continuous if its graph is closed.} The proof cuts the graph into countably many pieces and uses the theorem to show that one of them is the whole.

\begin{later}{What happened later: how far does the closed graph theorem go?}
After this theorem Grothendieck writes that the conditions on the target space could probably be weakened considerably, and that the question is worth some research \pg{149}. It was a good suggestion. In the second half of the 1960s Laurent Schwartz proved a closed graph theorem using measurability in place of completeness, and Marc De Wilde invented \emph{webbed} spaces \cite{Horvath}. A web is a device that keeps track of countably many choices made one after another; what the proof needs is exactly that such choices can be made to converge. The class of webbed spaces contains Fr\'echet spaces and is closed under countable limits of both kinds. It is a perfect instance of Grothendieck's own method, applied to his own theorem: find what the argument uses, and give it a name.
\end{later}

\subsection{The simplest spaces, and the largest numbers}\label{sec:cardinals}

The part ends with what should be the easiest examples of all. Take a set $I$, and form the two spaces
\[\R^I=\text{all families }(x_i)_{i\in I},\qquad \R^{(I)}=\text{the families with only finitely many }x_i\ne0,\]
the first with the product topology, the second as a direct sum of lines. Each is the dual of the other. They sit at the two ends of the theory: $\R^{(I)}$ has the finest locally convex topology that a vector space can have \pg{150}, and $\R^I$ has a minimal one, which cannot be weakened without ceasing to be Hausdorff \pg{151}. In both, every closed subspace has a supplement. They are complete, barrelled and Montel. One would think that nothing about them could be hard.

Then comes a remark: ``We do not know whether the space $\R^I$ is bornological'' \pg{152}.

\paragraph{The question.} Let $\ell:\R^I\to\R$ be linear, and bounded on every bounded set. Is it continuous, that is, does it depend on finitely many coordinates only? If $I$ is countable, $\R^I$ is metrisable and the answer is yes. What if $I$ is enormous?

An exercise takes the matter apart \pp{153--154}. One can subtract from $\ell$ a continuous map so that the remainder vanishes on all finitely supported families. If the remainder is not zero, one finds a subset $J\subset I$ on which it is concentrated in the following strong sense: whenever $J$ is cut into two pieces, the map ignores one of them completely. Call a subset of $J$ \emph{large} if the map does not ignore it. Then of any two complementary subsets exactly one is large; single points are not large; and, as it turns out, the intersection of \emph{countably many} large sets is large. In the language of logic, the large sets form a countably complete ultrafilter. Conversely, from such a family $\mathcal U$ of large sets one gets a linear map: every $x\in\R^J$ is constant on some large set, up to any prescribed error, and we let $\ell(x)$ be that constant. It is bounded on bounded sets and it is not continuous.

So the innocent question about $\R^I$ is equivalent to this one: \emph{is there a set $J$, and a way of declaring each of its subsets large or small, such that points are small, exactly one of each complementary pair is large, and countably many large sets always have a large intersection?}

For $J=\N$ it is impossible: the sets $\{n,n+1,\dots\}$ would all be large, being complements of finite unions of points, and their intersection is empty. The same kind of argument, due to Stanis\l aw Ulam, excludes every set that can be reached from below by the ordinary operations of set theory: if $J$ is impossible, so is the set of all subsets of $J$, and so is a union of an impossible number of impossible sets. If there is such a $J$ at all, the smallest one has a number of elements that cannot be reached by any of these operations. Such numbers are called \emph{strongly inaccessible}.

\begin{figure}[H]\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\draw[ink,very thick,-Stealth](0,0)--(13.4,0);
\foreach\x/\t in{0.5/{$0,1,2,\dots$},2.5/{$\aleph_0$},4.4/{$2^{\aleph_0}$},6.2/{$2^{2^{\aleph_0}}$}}{\fill[ink](\x,0)circle(2pt);\node[above]at(\x,0.1){\t};}
\node at(7.4,0.3){$\cdots$};
\fill[rust](9.0,0)circle(3pt);\node[above,align=center,rust]at(9.0,0.12){first\\inaccessible};
\node at(10.6,0.3){$\cdots$};
\fill[rust](12.2,0)circle(3pt);\node[above,align=center,rust]at(12.2,0.12){first\\measurable};
\draw[decorate,decoration={brace,mirror,amplitude=5pt},thick](0.3,-0.25)--(7.8,-0.25);\node[below,align=center]at(4.0,-0.45){every set met in ordinary\\mathematics; $\R^I$ is bornological};
\draw[decorate,decoration={brace,mirror,amplitude=5pt},thick,rust](8.7,-0.25)--(12.6,-0.25);\node[below,align=center]at(10.7,-0.45){existence cannot be proved\\from the usual axioms};
\end{tikzpicture}
\caption{The ladder of infinite numbers, not to scale. The space $\R^I$ is bornological if and only if the size of $I$ is below the first measurable cardinal.}\label{fig:ladder}
\end{figure}

\paragraph{What Grothendieck thought.} He draws the conclusion with some relish. We do not know that inaccessible numbers exist. It seems ``very plausible'' (\emph{fort plausible}), he writes, that one can add to the axioms of set theory the statement that they do not, without meeting a contradiction; and then we have the theorem that every $\R^I$ is bornological \pg{154}. (The French is quoted here, from p.\,281. The translation has ``almost surely'', which is stronger than what he wrote.) He returns to the matter at the very end of the book, in connection with measures defined on all subsets of a set, and makes the same proposal again \pg{242}. There he also permits himself a small joke: a certain fact about set functions is \emph{assez classique, bien que honni par Bourbaki}: fairly classical, although reviled by Bourbaki (French, p.\,440).

As logic, he was right. If the usual axioms are consistent, they remain so when we add that there are no inaccessible cardinals: simply throw away everything from the first one onwards.

\begin{later}{What happened later: Grothendieck changes his mind}
Cardinals of the kind described in the exercise are now called \emph{measurable}. For thirty years it was not known whether the first inaccessible cardinal might already be measurable. Around 1960 William Hanf, in work connected with Tarski's, showed that it cannot be: a measurable cardinal, if there is one, has a vast number of inaccessible ones below it \cite{Landscape}. Dana Scott showed soon afterwards that a measurable cardinal is incompatible with G\"odel's universe of constructible sets. The harmless question whether $\R^I$ is bornological had led to one of the main roads of modern set theory.

Grothendieck's own path took the opposite turn. In the seminar on topoi and \'etale cohomology of 1963--64 he needed to speak of the category of \emph{all} sets, or all sheaves, and to perform operations on it that are legitimate only for sets. He met the difficulty by postulating \emph{universes}: sets so large that every ordinary operation can be carried out inside them. He proposed as an axiom that every set belongs to a universe. An appendix by Bourbaki to the first expos\'e works out what this means \cite{SGA4}. A universe (apart from two trivial cases) is precisely the world below a strongly inaccessible cardinal, and the axiom is equivalent to the statement that there are inaccessible cardinals beyond every cardinal.

So the axiom of 1964 is the exact opposite of the suggestion of 1954. In S\~ao Paulo the inaccessible cardinals were a nuisance, to be legislated out of existence so that a theorem about products of lines should have no exceptions. Ten years later they were the ground on which the theory of topoi was to stand. There is no contradiction in this, and perhaps not even inconsistency. An axiom, for Grothendieck, was not a belief about what there is. It was a decision about where one wishes to work.
\end{later}

\Needspace{8\baselineskip}\subsection{Three exercises to try}
\begin{enumerate}[itemsep=3pt]
\item \pg{150} Give a vector space its finest locally convex topology. Show that every linear map out of it is continuous, that every subspace is closed, and that every bounded set lies in a finite-dimensional subspace. \emph{(A space in which nothing can go wrong, because nothing can move.)}
\item \pg{148} Let a vector space carry two (LF) topologies, one finer than the other. Show that they are equal.
\item (Not in the book.) Let $\varphi$ be a nonzero test function on $\R$ and $f_n(x)=\varphi(x-n)$. Show that $f_n\to0$ in $\sE(\R)$, and that $\{f_n\}$ is not bounded in $\mathscr D(\R)$. Find a distribution that detects this.
\end{enumerate}

%% file: s8.tex
\section{Fr\'echet spaces and their duals}\label{sec:frechet}
\begin{center}\small\color{rust} Chapter 4 of the book, Parts 2 to 4, pp.\ 154--185\end{center}

A Fr\'echet space is described by a \emph{sequence} of neighbourhoods $V_1\supset V_2\supset\cdots$ of $0$. By polarity its dual $E'$ is described by a sequence of bounded sets $V_1^\circ\subset V_2^\circ\subset\cdots$. These are different kinds of space, and the second kind had no name until Grothendieck gave it one. This section is about the pair.

\subsection{The bounded sets of a metrisable space}

We begin with a trick that will be used again and again. In a normed space, given bounded sets $A_1,A_2,\dots$, we can shrink each so that their union is bounded: multiply $A_n$ by the inverse of its size. In a metrisable space there are infinitely many notions of size. The same thing can still be done.

\begin{theorem}[Theorem 1, \pg{156}]\label{thm:shrink}
Let $A_1,A_2,\dots$ be bounded sets in a metrisable locally convex space. There are numbers $\lambda_n>0$ such that $\bigcup\lambda_nA_n$ is bounded.
\end{theorem}
\begin{proof}
Let $p_1\le p_2\le\cdots$ be seminorms defining the topology, and let $M_n^k=\sup_{A_n}p_k$ be the size of $A_n$ according to $p_k$. Put $\lambda_n=1/(1+M_n^n)$. For $n\ge k$ we have $M_n^k\le M_n^n$, so $\lambda_nM_n^k\le1$. For fixed $k$, only the finitely many $n<k$ escape this bound. So $\sup_n\lambda_nM^k_n<\infty$ for each $k$.
\end{proof}

The proof is a diagonal argument: at the $n$th step, deal with the $n$th set as judged by the $n$th seminorm, and do not worry about the rest. A refinement says that every bounded set, and every compact set, of a metrisable space lies inside one of the little Banach spaces $E_B$ of Section~\ref{sec:barrel}, \emph{with the same topology} \pg{157}. So a compact set in a Fr\'echet space is always a compact set in some Banach space contained in it.

\subsection{The Banach--Dieudonn\'e theorem}

Grothendieck ranks the next theorem with the Hahn--Banach, Banach--Steinhaus and closed graph theorems, as one of the deepest results of the theory, although less often used \pg{159}.

Recall the theme of Section~\ref{sec:complete}. The dual $E'$ is a union of compact pieces, the equicontinuous sets. Suppose that a set $H\subset E'$ meets each piece in a closed set. Is $H$ closed? For linear maps the answer was a criterion for completeness of $E$. For Fr\'echet spaces something much stronger is true.

\begin{theorem}[Banach--Dieudonn\'e, \pg{159}]\label{thm:bd}
Let $E$ be a metrisable locally convex space. A set $U\subset E'$ whose intersection with each equicontinuous set $A$ is weakly open in $A$ is open for the topology of uniform convergence on compact sets of $E$ (indeed on sequences of $E$ tending to $0$).
\end{theorem}

\begin{corollary}[Corollary 3, \pg{159}]\label{cor:ks}
Let $E$ be a Fr\'echet space. A \emph{convex} set $H\subset E'$ is weakly closed if its intersection with each $V_n^\circ$ is weakly closed.
\end{corollary}

\begin{proof}[Proof of the theorem]
Translating, we may suppose $0\in U$ and look for a sequence tending to $0$ in $E$ whose polar lies in $U$. Let $(V_n)$ be a decreasing basis of neighbourhoods of $0$. We construct finite sets $K_0\subset E$ and $K_n\subset V_n$ such that, with $S_n=K_0\cup\dots\cup K_n$,
\[S_n^\circ\cap V_{n+1}^\circ\subset U\qquad\text{for all }n.\]
Suppose that this is done up to $n$. The set $C=V_{n+2}^\circ\setminus U$ is weakly compact, by Theorem~\ref{thm:alaoglu} and the hypothesis on $U$. Suppose that no finite $K\subset V_{n+1}$ will do for the next step. Then each of the closed sets $(S_n\cup K)^\circ\cap C$ is nonempty, and any finite number of them have a common point (take the union of the $K$'s). By compactness they all have a common point. It lies in $S_n^\circ\cap V_{n+1}^\circ$, which is contained in $U$, and also in $C$, which is disjoint from $U$. This is absurd. The first step is similar.

Let $K$ be the union of all the $K_n$. Its points, listed in order, form a sequence tending to $0$, since $K_n\subset V_n$. And $K^\circ\subset U$, because every point of $E'$ lies in some $V_{n+1}^\circ$.
\end{proof}

This is a proof to savour. One wants a single compact set in $E$ that controls infinitely many pieces of $E'$. Compactness in $E'$ makes each new piece cost only finitely many points, and metrisability lets those points be taken closer and closer to $0$.

The corollary follows, since the dual of $E'$, for uniform convergence on compact disks, is $E$ itself by Mackey's theorem, and so closed convex sets are the same for that topology and for the weak one.

\subsection{Closed images}\label{sec:closedrange}

We can now redeem a promise made in Section~\ref{sec:transpose}.

\begin{theorem}[Theorem 3, \pg{162}]\label{thm:closedrange}
Let $u:E\to F$ be a continuous linear map between Fr\'echet spaces. The following are equivalent:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item the image $u(E)$ is closed;
\item the image $u'(F')$ is weakly closed;
\item the image $u'(F')$ is strongly closed.
\end{enumerate}
In particular $u$ is onto if and only if $u'$ is one-to-one with closed image.
\end{theorem}

The equivalence of (a) and (b) comes from the general theory together with the homomorphism theorem. The surprise is (c). It is a much weaker condition than (b), for there are many more strongly closed sets than weakly closed ones. To go from (c) back to (b), one uses Corollary~\ref{cor:ks}: it is enough to look at each compact piece $V_n^\circ$ by itself, and inside each piece a Baire argument, due to K\"othe, does the rest \pp{162--163}.

What is it good for? Let $P$ be a differential operator with constant coefficients on $\R^n$, and ask whether $Pf=g$ can be solved in $\sE(\R^n)$ for every smooth $g$. By the theorem this is a question about the transpose, which acts on distributions of compact support. It must be shown to be one-to-one, which is easy by Fourier transform, and to have closed image, which requires an estimate. This is how Bernard Malgrange proved, in his thesis of 1955, that such equations can always be solved. He is the same Malgrange who had heard Grothendieck declare the subject dead.

\subsection{(DF) spaces}\label{sec:df}

Now for the other member of the pair.

\begin{definition}[\pg{164}]\label{def:df}
A locally convex space $H$ is a \emph{(DF) space} if
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item it has a countable basis of bounded sets: $B_1\subset B_2\subset\cdots$, such that every bounded set lies in some $B_n$;
\item a strongly bounded set in $H'$ that is a union of \emph{countably many} equicontinuous sets is equicontinuous.
\end{enumerate}
\end{definition}

The first condition is natural: it is what the dual of a Fr\'echet space obviously satisfies. The second looks strange. It is a weakened form of the barrelled property, restricted to countable unions. Why not simply require the space to be barrelled? Because the strong dual of a Fr\'echet space \emph{may fail to be barrelled}. K\"othe and Grothendieck had found examples, and this was one of the surprises that came out of the fourteen questions. What remains true in all cases is the countable version.

\begin{theorem}[Theorem 1, \pg{165}]
The strong dual of a metrisable locally convex space is a (DF) space. The strong dual of a (DF) space is a Fr\'echet space \pg{166}.
\end{theorem}

\begin{figure}[H]\centering
\begin{tikzpicture}[every node/.style={font=\small,align=center}]
\begin{scope}
\foreach\r/\s in{1.7/6,1.25/14,0.85/24,0.5/36}\draw[ink,thick,fill=ink!\s](0,0)circle(\r);\fill(0,0)circle(1.4pt);
\node at(0,-2.4){\textbf{Fr\'echet}\\a sequence of neighbourhoods\\shrinking to $0$};
\end{scope}
\begin{scope}[xshift=7cm]
\foreach\r/\s in{1.7/6,1.25/14,0.85/24,0.5/36}\draw[rust,thick,fill=rust!\s](0,0)circle(\r);\fill(0,0)circle(1.4pt);
\foreach\a in{45,135,225,315}\draw[rust,-Stealth,thick](\a:1.75)--(\a:2.15);
\node at(0,-2.6){\textbf{(DF)}\\a sequence of bounded sets\\growing to fill the space};
\end{scope}
\draw[<->,very thick,gray](2.4,0.2)--node[above]{strong dual}(4.5,0.2);
\end{tikzpicture}
\caption{Two kinds of countability. Only normed spaces have both: a metrisable (DF) space is normable \pg{169}.}\label{fig:df}
\end{figure}

What is gained by the definition? Above all a theorem on bilinear maps, which completes the discussion of Section~\ref{sec:bilinear}. For Fr\'echet spaces, separately continuous implies continuous. For (DF) spaces it is nearly as good.

\begin{theorem}[Theorem 2, \pg{168}]\label{thm:dfbil}
A hypocontinuous bilinear map $H_1\times H_2\to G$ on the product of two (DF) spaces is continuous. In particular, if $H_1$ and $H_2$ are also barrelled, every separately continuous bilinear map is continuous.
\end{theorem}
\begin{proof}
It is enough to treat scalar-valued maps. View $u$ as a linear map $H_1\to H_2'$. As $u$ is hypocontinuous, this map is continuous for the strong topology of $H_2'$, which is a Fr\'echet space.

First we find a neighbourhood $U$ of $0$ in $H_1$ such that $u(U)$ is \emph{bounded} in $H_2'$. Let $W_1,W_2,\dots$ be a basis of neighbourhoods in $H_2'$ and $U_n=u^{-1}(W_n)$. We want one neighbourhood $U$ that is absorbed by every $U_n$. By polarity this means: given countably many equicontinuous sets in $H_1'$, shrink them so that their union is equicontinuous. As $H_1'$ is metrisable, Theorem~\ref{thm:shrink} shrinks them so that the union is bounded; and then condition (ii) says that it is equicontinuous.

Now let $B_1\subset B_2\subset\cdots$ be a basis of bounded sets in $H_1$. By hypocontinuity each $u(B_n)$ is an equicontinuous subset of $H_2'$. So $u(U)=\bigcup_nu(U\cap B_n)$ is a bounded set and a countable union of equicontinuous sets. By (ii) again it is equicontinuous. This says that $|u(x,y)|\le1$ for all $x\in U$ and all $y$ in some neighbourhood of $0$ in $H_2$.
\end{proof}

The strange condition (ii) has been used twice, and it is just what the proof needs. This is how the definition was found.

\begin{example}[Holomorphic germs, \pp{172--173}]\label{ex:germs}
The space $H(K)$ of functions holomorphic near a compact set $K$ is a (DF) space, complete, barrelled, bornological and Montel. The reason is that the restriction maps $H(U_{n})\to H(U_{n+1})$ are \emph{compact}, by Montel's theorem: a family of holomorphic functions bounded on a region is relatively compact on any smaller one. A limit of spaces along compact maps has all the good properties one could wish.

A charming exercise \pg{173} identifies two such spaces. An entire function $f(z)=\sum a_nz^n$ is of exponential type if $|f(z)|\le Ce^{r|z|}$ for some $C$ and $r$. The exercise says that the space of all of them is isomorphic to the space of functions holomorphic near $0$. The isomorphism sends $\sum a_nz^n$ to $\sum n!\,a_nz^n$. So the growth of a function at infinity is the same thing as the radius of convergence of another function at the origin.
\end{example}

\begin{errbox}{Errors on pages 166, 177 and 184}
These pages refer to results in ``Part 3, Section 5'' (or simply ``Section 5''). Part 3 has only four sections. Theorems 5 and 6, which are meant on pp.\,177 and 184, are in Section 4 \pp{174--175}. In the French there \emph{is} a Section 5: its Section 4 contains only the examples, and Section 5, \emph{Compl\'ements}, begins on p.\,317. The translation lost a section number on the way and did not adjust the references. On p.\,166 the reference (to Theorem 6, Corollary 1) is wrong in the French too (p.\,304). The more general result that is meant is Corollary 2 of Theorem 3 on p.\,174.
\end{errbox}

There remains a class of questions about when the strong dual of a Fr\'echet space is as good as one could hope. Grothendieck shows, without proof here, that it is barrelled if and only if it is bornological, and that this holds if the space is reflexive \pg{175}. The proofs are in his long memoir on the spaces (F) and (DF), which appeared in 1954 in the Brazilian journal \emph{Summa Brasiliensis Mathematicae} \cite{GroDF}, and to which he refers the reader.

\subsection{Schwartz spaces}\label{sec:schwartz}

We saw in Section~\ref{sec:subquot} that strong duals of subspaces and quotients can misbehave, even for Fr\'echet spaces. The last part of the chapter finds a class of spaces in which they do not.

It might be thought that Montel spaces would do, since their bounded sets are relatively compact. They do not, and the failure is dramatic. There is a Fr\'echet space that is Montel, and yet has a quotient that is a non-reflexive Banach space. The canonical map onto the quotient is then not even weakly compact, says Grothendieck, and allows himself an exclamation mark \pg{180}. The quotient has bounded sets that do not come from bounded sets above.

The remedy is to impose compactness not on the bounded sets but on the neighbourhoods.

\begin{definition}[\pg{182}]
$E$ is a \emph{Schwartz space} if for every neighbourhood $U$ of $0$ there is a smaller one $V$ that is precompact as judged by $U$: for each $\eps>0$, $V$ is covered by finitely many translates of $\eps U$.
\end{definition}

In terms of the Banach spaces $E_p$ attached to seminorms (Section~\ref{sec:semi}): for each $p$ there is a stronger seminorm $q$ such that the natural map $E_q\to E_p$ is compact. For $\sE(K)$, with $K$ a cube, this is the statement that a set of functions with bounded derivatives up to order $m+1$ is relatively compact for uniform convergence of derivatives up to order $m$ \pg{184}. We proved it on the way to Theorem~\ref{thm:montel}. All the usual spaces of smooth and of holomorphic functions are Schwartz spaces.

\begin{theorem}[Theorem 3, \pg{183}]\label{thm:schwartz}
Let $E$ be a Fr\'echet--Schwartz space and $F$ a closed subspace. Then $F$ and $E/F$ are Fr\'echet--Schwartz spaces, and the correspondences $F'=E'/F^\circ$ and $(E/F)'=F^\circ$ of Section~\ref{sec:subquot} are isomorphisms for the strong topologies.
\end{theorem}
\begin{proof}[Idea of the proof]
The defining property passes to subspaces and to quotients: this is where it is better than the Montel property. So $F$ and $E/F$ are again Montel. For the quotient one must show that every bounded set in $E/F$ comes from a bounded set in $E$. Now a bounded set in $E/F$ is relatively compact, and compact sets can always be lifted through a quotient of a Fr\'echet space \pg{155}. For the subspace, one uses that $F$ is reflexive.
\end{proof}

\begin{figure}[H]\centering
\begin{tikzpicture}[every node/.style={font=\small,align=center}]
\draw[ink,thick,fill=ink!5](0,0)ellipse(6.3 and 2.15);\node at(0,1.75){Fr\'echet spaces};
\draw[ink,thick,fill=ink!10](-0.2,-0.1)ellipse(5.1 and 1.6);\node at(-0.2,1.12){reflexive};
\draw[ink,thick,fill=ink!17](-0.4,-0.2)ellipse(3.9 and 1.1);\node at(-0.4,0.57){Montel};
\draw[rust,thick,fill=rust!18](-0.6,-0.32)ellipse(2.75 and 0.66);\node at(-0.6,0.02){Schwartz};
\draw[rust,thick,fill=rust!34](-0.6,-0.55)ellipse(1.15 and 0.27);\node at(-0.6,-0.55){nuclear};
\end{tikzpicture}
\caption{Classes of Fr\'echet spaces, from general to special. The two inner classes are stable under subspaces and quotients. The innermost belongs to the thesis and not to the course.}\label{fig:classes}
\end{figure}

For this class, then, duality works perfectly. Short exact sequences go to short exact sequences, with all topologies right. And the class is large enough to contain the spaces of analysis one actually meets. This is the end of the road that began with Dieudonn\'e and Schwartz's questions: not a theorem that all spaces are good, but a precise description of a world in which one can work without fear.

The final step, which the course does not take, is to replace \emph{compact} in the definition by something stronger. That is the subject of the thesis, and of Section~\ref{sec:after}.

\subsection{Three exercises to try}
\begin{enumerate}[itemsep=3pt]
\item \pg{169} Show that a space that is both metrisable and (DF) is normable. \emph{(Find one neighbourhood absorbed by all the others.)}
\item \pg{161} Let $u:E\to F$ be a linear map between Fr\'echet spaces, and suppose that $y'\circ u$ is continuous for each $y'$ in a set $H\subset F'$ whose combinations are weakly dense. Show that $u$ is continuous.
\item \pg{173} Prove the statement about functions of exponential type in Example~\ref{ex:germs}, at least as a one-to-one correspondence.
\end{enumerate}

%% file: s9.tex
\section{Compactness I: corners, and equations with finite defects}\label{sec:comp1}
\begin{center}\small\color{rust} Chapter 5 of the book, Parts 1 and 2, pp.\ 186--205\end{center}

The last chapter is the longest, and it is about compactness throughout. Its first two parts can be read independently of each other and of the rest \pg{186}. One is about the shape of compact convex sets. The other is about compact operators, and it leads, by a route that nobody could have predicted, to algebraic geometry.

\subsection{Extreme points}

A polygon is determined by its corners: it is the smallest convex set that contains them. A round disc has no corners in the ordinary sense, but it has points that play the same role, namely all the points of its boundary circle. What the two cases have in common is this.

\begin{definition}[\pg{186}]
Let $K$ be a convex set. A point $x\in K$ is \emph{extreme} if it is not in the interior of any segment contained in $K$. More generally a \emph{face} of $K$ is a nonempty convex subset $S$ such that every segment in $K$ whose interior meets $S$ lies entirely in $S$.
\end{definition}

(The book speaks of ``support varieties'' and works with the affine subspaces that cut out the faces.) The faces of a cube are its square sides, its edges, its corners, and the cube itself. An extreme point is a face consisting of one point. Two facts are immediate. A face of a face is a face. And if $x'$ is a real linear map that attains its maximum on $K$, then the set of points where it does so is a face.

\begin{figure}[H]\centering
\begin{tikzpicture}[scale=0.9]
\begin{scope}
\coordinate(a)at(0,0);\coordinate(b)at(2,-0.3);\coordinate(c)at(2.7,1.1);\coordinate(d)at(1.2,2.1);\coordinate(e)at(-0.3,1.4);
\draw[ink,thick,fill=ink!10](a)--(b)--(c)--(d)--(e)--cycle;\foreach\p in{a,b,c,d,e}\fill[rust](\p)circle(2.6pt);
\node[below]at(1.2,-0.6){\small five};
\end{scope}
\begin{scope}[xshift=5.3cm,yshift=0.9cm]
\fill[ink!10](0,0)circle(1.2);\draw[rust,line width=1.8pt](0,0)circle(1.2);\node[below]at(0,-1.5){\small a whole circle};
\end{scope}
\begin{scope}[xshift=9.4cm,yshift=0.9cm]
\fill[ink!10](-1,-1)--(1,-1)arc(-90:90:1)--(-1,1)--cycle;
\draw[ink,thick](-1,-1)--(1,-1)(-1,1)--(1,1)(-1,-1)--(-1,1);\draw[rust,line width=1.8pt](1,-1)arc(-90:90:1);\fill[rust](-1,-1)circle(2.6pt)(-1,1)circle(2.6pt);
\node[below]at(0.4,-1.5){\small two corners and an arc};
\end{scope}
\end{tikzpicture}
\caption{Extreme points, in brown. In each case the convex set is recovered from them.}
\end{figure}

\begin{theorem}[Krein--Milman, \pp{187--188}]\label{thm:km}
A compact convex set $K$ in a Hausdorff locally convex space is the closed convex hull of its extreme points. In particular, if it is not empty it has some.
\end{theorem}
\begin{proof}
\emph{Every closed face contains an extreme point.} Among the closed faces contained in a given one there is a minimal one, $S$, by Zorn's lemma; for the intersection of a decreasing family of nonempty compact sets is nonempty, and it is again a face. If $S$ had two different points, some continuous real linear map would separate them. The set where it attains its maximum on $S$ would be a strictly smaller closed face. So $S$ is a single point, and it is extreme.

\emph{The extreme points are enough.} Let $K_1$ be their closed convex hull, and suppose there is $x\in K$ outside $K_1$. By Theorem~\ref{thm:half} some real linear map $x'$ satisfies $\langle x,x'\rangle>\max_{K_1}x'$. The set where $x'$ attains its maximum on $K$ is a closed face of $K$, and it does not meet $K_1$. But it contains an extreme point, by the first part. Contradiction.
\end{proof}

The proof finds corners by sliding a hyperplane until it just touches the set, then doing the same inside the set of contact, and so on, for ever if need be. Compactness ensures that the process never ends with nothing.

\begin{example}[Probability measures, \pg{191}]
Let $M$ be a compact space, and $K$ the set of positive measures of total mass $1$ on $M$. It is convex, and compact for the weak topology. Its extreme points are the unit masses at single points of $M$: for if a measure charges two disjoint sets it can be split into two parts, and is an average of them. So the theorem says that every probability measure is a limit of averages of point masses. The space $M$ can be recovered from the convex set $K$ as its set of corners.
\end{example}

\begin{example}[Balls without corners]\label{ex:ball}
In the space of continuous real functions on $[0,1]$, a function in the unit ball is extreme only if $|f(t)|=1$ for every $t$: where $|f|<1$ there is room to move up and down. As $f$ is continuous, that leaves the two constants $1$ and $-1$ \pg{191}. Their convex hull is a segment, not the ball. So the ball is not compact in \emph{any} Hausdorff locally convex topology on this space. But the unit ball of a dual Banach space is always weakly compact. Hence \emph{the space $C[0,1]$ is not the dual of any Banach space.} (The last step is not in the book.) A question about the inner structure of a space has been answered by counting the corners of its ball.
\end{example}

Convex \emph{cones} have no corners except their vertex. Their extreme generators take the place of extreme points, and the course proves a corresponding theorem \pg{190}. In an ordered vector space, a positive element lies on an extreme generator when everything between $0$ and it is a multiple of it. It is, so to speak, an atom of positivity.

\begin{later}{What happened later: Choquet's theorem}
The Krein--Milman theorem gives each point of $K$ as a \emph{limit} of averages of extreme points. One would like an exact average. In 1956 Gustave Choquet proved that if $K$ is metrisable, every point $x$ of $K$ is the centre of mass of a probability measure carried by the extreme points themselves. He also described the sets $K$ for which this measure is unique; they are infinite-dimensional versions of the triangle and the tetrahedron, and are called simplices. Horv\'ath, writing twenty years after the course, considered Choquet's theory one of the most important contributions made to functional analysis in the interval \cite{Horvath}. It turned a theorem of geometry into a tool for representing things: positive functions, invariant measures, states of physical systems.
\end{later}

\subsection{Small perturbations and compact ones}\label{sec:pert}

We turn to equations. Let $u:E\to F$ be a linear map for which the equation $u(x)=y$ is perfectly solvable. If we disturb $u$ by adding another map $v$, how much of the solvability is left? If $v$ is small in norm, all of it: the inverse can be corrected by a geometric series \pg{199}. If $v$ is \emph{compact}, it need not be small. But then, in a sense, it is small in all but finitely many directions. The theorem says that the damage is finite.

\begin{theorem}[Theorem 1, \pg{193}]\label{thm:pert1}
Let $u,v:E\to F$ be continuous linear maps, with $u$ an isomorphism onto a closed subspace and $v$ compact. Then $u+v$ has a finite-dimensional kernel and a closed image.
\end{theorem}
\begin{proof}[Proof for Banach spaces]
Let $w=u+v$ and $N=\ker w$. On $N$ we have $u=-v$. So $u$ sends the unit ball of $N$ to a relatively compact set, and as $u$ is an isomorphism, the ball itself is relatively compact. By Theorem~\ref{thm:riesz}, $N$ is finite-dimensional.

Now replace $E$ by a closed supplement of $N$, so that $w$ is one-to-one. We claim that $\|w(x)\|\ge c\|x\|$ for some $c>0$; this implies that the image is closed. If not, there are $x_n$ with $\|x_n\|=1$ and $w(x_n)\to0$. Passing to a subsequence, $v(x_n)$ converges to some $z$, since $v$ is compact. Then $u(x_n)=w(x_n)-v(x_n)\to-z$. As $u$ is an isomorphism onto a closed subspace, $x_n$ converges to some $x$. Then $\|x\|=1$ and $w(x)=0$, which contradicts the fact that $w$ is one-to-one.
\end{proof}

By passing to transposes one gets the companion statement, in which ``one-to-one'' is replaced by ``onto''.

\begin{theorem}[Corollaries 1 and 2, \pg{195}]\label{thm:pert2}
Let $E,F,G$ be Fr\'echet spaces.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item If $u:E\to G$ is onto and $v:E\to G$ is compact, then $u+v$ has closed image of finite codimension.
\item If $u:E\to G$ is continuous, $v:F\to G$ compact, and $u(E)+v(F)=G$, then $u(E)$ is closed and has finite codimension.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) For Banach spaces, $u'$ is an isomorphism onto a closed subspace and $v'$ is compact (Theorem~\ref{thm:schauder}). So $u'+v'$ has closed image and finite-dimensional kernel. By Theorem~\ref{thm:closedrange} $u+v$ has closed image, and the codimension of the image is the dimension of the kernel of the transpose. For Fr\'echet spaces the argument is the same with suitable topologies on the duals.

(b) On $E\times F$ consider the map $(x,y)\mapsto u(x)+v(y)$, which is onto, and subtract from it the compact map $(x,y)\mapsto v(y)$. By (a), what is left, $(x,y)\mapsto u(x)$, has closed image of finite codimension.
\end{proof}

Statement (b) is remarkable. It says: if a problem can be solved \emph{with a compact amount of help}, it can almost be solved without any. Only finitely many conditions stand in the way.

\subsection{A note by Schwartz, and what became of it}\label{sec:finitude}

Grothendieck introduces these theorems by saying that he follows almost word for word a recent note by L.~Schwartz \pg{193}. The remark is easily passed over. It deserves a closer look.

On 26~April 1954, the year of the S\~ao Paulo course, Jean-Pierre Serre gave a talk in Henri Cartan's seminar at the \'Ecole Normale Sup\'erieure in Paris. Its title was ``Two theorems on completely continuous maps'', and he attributes both to Schwartz. The first is Theorem~\ref{thm:pert1}, with the same proof \cite{Serre54}. Why should a seminar on several complex variables and sheaves take an interest in compact operators? The answer came a week later. On 3~May Cartan himself spoke, under the title ``A finiteness theorem'' \cite{Cartan54}. The result is due to Cartan and Serre: \emph{if $X$ is a compact complex manifold and $\mathcal F$ a coherent analytic sheaf on it, the cohomology groups $H^q(X,\mathcal F)$ are finite-dimensional.}

A reader of the present commentary is in a position to follow the heart of the proof, granting two facts from complex analysis. Cohomology measures the obstruction to assembling local solutions into global ones. To compute it, cover $X$ by finitely many small open sets. There are then Fr\'echet spaces $C^{q-1}$ and $Z^q$, made of holomorphic data on the sets of the cover and on their intersections, and a continuous map $\delta:C^{q-1}\to Z^q$, such that
\[H^q=Z^q/\delta(C^{q-1}).\]
Now cover $X$ again, by slightly \emph{larger} sets. This gives a second pair of spaces, and a restriction map $r:\widetilde Z^q\to Z^q$. The first fact is that both covers compute the same cohomology; in particular
\[\delta(C^{q-1})+r(\widetilde Z^q)=Z^q.\]
The second fact is Montel's theorem: restriction of holomorphic functions to a smaller set is \emph{compact}. So we are exactly in the situation of Theorem~\ref{thm:pert2}(b). The space $\delta(C^{q-1})$ has finite codimension in $Z^q$, and $H^q$ is finite-dimensional.

\begin{figure}[H]\centering
\begin{tikzpicture}[scale=0.85,every node/.style={font=\small,align=center}]
\begin{scope}
\draw[thick,gray!70!black](0,0)circle(1.7);
\foreach\a in{0,72,...,288}{\draw[ink,thick,fill=ink!20,fill opacity=0.45](\a:1.7)circle(1.17);}
\foreach\a in{0,72,...,288}{\draw[rust,thick,densely dashed](\a:1.7)circle(1.5);}
\node at(0,0){$X$};
\end{scope}
\node[right,align=left]at(4.1,1.5){\textcolor{rust}{\textbf{larger sets}} (dashed): data that extend a little further};
\node[right,align=left]at(4.1,0.75){\qquad$\Big\downarrow$ \ restriction $r$: a \emph{compact} map, by Montel's theorem};
\node[right,align=left]at(4.1,0.0){\textcolor{ink}{\textbf{smaller sets}} (shaded): the data we want to understand};
\node[right,align=left]at(4.1,-1.0){$\delta(C^{q-1})+r(\widetilde Z^q)=Z^q$, so by Theorem~\ref{thm:pert2}(b)\\ $\delta(C^{q-1})$ has finite codimension.};
\end{tikzpicture}
\caption{The finiteness theorem of Cartan and Serre. The compactness of $X$ allows two finite covers, one inside the other; the compactness of $r$ does the rest.}\label{fig:finitude}
\end{figure}

Finiteness theorems of this kind are the ground on which the geometry of the following decade was built. Serre proved the corresponding theorem for algebraic varieties in his paper on coherent algebraic sheaves in 1955, by quite different, purely algebraic means, and compared the two worlds in 1956. Grothendieck, whose correspondence with Serre dates from these years, generalised the finiteness and duality theorems to families of varieties, and this generalisation is among the first achievements of his new life.

So the pages before us are not only a chapter of functional analysis. At the very time when he was teaching the theorem in S\~ao Paulo, it was being used in Paris to open the subject to which he would turn next. It would be wrong to say that the course contains the germ of the later work. But the two do touch here, in a precise spot and at a precise date.

\subsection{The theory of Riesz}\label{sec:riesz}

The classical case, which goes back to Fredholm and to Riesz, is $E=F$ and $u$ the identity. Let $v$ be a compact operator in $E$, and consider $1+v$. The model is an integral equation
\[x(s)+\int_0^1k(s,t)\,x(t)\,dt=y(s),\]
in which the integral operator is compact as soon as $k$ is continuous.

\begin{theorem}[Fundamental theorem, \pg{203}]\label{thm:fred}
Let $v$ be a compact operator in a Hausdorff locally convex space $E$, and $w=1+v$. Then the kernel of $w$ has finite dimension, the image of $w$ is closed, and
\[\dim\ker w=\operatorname{codim}w(E).\]
Moreover $E$ is the topological direct sum of two subspaces preserved by $w$: a finite-dimensional one, on which some power of $w$ is zero, and one on which $w$ is an automorphism.
\end{theorem}

The equality of the two numbers is the famous \emph{alternative}. Either $w(x)=y$ has exactly one solution for every $y$, or the homogeneous equation $w(x)=0$ has a nonzero solution. In finite dimension this is familiar: a square matrix is one-to-one if and only if it is onto. The theorem says that the identity plus a compact operator behaves in this respect like a square matrix.

\begin{proof}[Proof of the equality, for Banach spaces]
That $\ker w$ and $\operatorname{codim}w(E)$ are finite is contained in the theorems above. The same holds for each power, since $w^n=1+(\text{compact})$. Consider the increasing sequence $N_n=\ker w^n$. We claim that it stops growing. If not, choose $x_n\in N_{n+1}$ with $\|x_n\|=1$ at distance at least $\frac12$ from $N_n$. For $m>n$
\[v(x_m)-v(x_n)=\bigl(w(x_m)-w(x_n)+x_n\bigr)-x_m ,\]
and the bracket lies in $N_m$. So $\|v(x_m)-v(x_n)\|\ge\frac12$, and the sequence $v(x_n)$ has no convergent subsequence, although $v$ is compact. This is absurd. In the same way, applied to the transpose, the decreasing sequence of images $w^n(E)$ stops shrinking. It is then a matter of pure algebra \pp{196--197} that both sequences stop at the same $n$, that $E=\ker w^n\oplus w^n(E)$, and that $w$ is one-to-one and onto on the second summand. On the first summand, which is finite-dimensional, the dimension of the kernel equals the codimension of the image.
\end{proof}

\begin{corollary}[\pg{204}]
The nonzero points of the spectrum of a compact operator are eigenvalues of finite multiplicity, and form a finite set or a sequence tending to $0$.
\end{corollary}

\begin{figure}[H]\centering
\begin{tikzpicture}[scale=1.15]
\draw[gray,thin](-2.6,0)--(2.9,0)(0,-1.6)--(0,1.6);
\draw[ink,densely dashed](0,0)circle(0.55);
\foreach\r/\a in{2.3/20,1.9/140,1.6/250,1.25/75,1.0/200,0.85/310,0.7/110}\fill[rust](\a:\r)circle(2.2pt);
\foreach\r/\a in{0.48/20,0.42/160,0.36/260,0.3/60,0.25/200,0.2/330,0.15/120,0.11/250,0.07/30}\fill[rust](\a:\r)circle(1.1pt);
\node[ink,right]at(0.75,-0.72){\small $|\lambda|=\eps$};
\node[right,align=left]at(3.4,0){\small Outside any small circle there\\\small are only finitely many points,\\\small and to each corresponds a\\\small finite-dimensional space.};
\end{tikzpicture}
\caption{The spectrum of a compact operator. The infinite dimension of the space is concentrated at $0$.}
\end{figure}

In a general locally convex space nothing of the sort is true for operators that are not compact. The course has a cheerful exercise about this \pp{200--201}: \emph{every} nonempty set of complex numbers, however wild, is the spectrum of some continuous operator in some locally convex space; and there is a continuous operator in a Fr\'echet space whose spectrum is empty. The well-behaved spectrum of Banach's theory depends on the norm. For compact operators the norm can be dispensed with, thanks to a neat remark \pp{199--200}. A compact (or merely bounded) operator $u$ in $E$ maps $E$ into some little Banach space $E_B$. The operator it induces there has the same nonzero spectrum, for the same algebraic reason that $AB$ and $BA$ have the same nonzero eigenvalues. So one may always argue in a Banach space.

\begin{errbox}{Errors on pages 194 to 200}
On p.\,194, Theorem 2 speaks of ``a closed subspace of finite codimension of $E$''; it should be \emph{of $F$}. In the next line, ``Equip $E$, $F'$'' should be $E'$, $F'$. The first error is in the French (p.\,354), the second is not.

On pp.\,197 and 198 the French \emph{biunivoque} (one-to-one) has been rendered as ``bijective''. So we read on p.\,197 that a map ``is clearly bijective \dots\ and we shall show it is \emph{onto}'', and on p.\,198 that $\lambda$ is an eigenvalue if and only if $\lambda1-u$ is not bijective, which contradicts the rest of the sentence. In both places read \emph{one-to-one}. Horv\'ath complains of the first. The French is clear both times (pp.\,359, 360).

On pp.\,199 and 200, several references are one number too low: the openness of the set of invertible elements is Proposition 4, not 3, and the comparison of spectra is Proposition 5, not 4. These are in the French (pp.\,362, 365).
\end{errbox}

\subsection{Four exercises to try}
\begin{enumerate}[itemsep=3pt]
\item \pg{191} Show that in a finite-dimensional space a compact convex set is the convex hull of its extreme points, with no closure needed. \emph{(Induct on the dimension.)}
\item \pg{191} Let $u:E\to F$ be continuous and linear and $K\subset E$ compact and convex. Show that every extreme point of $u(K)$ is the image of an extreme point of $K$. Is the converse true?
\item (Not in the book.) Show that the unit ball of $c_0$ has no extreme points. Deduce that $c_0$ is not the dual of a Banach space.
\item \pg{205} Let $(\lambda_n)$ be a bounded sequence and $u$ the operator $(x_n)\mapsto(\lambda_nx_n)$ in $\ell^2$. Show that $u$ is compact if and only if $\lambda_n\to0$, and find its spectrum in that case.
\end{enumerate}

%% file: s10.tex
\section{Compactness II: sequences, hulls, and integrable functions}\label{sec:comp2}
\begin{center}\small\color{rust} Chapter 5 of the book, Parts 3 and 4, pp.\ 206--245\end{center}

These forty pages are the hardest in the book, and also the most personal. The questions had occupied Grothendieck in two papers of 1952 and 1953, on compactness in function spaces and on weakly compact maps defined on spaces $C(K)$. More than half the space is given to exercises, many of which are theorems from those papers. Horv\'ath observes that much of this material is not to be found elsewhere \cite{Horvath}.

\subsection{Can sequences be trusted?}\label{sec:eberlein}

In a metric space there are several ways to say that a set $A$ is relatively compact, and they agree: every sequence in $A$ has a subsequence that converges; every sequence in $A$ has a cluster point; the closure of $A$ is compact. The weak topology of an infinite-dimensional space is not metrisable. There compactness must be defined with general filters or coverings, and sequences may be misleading. In the dual of $\ell^\infty$, for instance, the unit ball is weakly compact, but the sequence of coordinate functions has no weakly convergent subsequence at all \pg{207}.

It is therefore good news that for the weak topology of a \emph{Banach} space, the naive criteria are right.

\begin{theorem}[\v Smulian, Eberlein, \pp{207--209}]\label{thm:eberlein}
For a subset $A$ of a Banach space the following are equivalent:
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item $A$ is relatively weakly compact;
\item every sequence in $A$ has a subsequence that converges weakly;
\item every sequence in $A$ has a weak cluster point.
\end{enumerate}
\end{theorem}

The passage from (a) to (b) is \v Smulian's theorem. It is proved by noticing that a sequence lives in a separable subspace, where countably many instruments suffice. The deep implication is from (c) to (a), due to W.~F.~Eberlein. Grothendieck's treatment is characteristic. He sees that the theorem is not about Banach spaces. It is about continuous functions.

\begin{proposition}[Proposition 2, \pg{207}]\label{prop:double}
Let $K$ be a compact space, and $A$ a set of continuous functions on $K$ such that every sequence in $A$ has a cluster point \emph{in $C(K)$} for pointwise convergence. Then every function in the pointwise closure of $A$ is continuous, and $A$ is relatively compact in $C(K)$ for pointwise convergence.
\end{proposition}
\begin{proof}
Let $f$ be in the pointwise closure of $A$ and suppose that $f$ is not continuous at $a\in K$. Then for some $\eps>0$ every neighbourhood of $a$ contains a point $x$ with $|f(x)-f(a)|\ge\eps$. We choose functions $f_n\in A$ and points $x_n\in K$ in turn, each choice answering the previous ones. Put $x_0=a$.
\begin{itemize}[itemsep=1pt]
\item Choose $f_n\in A$ so close to $f$ that $|f_n(x_i)-f(x_i)|\le\frac1n$ for $i=0,1,\dots,n-1$. (This is possible because $f$ is in the pointwise closure.)
\item Choose $x_n$ so close to $a$ that $|f_i(x_n)-f_i(a)|\le\frac1n$ for $i=1,\dots,n$, and yet $|f(x_n)-f(a)|\ge\eps$. (This is possible because the $f_i$ are continuous and $f$ is not.)
\end{itemize}
Now let $g\in C(K)$ be a cluster point of the sequence $(f_n)$, and $x\in K$ a cluster point of $(x_n)$. By the first choice $g(x_i)=f(x_i)$ for every $i$. By the second, $f_i(x)=f_i(a)$ for every $i$.

What is $g(x)$? It is a cluster point of the numbers $f_n(x)=f_n(a)$, which tend to $f(a)$. So $g(x)=f(a)$. But $g$ is continuous, so $g(x)$ is also a cluster point of the numbers $g(x_n)=f(x_n)$, all of which are at distance at least $\eps$ from $f(a)$. This is a contradiction.

So the pointwise closure of $A$ consists of continuous functions. As $A$ is bounded at each point, that closure is a closed part of a product of compact discs, hence compact.
\end{proof}

\begin{figure}[H]\centering
\begin{tikzpicture}[every node/.style={font=\small},x=1.6cm]
\foreach\i in{1,2,3,4}{\node[draw=ink,thick,fill=ink!10,circle,inner sep=2.5pt](f\i)at(\i,1.2){$f_{\i}$};}
\foreach\i in{0,1,2,3}{\node[draw=rust,thick,fill=rust!12,circle,inner sep=2.5pt](x\i)at(\i+0.5,-0.3){$x_{\i}$};}
\foreach\i/\j in{0/1,1/2,2/3,3/4}\draw[ink,-{Stealth}](x\i)--(f\j);
\foreach\i in{1,2,3}\draw[rust,-{Stealth}](f\i)--(x\i);
\node at(4.9,0.45){$\cdots$};
\node[right,ink,align=left]at(5.15,1.2){$f_n$ agrees with $f$\\ at the points already chosen};
\node[right,rust,align=left]at(5.15,-0.3){$x_n$ is not told apart from $a$\\by the functions already chosen};
\end{tikzpicture}
\caption{The zigzag in the proof of Proposition~\ref{prop:double}. Going to the limit in the two possible orders gives two different answers.}\label{fig:zigzag}
\end{figure}

The contradiction comes from taking two limits in two different orders. The idea was developed by Grothendieck into a criterion that is now called by his name, the \emph{double limit criterion}: a bounded set of functions is weakly compact precisely when such exchanges of limits are always legitimate. It has had a long career, extending as far as mathematical logic, where the same combinatorial pattern separates ``stable'' theories from the others.

To obtain Eberlein's theorem, regard the points of a Banach space $E$ as continuous functions on the unit ball $K$ of $E'$, compact for the weak topology. Pointwise convergence on $K$ is weak convergence in $E$. The proposition says that the weak closure of $A$ (taken among all linear maps on $E'$) consists of functions continuous on $K$, and by the completeness theorem of Section~\ref{sec:complete} those are the elements of $E$.

For the space $C(K)$ itself there is a sharper result, of great practical use.

\begin{theorem}[Theorem 3, \pg{209}]\label{thm:CKweak}
A subset of $C(K)$ is relatively weakly compact if and only if it is bounded and relatively compact for \emph{pointwise} convergence in $C(K)$.
\end{theorem}
\begin{proof}
One direction is clear. For the other, let $(f_n)$ be a sequence in the set. By \v Smulian's argument it has a subsequence that converges at each point to a continuous $f$. The instruments on $C(K)$ are the measures on $K$, and by Lebesgue's theorem on bounded convergence $\int f_nd\mu\to\int f\,d\mu$ for each of them. So the subsequence converges weakly, and we apply Eberlein's theorem.
\end{proof}

The weak topology of $C(K)$ is defined by all measures on $K$, which may be complicated objects. The theorem says that for compactness only the simplest of them, the point masses, need be consulted.

\subsection{Convex hulls and integrals}

If $A$ is compact, is its closed convex hull compact? For the original topology of a complete space this is easy, since a hull is not much bigger than the set. For the weak topology it is a theorem.

\begin{theorem}[Krein, \pg{211}]\label{thm:krein}
In a complete (or merely quasi-complete) locally convex space, the closed convex hull of a weakly compact set is weakly compact.
\end{theorem}

The proof again passes through $C(A)$, the space of continuous functions on the given set, and Theorem~\ref{thm:CKweak} \pg{212}. The main use of the theorem is to integrate. Let $f$ be a function from a compact space $K$ with a measure $\mu$ to a space $E$, continuous for the weak topology. We would like to give a meaning to $\int f\,d\mu$ as a point of $E$. Testing with instruments we know what it should be: the linear map $x'\mapsto\int\langle f(t),x'\rangle d\mu(t)$ on $E'$. That is an element of the space of \emph{all} linear maps on $E'$. Is it in $E$? For $\mu$ positive of mass $1$, an integral is a kind of average, so it must lie in the closed convex hull of $f(K)$, taken in the large space. By Krein's theorem the hull taken in $E$ is weakly compact, hence closed in the large space. So the integral has nowhere to escape \pg{212}.

\subsection{Weak compactness in $L^1$}\label{sec:dp}

Let $\mu$ be a measure on a space $M$, and $L^1$ the space of integrable functions. It is not reflexive, so bounded sets need not be relatively weakly compact. What can prevent it? There are two ways for a bounded sequence of functions to lose its mass: it can concentrate on smaller and smaller sets, or it can run away to infinity.

\begin{figure}[H]\centering
\begin{tikzpicture}[scale=0.8]
\begin{scope}
\draw[->,gray](-0.2,0)--(4.4,0);\draw[->,gray](0,-0.2)--(0,3.5);
\foreach\n/\w/\h/\c in{1/2.4/0.7/30,2/1.2/1.4/50,3/0.6/2.8/85}\draw[ink!\c,thick,fill=ink!\c,fill opacity=0.15](0,0)rectangle(\w,\h);
\node[below,align=center]at(2.1,-0.2){\small \textbf{Concentration.} $n$ on $[0,\frac1n]$.\\\small The area is always $1$.};
\end{scope}
\begin{scope}[xshift=7.4cm]
\draw[->,gray](-0.2,0)--(7.2,0);\draw[->,gray](0,-0.2)--(0,3.5);
\foreach\n/\c in{0/30,2.1/50,4.2/85}\draw[rust!\c,thick,fill=rust!\c,fill opacity=0.15](\n+0.2,0)rectangle(\n+1.6,1.4);
\draw[->,thick,rust](2.6,2.0)--(5.6,2.0);
\node[below,align=center]at(3.5,-0.2){\small \textbf{Escape.} $1$ on $[n,n+1]$.\\\small The area is always $1$.};
\end{scope}
\end{tikzpicture}
\caption{The two ways to fail to be weakly compact in $L^1$. The Dunford--Pettis theorem says that there is no third.}\label{fig:escape}
\end{figure}

\begin{theorem}[Dunford--Pettis, \pg{220}]\label{thm:dp}
A \emph{bounded} subset $H$ of $L^1(\mu)$ is relatively weakly compact if and only if
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item for every $\eps>0$ there is $\eta>0$ such that $\int_A|f|\,d\mu\le\eps$ for all $f\in H$ and all measurable $A$ with $\mu(A)\le\eta$;
\item for every $\eps>0$ there is a compact $C\subset M$ such that $\int_{M\setminus C}|f|\,d\mu\le\eps$ for all $f\in H$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof that the conditions suffice]
By (b) we may cut off everything outside a compact set, at the cost of an error at most $\eps$; so suppose $\mu(M)<\infty$. Let $\|f\|\le c$ for $f\in H$. The set where $|f|>n$ has measure at most $c/n$. So, by (a), for $n$ large the part of $f$ on that set has norm at most $\eps$, for all $f\in H$ at once. The remaining part of $f$ is bounded by $n$. Now the functions bounded by $n$ form a weakly compact set in $L^1$: they are a ball in $L^\infty$, which is a dual space. Thus $H$ lies within $2\eps$ of a weakly compact set, for every $\eps>0$. A set with this property is relatively weakly compact \pg{221}: its weak closure in the bidual is within $2\eps$ of $E$ for every $\eps$, hence in $E$.
\end{proof}

The converse is the harder half. Suppose that a sequence in $H$ violates (a). One can then find small sets $A_1,A_2,\dots$ on which successive members $f_1,f_2,\dots$ keep a definite amount of mass. By choosing them thin enough, and passing to subsequences, one arranges that $f_k$ has almost none of its mass on the other $A_j$. The union of all the $A_j$ is then a single set, on which the integrals of the $f_k$ do not tend to where they should \pp{217--219}. This is a ``sliding hump'', the same argument that shows that in $\ell^1$ weak convergence implies norm convergence.

\begin{errbox}{Theorem 1 on page 220 is misprinted, and more}
Condition (a) in the book reads: ``For every $\eta>0$, there exists $\eps>0$ such that $A$ measurable and $\mu(A)\le\eta$ implies \dots\ $\le\eps$''. The quantifiers are the wrong way round. As printed, the condition says only that the integrals over sets of a given measure are bounded, which every bounded set in $L^1$ satisfies, including the first sequence in Figure~\ref{fig:escape}. The proof on the following pages uses the correct form, as stated above. The error goes back to the French typescript. There the two letters have been exchanged by hand in the copy consulted (French, p.\,400).

But the correct form raises a second point. The proof says that (a) implies that $H$ is bounded \pg{221}. This is true when points have measure zero, for then $M$ can be cut into finitely many pieces of measure less than $\eta$. If some points have positive mass it is false. Let $M$ be a single point of mass $1$. Then $L^1$ is the line, sets of measure less than $1$ are empty, and conditions (a) and (b) hold for the \emph{whole line}, which is certainly not relatively compact. So boundedness has to be required separately, as we have done. The point is Grothendieck's own: ``one sees first, easily, that (a) implies that $H$ is \emph{bounded}'', says the French (p.\,402).

On p.\,222, Corollary 1 says that $H$ is relatively weakly compact if $H'$ is, where $H'$ is the set of all $f$ with $|f|\le|g|$ for some $g\in H$. Since $H\subset H'$ this is trivial, and it is not what is used in Corollary 2. It should be the converse: $H'$ is, if $H$ is. The French has the same statement (p.\,403).
\end{errbox}

The theorem has several striking consequences.

\begin{corollary}[\pp{222--223}]\label{cor:L1}
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item If $f_n\in L^1$ and $\int f_nh\,d\mu$ converges for each bounded $h$, then $(f_n)$ converges weakly to an element of $L^1$.
\item A sequence in $L^1$ that converges weakly to $f$ and also converges to $f$ in measure on compact sets converges to $f$ in norm.
\end{enumerate}
\end{corollary}

Statement (a) says that no points are missing in the way that they were from $c_0$ in Section~\ref{sec:bidual}. Statement (b) splits norm convergence in $L^1$ into two complementary halves. Weak convergence prevents mass from concentrating or escaping, and convergence in measure prevents oscillation, of the kind seen in the ripples of Figure~\ref{fig:ripple}. In $\ell^1$ there is no room for oscillation, and weak convergence alone is enough. This is the result announced in Section~\ref{sec:compactsym}.

\subsection{The Dunford--Pettis property}

The following theorem is due to Dunford and Pettis for $L^1$, and to Grothendieck for $C(K)$.

\begin{theorem}[Theorem 2, \pg{233}]\label{thm:dpp}
Let $E$ be a space $L^1(\mu)$ or $C(K)$, and $u:E\to F$ a weakly compact map to a Banach space. Then $u$ sends weakly convergent sequences to norm convergent ones, and relatively weakly compact sets to relatively compact ones.
\end{theorem}
\begin{proof}[Proof for $C(K)$]
Let $f_n\to0$ weakly in $C(K)$. So $(f_n)$ is bounded and tends to $0$ at each point. We must show that $\langle u(f_n),y'\rangle=\int f_n\,d\mu_{y'}$ tends to $0$ uniformly for $y'$ in the unit ball of $F'$, where $\mu_{y'}=u'(y')$. Since $u$ is weakly compact, so is $u'$ (Theorem~\ref{thm:gantmacher}), and the measures $\mu_{y'}$ form a relatively weakly compact set. Suppose that the convergence is not uniform. Then there is a sequence $(y_n')$ with $|\int f_n\,d\mu_{y_n'}|\ge\delta>0$, along a subsequence. The countably many measures $\mu_{y_n'}$ can be written $g_n\,\mu$ with a single positive measure $\mu$ and $g_n\in L^1(\mu)$, and the $g_n$ form a relatively weakly compact set in $L^1(\mu)$. By Theorem~\ref{thm:dp} they satisfy condition (a). As $f_n\to0$ in measure, for large $n$ the function $f_n$ is small outside a set $A_n$ of measure less than $\eta$; and on $A_n$ the $g_n$ have integral at most $\eps$. So $\int f_ng_n\,d\mu\to0$, a contradiction.
\end{proof}

Spaces with the property in the theorem are now said to have the \emph{Dunford--Pettis property}, a name proposed here, in an exercise \pg{235}. It leads at once to a strange rule of composition: on such a space, \emph{the composite of two weakly compact operators is compact}. And it shows how far these spaces are from Hilbert space.

\begin{corollary}[\pg{236}]
A reflexive space with the Dunford--Pettis property is finite-dimensional. So no infinite-dimensional reflexive space has a supplement in a space $C(K)$ or $L^1$.
\end{corollary}
\begin{proof}
If $E$ is reflexive its identity map is weakly compact, and by the property it sends the unit ball, which is weakly compact, to a compact set. So $E$ is finite-dimensional by Theorem~\ref{thm:riesz}. A supplement of a space with the property inherits the property.
\end{proof}

Since every separable Banach space is a subspace of $C[0,1]$ and a quotient of $\ell^1$ (Section~\ref{sec:universal}), these two spaces are full of closed subspaces without supplements. The warning on page~35, that supplements may not exist, has become a theorem that they rarely do.

One more application must be mentioned, because it is so short and so surprising. It too is given as an exercise.

\begin{proposition}[Exercise 6, \pg{237}]\label{prop:finite}
Let $\mu$ be a measure of total mass $1$, and $S$ a closed subspace of $L^2(\mu)$ all of whose elements are \emph{bounded} functions. Then $S$ is finite-dimensional.
\end{proposition}
\begin{proof}
On $S$ the topology of $L^2$ and that of $L^\infty$ coincide. Indeed the identity map from $S$ with the $L^2$ norm to $L^\infty$ has a closed graph, so it is continuous. Therefore $S$ is a closed subspace of $L^\infty$ too, and its unit ball is weakly compact there, because $S$ is a Hilbert space. Now $L^\infty$ is a space $C(K)$ in disguise, and the inclusion $L^\infty\to L^2$ is weakly compact, since $L^2$ is reflexive. By Theorem~\ref{thm:dpp} it sends the ball of $S$ to a compact set. So the ball of $S$ is compact in $L^2$.
\end{proof}

The result holds in $L^p$ for all finite $p\ge1$. There is an elementary proof for $p=2$, which the reader is invited to find among the exercises. Grothendieck published the theorem in 1954, and it still appears in textbooks, usually with the elementary proof and without the reason.

\subsection{Representing operators, and two notes}\label{sec:notes}

The last major theorem describes weakly compact maps out of $L^1$ concretely. If $f:M\to E$ is a bounded measurable function, then
\[u(\varphi)=\int\varphi(t)f(t)\,d\mu(t)\]
defines a continuous map $L^1(\mu)\to E$: averaging the values of $f$ with weight $\varphi$. The theorem of Dunford, Pettis and Phillips says that \emph{every weakly compact map $L^1(\mu)\to E$ is of this form} \pg{234}. Grothendieck notes that it plays an important part in the theory of topological tensor products \pg{235}, and it does: it is what makes the formula $L^1\mathbin{\hat\otimes_\pi}E=L^1(E)$ useful.

Around it he places a study of functions $f$ that are integrable only in the weak sense, that is, after an instrument has been applied. And here the book's last open questions are found, in two notes, each beginning with the words ``we do not know'' \pp{230--231}.

The first asks this. Suppose that $f:M\to E$ is weakly integrable in such a way that the integral over each measurable set exists as a point of $E$. The set of all these integrals is relatively weakly compact. Is it relatively compact? He proves it in many cases. The second asks whether a certain weak compactness condition is by itself enough to guarantee that the integrals exist in $E$. The answers are given in the next section.

\begin{errbox}{Error on page 228}
At the end of Exercise 9 the reader is told that a step is proved ``by contradiction, \emph{not} at all trivial''. The French is \emph{pas tout \`a fait triviale} (p.\,414): not quite trivial. Horv\'ath had noticed this too. The difference may matter to someone who has been stuck for an hour.
\end{errbox}

\subsection{The end of the book}

There is no conclusion. The text stops after the last of a series of supplementary exercises, on page~245. The final one is about functions with values in $L^1$ and depends on whether certain cardinals are of measure zero, and so on the axioms of set theory. Thus the last pages of the book return to the question of Section~\ref{sec:cardinals}. It is an oddly fitting end. A course that began with the innocent remark that addition should be continuous finishes at the edge of what can be proved.

\subsection{Three exercises to try}
\begin{enumerate}[itemsep=3pt]
\item \pg{211} Let $A$ and $B$ be relatively weakly compact subsets of $C(K)$. Show that the set of products $fg$, $f\in A$, $g\in B$, is relatively weakly compact. \emph{(The weak topology seems to have nothing to do with multiplication. Use Theorem~\ref{thm:CKweak}.)}
\item \pg{236} Show that $L^1[0,1]$ is not isomorphic to a subspace of a reflexive space, and that $C[0,1]$ is not isomorphic to a subspace of $L^1(\mu)$. \emph{(For the second, compare what happens to weak Cauchy sequences.)}
\item \pg{237} Give an elementary proof of Proposition~\ref{prop:finite}: if $f_1,\dots,f_n$ are orthonormal in $S$ and $\|f\|_\infty\le c\|f\|_2$ on $S$, show that $\sum|f_i(t)|^2\le c^2$ for almost every $t$, and integrate.
\end{enumerate}

%% file: s11.tex
\section{What he did not know}\label{sec:open}

A book is usually judged by what it proves. This one can also be read for what it leaves undecided. In every case Grothendieck says plainly that he does not know, often in a remark of a single line. We collect these remarks here, with what has been learned since.

\subsection{The list}

\begin{center}\footnotesize\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}>{\raggedright}p{1.2cm}>{\raggedright}p{5.3cm}>{\raggedright\arraybackslash}p{7.9cm}@{}}\toprule
Page & The question & What became of it\\\midrule
41 & Is there an \emph{explicit} discontinuous linear map between complete metrisable spaces? & \textbf{No}, in the sense that none can be proved to exist without the axiom of choice (Solovay 1970; for this purpose no large cardinal is needed, Shelah 1984). See p.~\pageref{thm:graph}.\\
124 & Is every compact map a limit of maps of finite rank? (``True in all known cases.'') & \textbf{No} (Enflo 1972). Section~\ref{sec:p124}.\\
140 & In a strict inductive limit over an arbitrary index set, do bounded sets come from the steps? Is the limit complete? & \textbf{No} (Douady 1963, as reported by Horv\'ath).\\
149 & Can the hypotheses of the closed graph theorem for (LF) spaces be weakened? & \textbf{Yes}, very considerably (Schwartz, De Wilde, late 1960s). Section~\ref{sec:LF}.\\
152, 242 & Is $\R^I$ always bornological? Does every cardinal have ``measure zero''? & \textbf{Not decidable} from the usual axioms; equivalent to the non-existence of measurable cardinals. Section~\ref{sec:cardinals}.\\
173 & For which Fr\'echet spaces $E$ and (DF) spaces $H$ is $L_b(E,H)$ a (DF) space? & \textbf{Open in general} in 2003, with many partial results, connected with Taskinen's solution of a related problem from the thesis \cite{BB}.\\
230 & Is the set of all integrals of a (weakly) integrable function relatively compact? & \textbf{Yes} for the measures considered in the book (Stegall); \textbf{no} for abstract measures (Fremlin and Talagrand 1979).\\
231 & Does a weak compactness condition by itself make a weakly measurable function integrable? & \textbf{No} in general, even for bounded functions with values in $\ell^\infty$ (Fremlin and Talagrand).\\\bottomrule
\end{tabular}
\end{center}

To these should be added the completeness of regular limits. On p.\,148 this is presented not as open but as settled, by an example that does not settle it. The question seems to have been answered only in December 2026, as we saw in Section~\ref{sec:limits}.

\subsection{Three kinds of answer}

The first thing one notices is how many of the answers are \emph{no}. This is not because the questions were badly chosen. In each case the evidence available in 1954 pointed the other way, or did not point at all. What was missing was a supply of sufficiently strange examples. The functional analysis of the following decades became very good at manufacturing them.

The second thing is that the answers are of three different kinds.

Some questions were settled by an \textbf{object}. Someone constructed a space, or a function, and that was that. Enflo's space is of this kind. Such answers are final, but they often raise a new question: how common is the bad behaviour? In the case of the approximation property it turned out to be common indeed.

Some were settled by a \textbf{concept}. The closed graph theorem is an example. Nobody proved or refuted a statement. Instead a new class of spaces was found, in which the theorem was at home. This is the way Grothendieck preferred, and he had predicted that it would be possible.

And two were settled by \textbf{logic}. The question about discontinuous maps and the question about $\R^I$ look like ordinary questions of analysis. They turned out to be questions about the axioms of mathematics. This could not have been foreseen by most analysts of the time. It is striking how close Grothendieck came to seeing it. In both places he names the axiom that matters: the axiom of choice on p.\,41, and the existence of inaccessible cardinals on p.\,154.

\subsection{The case of the weak integral}

The question on p.\,230 deserves a word more, because its answer depends on a distinction that the book makes silently. Let $f$ be a function on a space $M$ with a measure, with values in a Banach space $E$, such that for each measurable set $A$ there is a point $\int_Af\,d\mu\in E$ giving the right value when tested by each instrument. Such functions are now called Pettis integrable, after B.~J.~Pettis. The set of all the points $\int_Af\,d\mu$ is relatively weakly compact. Is it relatively compact? He adds that it would be enough to decide the case where $M$ is the interval $[0,1]$ with ordinary length and $f$ is bounded.

Grothendieck works throughout in the framework of Bourbaki, in which $M$ is a locally compact space and measures are given by integration of continuous functions. For such measures the answer is yes. This is a theorem of Charles Stegall, published in 1979 in a paper of Fremlin and Talagrand \cite{FT}. In the same paper Fremlin and Talagrand show that for a general abstract measure, which need not live on a topological space in any reasonable way, the answer is no.

So the Bourbaki approach to integration, often criticised as too narrow for probability theory, was here exactly wide enough for the truth and too narrow for the counterexample. What Grothendieck did not know was, in his own setting, a theorem.

\subsection{What the questions have in common}

Most of them concern a single phenomenon: \emph{the passage from pieces to a whole}. Does a bounded set of a limit come from a piece? Does a map continuous on every piece have to be continuous? Can a map be assembled from maps of finite rank? Can the integral, known through each instrument, be assembled into a point? For Fr\'echet spaces, where countably many pieces suffice, Baire's theorem usually says yes. Beyond that, anything can happen.

When Grothendieck left analysis, he carried this problem with him. The theory of sheaves, which he learned in Cartan's seminar and made his own, is the general theory of passing from local pieces to global wholes. The great difference is that in geometry the failure of the pieces to fit is not a nuisance to be excluded by a hypothesis. It is measured, by cohomology, and the measurement is the object of study. It would go too far to say that the one led to the other. But a reader who comes from this book to the later work may feel that a question has at last been given its proper form.

%% file: s12.tex
\section{After S\~ao Paulo}\label{sec:after}

The course breaks off just before the place where Grothendieck's own most important contribution to analysis begins. In this last section we look briefly at what lay on the other side, first in analysis and then beyond it. Little of what follows is in the book.

\subsection{Nuclear spaces}\label{sec:nuclear}

At the end of Section~\ref{sec:frechet} we met Schwartz spaces: for each seminorm $p$ there is a stronger one $q$ such that the map $E_q\to E_p$ is compact. In the thesis \cite{Thesis} the word \emph{compact} is replaced by a stronger one.

\begin{definition}
A map $u:E\to F$ between Banach spaces is \emph{nuclear} if it can be written
\[u(x)=\sum_{n=1}^\infty\langle x,x_n'\rangle\,y_n\qquad\text{with}\quad\sum_n\|x_n'\|\,\|y_n\|<\infty .\]
A locally convex space is \emph{nuclear} if for each continuous seminorm $p$ there is a stronger one $q$ such that $E_q\to E_p$ is nuclear.
\end{definition}

A nuclear map is a sum of maps of rank one, with finite total cost. In the language of Section~\ref{sec:tensor}, it comes from an element of the \emph{larger} tensor product $E'\mathbin{\hat\otimes_\pi}F$: it is built from inside. For diagonal operators in $\ell^2$, compact means that the entries tend to $0$, and nuclear means that their sum converges.

\begin{example}[Smooth periodic functions]
Let $E$ be the space of smooth functions on the circle. A function is determined by its Fourier coefficients $c_k$, and it is smooth exactly when they decrease faster than any power of $k$. So $E$ is the space of such sequences, with the norms
\[p_m(c)=\Bigl(\sum_k(1+k^2)^{m}|c_k|^2\Bigr)^{1/2},\qquad m=0,1,2,\dots\]
Each $E_{p_m}$ is a Hilbert space, and the map $E_{p_{m+2}}\to E_{p_m}$ is, in suitable orthonormal bases, diagonal with entries $(1+k^2)^{-1}$. The sum $\sum_k(1+k^2)^{-1}$ converges. So the map is nuclear, and $E$ is a nuclear space. Two derivatives buy a convergent sum.
\end{example}

\begin{figure}[H]\centering
\begin{tikzpicture}[x=0.62cm,y=2.1cm]
\begin{scope}
\draw[gray,->](0,0)--(9.6,0);
\foreach\k in{1,...,9}{\pgfmathsetmacro{\h}{1/sqrt(\k)}\draw[ink,line width=5pt](\k,0)--(\k,\h);}
\node[below,align=center]at(4.8,-0.08){\small \textbf{Schwartz}: the entries tend to $0$.\\\small $E_q\to E_p$ is compact.};
\end{scope}
\begin{scope}[xshift=7.4cm]
\draw[gray,->](0,0)--(9.6,0);
\foreach\k in{1,...,9}{\pgfmathsetmacro{\h}{1/(\k*\k)}\draw[rust,line width=5pt](\k,0)--(\k,\h);}
\node[below,align=center]at(4.8,-0.08){\small \textbf{Nuclear}: their sum is finite.\\\small $E_q\to E_p$ is nuclear.};
\end{scope}
\end{tikzpicture}
\caption{Two degrees of smallness, for diagonal maps between Hilbert spaces.}
\end{figure}

All the usual spaces of smooth functions, holomorphic functions and distributions are nuclear. Infinite-dimensional Banach spaces never are. In fact nuclear spaces resemble finite-dimensional ones more than they resemble Banach spaces, and the central theorem explains in what sense.

\begin{theorem}[Grothendieck's thesis]
$E$ is nuclear if and only if the two extreme tensor products $E\mathbin{\hat\otimes_\pi}F$ and $E\mathbin{\hat\otimes_\eps}F$ coincide for every $F$.
\end{theorem}

For Banach spaces the square and the diamond of Figure~\ref{fig:three} move further apart with every new dimension. In a nuclear space the distance between them can always be made up by passing to a stronger seminorm. Everything that can be measured from outside can be built from inside. Among the consequences is Schwartz's \emph{kernel theorem}, which was the starting point: every continuous linear operator from test functions to distributions is given by a distribution in two variables, as every linear map between finite-dimensional spaces is given by a matrix. In a nuclear space there is no gap between operators and their matrices.

It will be noticed that nuclear spaces also have the approximation property. The abyss on page~124 does not open in the spaces for which the theory was made.

\subsection{The \emph{R\'esum\'e}}

During the S\~ao Paulo years Grothendieck wrote another paper, called \emph{R\'esum\'e de la th\'eorie m\'etrique des produits tensoriels topologiques} \cite{Resume}, about the gap itself. For Banach spaces the two extreme tensor norms are far apart. How far? His ``fundamental theorem'' says that in one important case the distance is bounded, once and for all.

\begin{theorem}[Grothendieck's inequality]
There is a constant $K$ with the following property. Let $(a_{ij})$ be any real matrix, of any size, such that $\bigl|\sum_{i,j}a_{ij}s_it_j\bigr|\le1$ for every choice of signs $s_i,t_j=\pm1$. Then for all vectors $x_i,y_j$ of length $1$ in any Hilbert space,
\[\Bigl|\sum_{i,j}a_{ij}(x_i,y_j)\Bigr|\le K.\]
\end{theorem}

Numbers of absolute value one have been replaced by unit vectors in a space of arbitrary dimension, and the damage is at most a factor $K$, independent of everything. The best value of $K$ is still not known; it lies between $1.67$ and $1.79$.

Published in the bulletin of the mathematical society of S\~ao Paulo, in French, in a condensed style, the paper was virtually ignored. In 1968 Joram Lindenstrauss and Aleksander Pe\l czy\'nski rewrote its main result in concrete language, and it became one of the starting points of modern Banach space theory \cite{Pisier}. Since then the inequality has turned up in places Grothendieck cannot have imagined: in quantum mechanics, where $K$ bounds the violation of Bell's inequalities, and in computer science, where it governs how well certain intractable problems can be approximated.

It is hard to think of another mathematician who could leave such a thing behind him and not look back.

\subsection{Across the bridge}

He spent the year 1955--56 in Kansas, and by then he was working on homological algebra. The paper that came out of it, published in the T\^ohoku mathematical journal in 1957, creates the setting in which the cohomology of sheaves can be defined in complete generality. Its axioms describe categories in which exact sequences behave as they should.

We have already seen two places where the road from one subject to the other is not a metaphor but a fact.

The first is the finiteness theorem of Cartan and Serre, which rests on the perturbation theorem of Section~\ref{sec:pert}.

The second is \emph{duality}. In 1955 Serre published a paper with the title \emph{Un th\'eor\`eme de dualit\'e} \cite{Serre55}. On a compact complex manifold it pairs the cohomology of a vector bundle in one degree with that of a related bundle in the complementary degree, so that each is the dual of the other. The proof given there is an application of the theory in this book. The cohomology groups are computed from a sequence of Fr\'echet spaces and continuous maps. Their transposes give a sequence of spaces of distributions. One has to know that the images are closed, so that quotients go over to subspaces as they should. This is precisely the subject of Sections~\ref{sec:subquot} and~\ref{sec:closedrange}.

Two years later, in May 1957, Grothendieck lectured to the Bourbaki seminar on ``duality theorems for coherent algebraic sheaves'' \cite{Gro57}. There are no topological vector spaces in it. The fields may have any characteristic, and the word \emph{closed} has a different meaning. But it is the same theorem, freed of its analysis. Duality had been the subject of his first published work, before he was twenty-two; it remained a subject of his for the next fifteen years, through the theory of dualising complexes and the duality of \'etale cohomology. If one had to name a single idea that runs through the whole of his work, early and late, it would be a fair choice.

\subsection{Universes}

The third contact is of another kind. We described in Section~\ref{sec:cardinals} how in 1954 he proposed to do without inaccessible cardinals, and how ten years later he made them the foundation of the theory of topoi.

The reason for the change is instructive. In analysis very large sets are a pathology. No one needs the space $\R^I$ for an inaccessible $I$; it appears only as a possible exception to a theorem, and the natural wish is to exclude it. In the theory of topoi large sets appear for the opposite reason. One wishes to treat the category of \emph{all} sheaves on a space as a single object, to compare it with others, and to form new categories out of it. The collection of all sheaves is too large to be a set. If there is an inaccessible cardinal, one can say ``all sheaves of sets that are small compared with it'', and then everything is a set again, only a larger one.

So what matters is not the size of things but what one wants to do with them. The reader of the companion commentary on the Buffalo lectures of 1973 will recognise the attitude. There, too, a space is replaced by the totality of what can be placed over it, and a universe is quietly assumed.

\subsection{A question returns}

There is a last thread, and it leads up to the present.

The weak point of the theory of topological vector spaces, seen from the later Grothendieck's point of view, is that it does \emph{not} form a good category. Consider a continuous linear map $u:E\to F$ that is one-to-one with dense image but not onto, such as the inclusion of the smooth functions in the continuous ones. Its kernel is zero. Its cokernel, $F/u(E)$, is not Hausdorff, and if we insist on Hausdorff spaces it is zero too. So nothing is visible in the kernel or in the cokernel, and yet $u$ is not an isomorphism. This is the origin of all the difficulties with quotients and closed images that we met in Sections~\ref{sec:subquot}, \ref{sec:closedrange} and~\ref{sec:schwartz}, and of the care with which Grothendieck distinguishes homomorphisms from other continuous maps throughout the book. The machinery of the T\^ohoku paper cannot be applied to topological vector spaces directly. There is no sign that he ever tried to repair this. He had moved on.

Since 2018 Dustin Clausen and Peter Scholze have proposed a remedy, under the name of \emph{condensed mathematics} \cite{Condensed}. The idea is to replace a topological space by the collection of all continuous maps into it from certain test spaces, and to work with the resulting sheaves. This is Grothendieck's later method, applied to the objects of his youth. Condensed abelian groups form a category in which the tools of homological algebra can be used without reservation. For real vector spaces the right notion of completeness is subtle, and leads to what they call \emph{liquid} vector spaces. The key theorem was thought by its authors to be so delicate that Scholze asked for it to be verified by computer. A group of mathematicians led by Johan Commelin completed the verification, in the proof assistant Lean, on 14~July 2022 \cite{LTE}.

In this new setting there is again a notion of nuclear object, and it again plays a central part. Clausen and Scholze use the theory, among other things, to give new proofs of the finiteness and duality theorems for complex manifolds, the very theorems of Cartan and Serre that we met in Section~\ref{sec:finitude}. The circle that opened in 1954 has closed, in a way that would perhaps have pleased the author of the course: by finding the right category.

\subsection{Conclusion}

What, then, was Grothendieck before Grothendieck?

He was, to begin with, a first-rate analyst. The course shows complete mastery of a difficult subject, with its estimates, its Baire arguments and its counterexamples. It contains theorems of his own that are still in daily use. If he had stopped in 1954 he would have a secure place in the history of functional analysis.

He was already a mathematician of a very particular kind. The habits described in Section~\ref{sec:sp} do not change: to describe an object by the maps into it and out of it; to look for the hypothesis that makes the proof run, and to turn it into a definition; to prefer the theorem that explains to the theorem that impresses. They are visible on every page.

But he was not yet the author of the later work, and the course should not be read as a prophecy. There are no categories here. When a duality fails to be perfect, he looks for spaces in which it is perfect. He does not yet ask what the failure means, or what kind of object measures it. That question, when it came, came from elsewhere, from topology and from Cartan's seminar and from Serre. What he brought to it from analysis was not an idea but a temper: patience with generality, exactness about hypotheses, and the willingness to say ``we do not know''.

The most attractive thing about the book, in the end, is that it is a course. It was written for students, at the other end of the world, by a man of twenty-six without a country, about a subject he had already decided to leave. He took the trouble to do it well.

%% file: appx.tex
\appendix
\section{Solutions to the exercises}\label{app:sol}

The solutions are short but complete. Results of the text are used freely.

\subsection*{Section 3}
\begin{enumerate}[itemsep=5pt]
\item Let $L$ be a line through $0$, and let $V$ be a balanced neighbourhood of $0$. If $L$ is bounded then $L\subset cV$ for some $c>0$. But $\frac1cL=L$, so $L\subset V$. Thus $L$ lies in every neighbourhood of $0$, that is, in the closure of $\{0\}$. Conversely the closure of $\{0\}$ lies in every neighbourhood of $0$ and so is bounded.

\item Suppose that a seminorm $p$ defines the topology. Since $p$ is continuous, there are a compact set $K$ and a constant $C$ with $p(f)\le C\sup_K|f|$ for all $f$. As $M$ is not compact there is a point $t\notin K$, and a continuous $f$ that is $0$ on $K$ and $1$ at $t$. Then $p(nf)=0$ for every $n$. But $g\mapsto|g(t)|$ is a continuous seminorm, so it must be at most a multiple of $p$, and $|nf(t)|=n$. This is a contradiction.

\item Let $q:E\to\ell^1$ be the quotient map followed by the isomorphism, and $e_i$ the coordinate vectors. Since $q$ is open there are $x_i\in E$ with $q(x_i)=e_i$ and $\|x_i\|\le C$. For $\lambda\in\ell^1$ put $W(\lambda)=\sum\lambda_ix_i$. The series converges absolutely, $W$ is continuous, and $q\circ W$ is the identity. So $W\circ q$ is a continuous projection with kernel $F$, and its image is the supplement.

\item Let $G$ be a finite-dimensional subspace of $F$ which is an algebraic supplement of $u(E)$, and $N$ the kernel of $u$. The map $(E/N)\times G\to F$, $(\dot x,g)\mapsto u(x)+g$, is continuous, one-to-one and onto. Both sides are complete and metrisable. By Theorem~\ref{thm:open} it is an isomorphism. It carries the closed subspace $(E/N)\times\{0\}$ to $u(E)$, which is therefore closed.
\end{enumerate}

\subsection*{Section 4}
\begin{enumerate}[itemsep=5pt]
\item If $x_n\to a$ weakly, so does every subsequence. Then $a$ is in the weak closure of its convex hull, which by Theorem~\ref{thm:mazur} is the same as the closure. Conversely, if $x_n$ does not tend weakly to $a$, there are a continuous linear form $x'$, a number $\delta>0$ and infinitely many $n$ with $|\langle x_n-a,x'\rangle|\ge\delta$. Multiplying $x'$ by one of $\pm1,\pm i$ and passing to a further subsequence, we may assume that $\operatorname{Re}\langle x_n-a,x'\rangle\ge\delta/2$ for all $n$ in it. This inequality defines a closed half-space, which contains the closed convex hull of the subsequence and does not contain $a$.

\item Let $z:E'\to\K$ be \emph{any} linear map. Given finitely many linearly independent $x_1',\dots,x_n'$ in $E'$, there is $x\in E$ with $\langle x,x_i'\rangle=z(x_i')$ for each $i$. So $z$ is a limit of elements of $E$ for pointwise convergence on $E'$. If $E$ were weakly complete, $z$ would be given by an element of $E$, and so would be continuous on the normed space $E'$. But $E'$ is infinite-dimensional, and there are discontinuous linear maps on every infinite-dimensional normed space: take independent vectors $x_n'$ of norm $1$, put $z(x_n')=n$, and extend by means of a basis.

\item Let $F$ be a subspace of $E$ and $y'\in F'$. Choose a closed disk $V$, a neighbourhood of $0$ in $E$, such that $|y'|\le1$ on $V\cap F$. Let $R:E'\to F'$ be the restriction map. The polar $V^\circ$ is a weakly compact disk (Theorem~\ref{thm:alaoglu}), hence so is $R(V^\circ)$, for the weak topology that $F'$ receives from $F$. In particular $R(V^\circ)$ is closed. Its polar in $F$ consists of the $y\in F$ with $|\langle y,x'\rangle|\le1$ for all $x'\in V^\circ$; by the bipolar theorem in $E$ this is $V\cap F$. By the bipolar theorem in $F'$, $R(V^\circ)$ is the polar of $V\cap F$. So it contains $y'$, and $y'$ is the restriction of an element of $V^\circ$.
\end{enumerate}

\subsection*{Section 5}
\begin{enumerate}[itemsep=5pt]
\item Recall that $(E/F)'=F^\circ$ and $F'=E'/F^\circ$. Let $z\in E''$. Its restriction to $F^\circ$ is an element of $(E/F)''$. As $E/F$ is reflexive, there is $x\in E$ with $z(x')=\langle x,x'\rangle$ for all $x'\in F^\circ$. Then $z-x$ vanishes on $F^\circ$, and so defines a continuous linear form on $E'/F^\circ=F'$, that is, an element of $F''$. As $F$ is reflexive it is given by some $y\in F$. So $z=x+y\in E$.

\item Suppose that $x_n\to0$ weakly but not in norm. After passing to a subsequence and dividing by the norms we may assume $\|x_n\|=1$. Each coordinate of $x_n$ tends to $0$. So we can find $n_1<n_2<\cdots$ and $0=N_0<N_1<N_2<\cdots$ such that
\[\sum_{i\le N_{k-1}}|x_{n_k}(i)|<\tfrac1{10},\qquad\sum_{i>N_k}|x_{n_k}(i)|<\tfrac1{10}.\]
(Choose $n_k$ to satisfy the first, then $N_k$ to satisfy the second.) The block $B_k=\{N_{k-1}+1,\dots,N_k\}$ then carries at least $\frac8{10}$ of the norm of $x_{n_k}$. Let $s$ be the bounded sequence with $|s_i|\le1$ such that $s_ix_{n_k}(i)=|x_{n_k}(i)|$ for $i\in B_k$. Then
\[|\langle x_{n_k},s\rangle|\ge\tfrac8{10}-\tfrac1{10}-\tfrac1{10}=\tfrac6{10}\quad\text{for every }k,\]
although $x_n\to0$ weakly. This is called the method of the gliding hump.

\item The table is $u(s,t)=f(st)$, with $s,t\in G$. Its rows are the functions $t\mapsto f(st)$, the left translates of $f$, and its columns are the functions $s\mapsto f(st)$, the right translates. Apply Proposition~\ref{prop:table}. (The space of bounded functions is complete, so precompact and relatively compact mean the same.)

\item Since $E'$ is separable, the unit ball of $E$ is metrisable for the weak topology. Since $E$ is infinite-dimensional, every weak neighbourhood of $0$ contains a line, and so meets the unit sphere. Hence there are $x_n$ with $\|x_n\|=1$ and $x_n\to0$ weakly. Choose $y_n'$ of norm $1$ with $\langle x_n,y_n'\rangle=1$. As $E$ is also separable, a subsequence of $(y_n')$ converges to some $y'$ for $\sigma(E',E)$. Along it, $\langle x_n,y_n'-y'\rangle=1-\langle x_n,y'\rangle\to1$. Dividing $y_n'-y'$ by this number, for $n$ large, we obtain $x_n'$.
\end{enumerate}

\subsection*{Section 6}
\begin{enumerate}[itemsep=5pt]
\item Let $q:E\to E/F$ be the quotient map and $B$ a barrel in $E/F$. Then $q^{-1}(B)$ is a closed absorbing disk in $E$, hence a neighbourhood of $0$. As $q$ is open and onto, $B=q(q^{-1}(B))$ is a neighbourhood of $0$.

\item Let $B$ be a barrel. Then $E=\bigcup nB$, a countable union of closed sets, so some $nB$, and hence $B$, has an interior point $a$. By symmetry $-a\in B$. Let $U$ be a neighbourhood of $0$ with $a+U\subset B$. For $x\in U$ we have $\frac12x=\frac12(a+x)+\frac12(-a)\in B$. So $\frac12U\subset B$.

\item Write
\[u(f(t),g(t))-u(f(t_0),g(t_0))=u\bigl(f(t),\,g(t)-g(t_0)\bigr)+u\bigl(f(t)-f(t_0),\,g(t_0)\bigr).\]
The set $f([0,1])$ is compact, hence bounded. By hypocontinuity, $u(x,y)\to0$ as $y\to0$, uniformly for $x$ in this set. So the first term tends to $0$ as $t\to t_0$. The second does so because $u$ is continuous in its first variable.

\item A bilinear form $B$ has rank at most $n$ if and only if
\[\det\bigl(B(x_i,y_j)\bigr)_{0\le i,j\le n}=0\]
for all $x_0,\dots,x_n\in E$ and $y_0,\dots,y_n\in F$. For fixed points, the left-hand side is a polynomial in finitely many values of $B$, hence a continuous function of $B$ for pointwise convergence. So the set is an intersection of closed sets.
\end{enumerate}

\subsection*{Section 7}
\begin{enumerate}[itemsep=5pt]
\item In the finest topology the neighbourhoods of $0$ are the sets that contain an absorbing disk. If $u$ is linear and $W$ is a disk that is a neighbourhood of $0$ in the target, $u^{-1}(W)$ is an absorbing disk; so $u$ is continuous. In particular all linear forms are continuous, and the space is Hausdorff. Every subspace is the kernel of a projection, which is continuous, so it is closed. If a set $A$ is not contained in a finite-dimensional subspace, it contains independent vectors $x_1,x_2,\dots$. There is a linear form $\ell$ with $\ell(x_n)=n$. It is continuous and unbounded on $A$, so $A$ is not bounded.

\item Let $T_1$ be finer than $T_2$, with steps $E_i$ for $T_1$ and $F_j$ for $T_2$. Apply Theorem~\ref{thm:factor} in the space $(E,T_2)$ to the maps $E_i\to(E,T_2)$, which are continuous because $T_1$ is finer, and to $F_j\to(E,T_2)$. It says that $F_j$ is contained in some $E_i$, continuously. Hence $F_j\to(E,T_1)$ is continuous for each $j$. By the rule for maps out of a limit, the identity $(E,T_2)\to(E,T_1)$ is continuous, and $T_2$ is finer than $T_1$.

\item On a fixed compact set $f_n$ vanishes, with all derivatives, as soon as $n$ is large. So $f_n\to0$ in $\sE(\R)$. No $\mathscr D_K$ contains all the $f_n$, so by Theorem~\ref{thm:strict}(b) they are not bounded in $\mathscr D(\R)$. For a distribution, let $b$ be the largest point of the support of $\varphi$, and choose $a>b-1$ with $\varphi(a)\ne0$. Then $\varphi(a+k)=0$ for $k=1,2,\dots$. Put $T(f)=\sum_{m\ge1}c_mf(a+m)$. This is a distribution whatever the $c_m$ are, since on each $\mathscr D_K$ the sum is finite. We have $T(f_n)=\sum_{m\le n}c_m\varphi(a+m-n)$, in which $c_n$ has the coefficient $\varphi(a)\neq0$. So the $c_n$ can be chosen one after another in such a way that $T(f_n)=n$.
\end{enumerate}

\subsection*{Section 8}
\begin{enumerate}[itemsep=5pt]
\item Let $U_1\supset U_2\supset\cdots$ be a basis of neighbourhoods of $0$, and $A_1\subset A_2\subset\cdots$ a sequence of bounded sets such that every bounded set is contained in some $A_n$. If $U_n\subset A_n$ for some $n$, then $U_n$ is a bounded neighbourhood, and the space is normable by Theorem~\ref{thm:normable}. Otherwise choose $x_n\in U_n$ outside $A_n$. Then $x_n\to0$, so the set of all $x_n$ is bounded, and is contained in some $A_k$. But $x_k\notin A_k$. (Only half of the definition of a (DF) space has been used.)

\item By the closed graph theorem it is enough to show that if $x_n\to0$ and $u(x_n)\to y$, then $y=0$. For $y'\in H$ we have $\langle u(x_n),y'\rangle\to0$, since $y'\circ u$ is continuous, and also $\langle u(x_n),y'\rangle\to\langle y,y'\rangle$. So $\langle y,y'\rangle=0$ for all $y'\in H$, hence for all combinations, and hence for all $y'\in F'$. So $y=0$.

\item We show that $f=\sum a_nz^n$ is of exponential type if and only if $n!\,|a_n|\le Cr^n$ for some $C$ and $r$. The second condition says exactly that $\sum n!\,a_nz^n$ has a positive radius of convergence. If it holds, then $|f(z)|\le\sum C(r|z|)^n/n!=Ce^{r|z|}$. Conversely let $|f(z)|\le Ce^{r|z|}$. By Cauchy's estimate on the circle of radius $n/r$, $|a_n|\le Ce^{n}(r/n)^n$. Since $n!\le n^n$, this gives $n!\,|a_n|\le C(er)^n$.
\end{enumerate}

\subsection*{Section 9}
\begin{enumerate}[itemsep=5pt]
\item Use induction on the dimension of $K$; for dimension $0$ there is nothing to prove. Let $x\in K$, and work in the smallest flat subspace containing $K$. If $x$ is on the boundary of $K$, there is a supporting hyperplane $H$ through $x$. The set $K\cap H$ is a face of $K$ of smaller dimension. By induction $x$ is a convex combination of extreme points of $K\cap H$, and these are extreme in $K$. If $x$ is in the interior, draw any line through $x$. It meets $K$ in a segment whose ends are on the boundary; they are convex combinations of extreme points, so $x$ is too.

\item Let $y$ be an extreme point of $u(K)$. The set $K_y$ of $x\in K$ with $u(x)=y$ is nonempty, compact and convex, and has an extreme point $x$ by Theorem~\ref{thm:km}. If $x=\frac12(a+b)$ with $a,b\in K$, then $y=\frac12(u(a)+u(b))$. So $u(a)=u(b)=y$, that is, $a,b\in K_y$, and so $a=b=x$. Thus $x$ is extreme in $K$. The converse is false. Project a triangle onto the line containing one of its sides, so that the opposite vertex falls inside that side.

\begin{center}
\begin{tikzpicture}[scale=0.85]
\draw[ink,thick,fill=ink!8](0,1)--(4,1)--(1.7,2.9)--cycle;
\foreach\x/\y in{0/1,4/1,1.7/2.9}\fill[ink](\x,\y)circle(2.2pt);
\draw[rust,very thick](0,0)--(4,0);\fill[rust](0,0)circle(2.2pt)(4,0)circle(2.2pt);
\draw[rust,fill=white,thick](1.7,0)circle(2.4pt);
\draw[gray,dashed,-{Stealth}](1.7,2.75)--(1.7,0.12);\draw[gray,dashed,-{Stealth}](0,0.9)--(0,0.12);\draw[gray,dashed,-{Stealth}](4,0.9)--(4,0.12);
\node[right]at(4.4,1.9){\small $K$: three extreme points};\node[right,rust]at(4.4,0){\small $u(K)$: two};
\end{tikzpicture}
\end{center}

\item Let $x$ be in the unit ball of $c_0$. Since $x_i\to0$ there is an $i$ with $|x_i|<\frac12$. Then $x+\frac12e_i$ and $x-\frac12e_i$ are both in the ball, and $x$ is their midpoint. So $x$ is not extreme. If $c_0$ were isometric to the dual of a Banach space, its unit ball would be compact for the weak topology of the dual (Theorem~\ref{thm:alaoglu}), and by the Krein--Milman theorem it would have extreme points. (With a little more work one can show that $c_0$ is not even isomorphic to a dual.)

\item If $\lambda_n\to0$, let $u_N$ be the operator obtained by replacing $\lambda_n$ by $0$ for $n>N$. It has finite rank, and $\|u-u_N\|=\sup_{n>N}|\lambda_n|\to0$. So $u$ is compact. If $\lambda_n$ does not tend to $0$, there are $\delta>0$ and infinitely many $n$ with $|\lambda_n|\ge\delta$. For two such indices $\|u(e_n)-u(e_m)\|\ge\delta\sqrt2$, so $(u(e_n))$ has no convergent subsequence and $u$ is not compact. In the compact case the spectrum is $\{0\}\cup\{\lambda_1,\lambda_2,\dots\}$. Each $\lambda_n$ is an eigenvalue. The number $0$ is in the spectrum, since a compact operator in an infinite-dimensional space is not invertible. If $\lambda$ is not in this closed set, $|\lambda-\lambda_n|$ is bounded below, and $(x_n)\mapsto((\lambda-\lambda_n)^{-1}x_n)$ is a bounded inverse of $\lambda1-u$.
\end{enumerate}

\subsection*{Section 10}
\begin{enumerate}[itemsep=5pt]
\item By Theorem~\ref{thm:eberlein} it is enough to show that each sequence $(f_ng_n)$, with $f_n\in A$ and $g_n\in B$, has a weakly convergent subsequence. Passing to subsequences we may assume that $f_n\to f$ and $g_n\to g$ weakly in $C(K)$. In particular both sequences are bounded, and converge at each point. So $(f_ng_n)$ is bounded and converges at each point to the continuous function $fg$. By Lebesgue's dominated convergence theorem $\int f_ng_n\,d\mu\to\int fg\,d\mu$ for every measure $\mu$ on $K$. This is weak convergence.

\item A closed subspace of a reflexive space is reflexive, since its unit ball is weakly compact. The unit ball of $L^1[0,1]$ is not relatively weakly compact: by Theorem~\ref{thm:dp} it would have to satisfy condition (a) there, and the functions equal to $n$ on $[0,\frac1n]$ and to $0$ elsewhere do not. So $L^1[0,1]$ is not a subspace of a reflexive space.

For the second part, let $f_n(t)=\max(0,1-nt)$. The $f_n$ are bounded and converge at each point to the function that is $1$ at $0$ and $0$ elsewhere. By dominated convergence $\int f_n\,d\mu$ converges for every measure $\mu$; but there is no weak limit in $C[0,1]$, since it would have to be this discontinuous function. Suppose that $C[0,1]$ is isomorphic to a (closed) subspace $G$ of $L^1(\mu)$. By Corollary~\ref{cor:L1}(a) the images of the $f_n$ converge weakly to an element of $L^1(\mu)$. It is in $G$, since closed subspaces are weakly closed. Then $(f_n)$ would converge weakly in $C[0,1]$.

\item Let $a=(a_1,\dots,a_n)\in\C^n$ and $f=\sum a_if_i$. Then $\|f\|_2=|a|$, and so $|\sum a_if_i(t)|\le c\,|a|$ for almost every $t$. The exceptional set depends on $a$. But if we let $a$ run through a countable dense set, the union of the exceptional sets still has measure zero, and outside it the inequality holds for all $a$ by continuity. For such a $t$ take $a_i=\overline{f_i(t)}$. We find $\sum|f_i(t)|^2\le c\,\bigl(\sum|f_i(t)|^2\bigr)^{1/2}$, that is, $\sum|f_i(t)|^2\le c^2$. Now integrate over the space, whose total measure is $1$. The left-hand side gives $n$. So $n\le c^2$: the dimension of $S$ is at most $c^2$.
\end{enumerate}

\newpage
\section{Table of errata}\label{app:err}

The table collects the errors discussed in the brown boxes, with a few more. All have been checked against page images, both of the English edition of 1973 and of the French typescript of 1954, whose page is given in the last column. The fourth column says where the error comes from.
\begin{description}[itemsep=1pt,leftmargin=2em]
\item[T] The French is correct. The error was made in the translation or in printing it.
\item[F] The error is already in the French.
\item[F*] The error is in the French as typed, and has been corrected by hand in the copy consulted.
\end{description}
Of the 37 entries, 19 are marked T, 14 are marked F, and 4 are marked F*. The two kinds are different in character. The translation loses words and signs, and turns inequalities round. The errors in the French are for the most part wrong references and exchanged letters. Only the entries for pp.\,33, 148, 221 and 222 touch the mathematics itself. Obvious typographical errors that cannot mislead are left out.

{\footnotesize\renewcommand{\arraystretch}{1.25}
\begin{longtable}{@{}>{\raggedright}p{1.0cm}>{\raggedright}p{5.2cm}>{\raggedright}p{6.0cm}>{\raggedright}p{0.6cm}>{\raggedright\arraybackslash}p{1.1cm}@{}}
\toprule Page & Printed & Read & & French\\\midrule\endhead\bottomrule\endfoot
15 & therefore $E$ is closed & therefore the diagonal of $E\times E$ is closed & T & 25\\
16 & $K+(E/F)$ & $K\times(E/F)$ & T & 27\\
17 & every linear mapping \dots\ is uniformly continuous & every \emph{continuous} linear mapping & T & 30\\
33 & Exercise 1, for finite $m$ & false for finite $m$; true for $m=\infty$ & F & 58\\
38 & projector of $E$ onto $F$, zero on $F$ & projector of $E$ onto $H$ & T & 66\\
40 & if $u(E)\ne E$ & if $u(E)\neq F$ & F & 70\\
43 & $\bigcup_{u\in M}u^{-1}(V)$ & $\bigcap_{u\in M}u^{-1}(V)$ & F* & 75\\
48 & $|\lambda|+|\mu|\ge1$ & $|\lambda|+|\mu|\le1$ & T & 83\\
54 & if $\lambda>0$, $\lambda x$ cannot be \dots & if $\lambda\le0$ & T & 94\\
54 & the set $U$; Section 4 & the cone $C$; Section 5 & F & 94\\
60 & a complete LCTVS & a complex LCTVS & T & 104\\
70 & weakly compact disks of $E$ & weakly compact disks of $E'$ & T & 123\\
71 & Exercise 3(a), $E$ complete & $E$ complete and metrisable & T & 125\\
77 & by Proposition 21 & by Proposition 20 & F & 134\\
81 & $M^{-1}(B)=\bigcup u^{-1}(B)$ & $M^{-1}(B)=\bigcap u^{-1}(B)$ & T & 143\\
81 & Prop.\,25: $A$ a subset of $F'$ & $A$ a subset of $E$, $B$ a subset of $F'$ & F* & 143\\
105 & Proposition 35 & Proposition 36 & F* & 190\\
105 & the unit ball $A$ of $E$ & the unit ball $A$ of $E_A$ & F & 190\\
107 & Section 1, Theorem 1 & Section 2, Theorem 1 & F & 194\\
108 & Section 5, Exercise 11 & no such exercise; see Section 3, Ex.\,8 and Section 6, Ex.\,1 & F & 196\\
110 & a closed absorbing disk & a closed bornivorous disk & T & 200\\
114 & conditions (a), (b), (c), (e) & add (d): every sequence tending weakly to $0$ in $E'$ converges uniformly on every compact set & T & 207\\
125 & 1(b): bilinear, linear & exchange the two words & F & 226\\
125 & 1(d): finite dimensional; Baine & infinite dimensional; Baire & T & 226\\
147 & one of the $F_i$ is meagre & one of the $F_i$ is \emph{not} meagre & T & 269\\
148 & the converse is false, see the space $E$ of Exercise 4 & the example does not show this; see Section~\ref{sec:limits} & F & 270\\
154 & we can almost surely add & it seems very plausible that one can add & T & 281\\
166 & Theorem 6, Corollary 1 & Theorem 3, Corollary 2 & F & 304\\
166, 177, 184 & Section 5 (of Part 3) & Section 4 of the translation, pp.\,173--175 & T & 304, 324, 336\\
194 & of finite codimension of $E$ & of finite codimension of $F$ & F & 354\\
194 & Equip $E$, $F'$ & Equip $E'$, $F'$ & T & 354\\
197, 198 & bijective & one-to-one & T & 359, 360\\
199, 200 & Proposition 3; Proposition 4 & Proposition 4; Proposition 5 & F & 362, 365\\
220 & for every $\eta>0$ there exists $\eps>0$ & for every $\eps>0$ there exists $\eta>0$ & F* & 400\\
221 & (a) implies that $H$ is bounded & false if some points have positive mass; assume $H$ bounded & F & 402\\
222 & $H$ is relatively weakly compact if $H'$ is & $H'$ is relatively weakly compact if $H$ is & F & 403\\
228 & not at all trivial & not altogether trivial & T & 414\\
\end{longtable}}

\newpage
\section{Glossary}\label{app:glo}

Informal descriptions, for quick reference; the precise definitions are in the sections indicated.

\begin{description}[style=nextline,leftmargin=1.2em,itemsep=2pt,font=\normalfont\bfseries\color{ink}]
\item[Approximation property] Every compact map into the space is a limit of maps of finite rank. (Section~\ref{sec:p124})
\item[Baire's theorem] A complete metric space is not a countable union of closed sets without interior points. (Section~\ref{sec:banach})
\item[Banach space] A complete normed space.
\item[Barrel; barrelled space] A barrel is a closed disk that absorbs every point. In a barrelled space every barrel is a neighbourhood of $0$. (Section~\ref{sec:barrel})
\item[Bornological space] A locally convex space in which every disk that absorbs all bounded sets is a neighbourhood of $0$. (Section~\ref{sec:barrel})
\item[Bounded set] A set contained in some multiple of each neighbourhood of $0$. (Section~\ref{sec:bounded})
\item[Compact map] A linear map that sends some neighbourhood of $0$ into a relatively compact set. (Section~\ref{sec:pert})
\item[(DF) space] A space with the main properties of the dual of a Fr\'echet space. (Section~\ref{sec:df})
\item[Disk] A set that contains $\lambda x+\mu y$ whenever it contains $x$ and $y$ and $|\lambda|+|\mu|\le1$. (Section~\ref{sec:semi})
\item[Distribution] A continuous linear form on the space of test functions. (Section~\ref{sec:test})
\item[Dual] The space $E'$ of continuous linear forms (``instruments'') on $E$. The \emph{strong} dual has the topology of uniform convergence on bounded sets. (Section~\ref{sec:swap})
\item[Extreme point] A point of a convex set that is not the midpoint of two others. (Section~\ref{sec:comp1})
\item[Fr\'echet space] A complete metrisable locally convex space; its topology is given by a sequence of seminorms. (Section~\ref{sec:frechet})
\item[Homomorphism] A continuous linear map that is open onto its image, so that the image is a true copy of a quotient. (Section~\ref{sec:closedrange})
\item[Inductive limit] A space built from inside, as a union of steps, with the finest suitable topology. (Section~\ref{sec:limits})
\item[(LF), (LB) space] A Hausdorff inductive limit of a sequence of Fr\'echet, respectively Banach, spaces. (Section~\ref{sec:LF})
\item[Locally convex space] A space whose topology is given by seminorms. (Section~\ref{sec:semi})
\item[Measurable cardinal] A size so large that a set of that size can have its subsets declared large or small in a countably consistent way. (Section~\ref{sec:cardinals})
\item[Montel space] A barrelled space in which bounded sets are relatively compact.
\item[Nuclear map; nuclear space] A map that is an absolutely convergent sum of maps of rank one; a space whose topology is given through such maps. (Section~\ref{sec:nuclear})
\item[Polar] For a set $A$ in $E$, the set $A^\circ$ of all $x'$ in $E'$ with $|\langle x,x'\rangle|\le1$ for $x\in A$. (Section~\ref{sec:swap})
\item[Precompact] Coverable, for any given precision, by finitely many small pieces.
\item[Quasi-complete] Said of a space in which closed bounded sets are complete.
\item[Reflexive] Equal to its bidual. (Section~\ref{sec:bidual})
\item[Regular limit] An inductive limit in which each bounded set lives in one step. (Section~\ref{sec:limits})
\item[Schwartz space] A space in which each seminorm is dominated by another with the passage between them compact. (Section~\ref{sec:schwartz})
\item[Seminorm] A measure of size that may give the value $0$ to nonzero vectors. (Section~\ref{sec:semi})
\item[Spectrum] The set of numbers $\lambda$ for which $\lambda1-u$ is not invertible. (Section~\ref{sec:riesz})
\item[Tensor product] The space generated by formal products $x\otimes y$; it turns bilinear maps into linear ones. (Section~\ref{sec:tensor})
\item[Weak topology] The coarsest topology for which the instruments are continuous. (Section~\ref{sec:swap})
\end{description}